\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\ifdefined\pdfminorversion\pdfminorversion=5\fi
\usepackage[utf8]{inputenc}

\ifdefined\pdfglyphtounicode
  \def\MapSizeGlyph#1#2{\pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}\pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \MapSizeGlyph{parenleft}{0028}\MapSizeGlyph{parenright}{0029}
  \MapSizeGlyph{bracketleft}{005B}\MapSizeGlyph{bracketright}{005D}
  \MapSizeGlyph{braceleft}{007B}\MapSizeGlyph{braceright}{007D}
  \MapSizeGlyph{floorleft}{230A}\MapSizeGlyph{floorright}{230B}
  \MapSizeGlyph{ceilingleft}{2308}\MapSizeGlyph{ceilingright}{2309}
  \MapSizeGlyph{angbracketleft}{27E8}\MapSizeGlyph{angbracketright}{27E9}
  \MapSizeGlyph{radical}{221A}
  \def\MapOpGlyph#1#2{\pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
  \MapOpGlyph{summation}{2211}\MapOpGlyph{product}{220F}\MapOpGlyph{integral}{222B}
  \pdfglyphtounicode{bracelefttp}{23A7}\pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}\pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{bracerighttp}{23AB}\pdfglyphtounicode{bracerightmid}{23AC}\pdfglyphtounicode{bracerightbt}{23AD}
\fi

\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit,backgrounds}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\setlist{nosep,leftmargin=1.6em}
\setlist[itemize,1]{label=\(\bullet\)}
\allowdisplaybreaks

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openproblem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\crefname{openproblem}{open problem}{open problems}
\Crefname{openproblem}{Open Problem}{Open Problems}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rev}{\operatorname{rev}}

\newcommand{\id}{\mathbf{1}}
\newcommand{\Sector}{\mathcal{H}}
\newcommand{\word}[1]{\texttt{#1}}

\title{\bfseries Sharp Spectral-Separation Thresholds and Two-Parameter Phase Structure for Periodic Binary Chains under Combined Window and Autocorrelation Data}
\author{Xu Ziheng\\[2pt]
  \small\href{mailto:2740312534@zju.edu.cn}{\texttt{2740312534@zju.edu.cn}}\\
  \small ORCID: \href{https://orcid.org/0009-0002-8600-5189}{0009-0002-8600-5189}}
\hypersetup{pdfauthor={Xu Ziheng}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider a periodic binary discrete Schr\"odinger operator with known coupling $d>0$. Matching the sets of length-$k$ windows already gives a classical $O(1/k)$ upper bound on the Hausdorff distance between spectra. We prove a matching lower bound under stronger constraints. For every $k$ there are two chains of common presented period at most $2k+C_d$ with identical directed window multiplicities and identical cyclic two-point correlations at every lag whose spectra are at least $c_d/k$ apart. Thus the worst-case error of recovering the entire spectral set from these data is of order $1/k$. At a prescribed energy admitting an irrational elliptic product of the site matrices, the construction places a whole interval of radius $c/k$ inside a band of one chain and a gap of the other.

The least presented period allowing different spectra is exactly $2k+4$ for even $k$ and $2k+6$ for odd $k$. In particular the data determine the full transfer trace polynomial at $2k+5$ for both parities.

For strict separation at a fixed energy the threshold depends on the parameters. Inside the region where at least one site matrix is elliptic, the shortest period for strict band--gap separation is $2k+O(1)$ almost everywhere. On a rational site line $E+d=2\cos(\pi p/q)$ in lowest terms the transition occurs at $d_c=\sin(\pi p/q)\cot(\pi/(2q))$. Bounded offsets hold almost everywhere below $d_c$; at and above it no order separates. At the exceptional subcritical point $(0,1)$ the supremum over orders of the excess over $2k$ is exactly $14$. For a real unimodular pair with one irrational elliptic generator, bounded upper offset for strict trace separation under both observation constraints is equivalent to noncommutation.

At $(E,d)=(-1/2,\sqrt5/2)$ we determine the minimum for every order. We classify stability of this infinite table in a two-dimensional neighborhood and prove a sharp square-root lower scale for its first change. The proofs combine circular word reconstruction, elliptic matrix products and finite certificates with explicit analytic extensions to all orders.
\end{abstract}

\tableofcontents

\section{Introduction and main results}\label{sec:intro}

\subsection{Recovering spectra from local data}
Suppose a measurement counts every directed block of $k$ consecutive sites on a periodic binary chain and also supplies the two-point correlation at every cyclic lag. How close must the spectra of two compatible samples be? How short can the samples be when their spectra first differ? These questions separate the accuracy of spectral recovery from the possibility of exact identification.

A recurring inverse problem in mathematical physics, crystallography, and sequence reconstruction asks to what extent local combinatorial statistics determine global spectral or structural properties of a periodic medium. Two classical observational modalities illustrate opposite extremes. On one hand, X-ray diffraction measures the cyclic two-point autocorrelation (Patterson function), for which noncongruent \emph{homometric} structures exist already at very small periods \cite{Patterson1944,Rosenblatt1984,GrunbaumMoore1995,GrimmBaake2008,MandereauEtAl2011,JedrzejewskiJohnson2013,EricksonJones2026}. On the other hand, local $k$-mer descriptors, $q$-gram spectra, and $k$-abelian profiles record consecutive subword multiplicities \cite{BreslerBreslerTse2013,HuntsmanRezaee2015,KarhumakiEtAl2016}. The analogous loss of structure under local descriptors in three-dimensional atomistic systems is discussed in \cite{DominaCeriotti2026}.

This paper investigates the \emph{sharp spectral-separation threshold} when \emph{both} invariants are observed simultaneously on a one-dimensional periodic discrete Schr\"odinger (tight-binding) operator. Specifically, given a binary circular word $w=(w_i)_{i\in\Z/N\Z}\in\{0,1\}^{\Z/N\Z}$ extended $N$-periodically to $\Z$, consider the self-adjoint operator $H_w$ on $\ell^2(\Z)$,
\begin{equation}\label{eq:hamiltonian}
  (H_w\psi)_j = \psi_{j+1} + \psi_{j-1} + d(2w_j - 1)\psi_j, \qquad d>0.
\end{equation}
By Floquet--Bloch theory \cite{DamanikKillipSimon2010}, a real energy $E\in\R$ belongs to the essential spectrum $\sigma(H_w)$ if and only if the monodromy trace (discriminant) satisfies $|T_w(E+d,E-d)| \le 2$. A fundamental local-to-global question is:
\begin{quote}\itshape
  If two periodic binary chains of common presented length $N$ share the exact same directed contiguous length-$k$ window multiset $B_k(w)$ and every cyclic two-point autocorrelation $C_w(r)$, how large must $N$ be before one chain can lie strictly inside a spectral band ($|T_w|<2$) while the other lies strictly in a spectral gap ($|T_v|>2$) at a fixed physical parameter $(E,d)$?
\end{quote}

\paragraph{What the observations determine.}
Reconstructing a word up to rotation or reflection would determine its spectrum, but reconstruction asks for more information than the spectrum needs. Conversely, finding two different words in a single data class need not produce a spectral difference. We study the first length at which the spectrum itself varies within such a class. The distinction matters even for a perfect predictor supplied with the exact data: at that length no function of the two inputs can return the correct spectrum on every sample (\Cref{cor:mlip}). This is an information bound for the binary one-particle model.

\paragraph{What a finite observation resolves.}
At a fixed energy the two media can support a propagating Bloch mode in one sample while the other has no propagating Bloch mode and has reciprocal growing and decaying Floquet multipliers. The energy margin of this distinction is limited. In fact, equality of the \emph{sets} of length-$k$ windows already gives
\begin{equation}\label{eq:window-distance}
 d_{\rm H}(\sigma(H_w),\sigma(H_v))\le 4\sin\frac{\pi}{2(k+1)}
 \le \frac{2\pi}{k+1}.
\end{equation}
The order of this upper bound follows from local spectral continuity. For $k\ge3$, equality of the window sets lets each point of either shift orbit match a point of the other on the centered patch of radius $\lfloor(k-1)/2\rfloor$. The orbit closures are finite, so their Hausdorff distance in the local pattern metric is $O(1/k)$. The nearest-neighbor Lipschitz estimate of \cite[Proposition~1.1 and Example~1.3]{BBCSpectra2019} transfers this bound to spectra. The explicit constant in \eqref{eq:window-distance} follows from finite-section localization estimates \cite[Corollary~5.4, (5.5)]{CCL2024}, consistent with the convergence theorem of \cite[Theorem~4.10]{Gabel2024}. Here is a direct proof for unit hopping. For $\lambda\in\sigma(H_w)$ take a unit vector $\psi$ with residual at most $\varepsilon$. Normalize $g(n)\propto\sin(\pi n/(k+1))$ on $1\le n\le k$ in $\ell^2$, extending by zero. For $g_j(n)=g(n-j)$ we have $\sum_j\|g_j\psi\|^2=1$. The potential commutes with each cutoff. For each of the two shifts the commutator applied to $\psi$ has norm in the direct sum over $j$ equal to
$\|g(\cdot-1)-g\|=2\sin(\pi/(2(k+1)))$, by summing first in $j$ and using the Dirichlet sine eigenvector. The triangle inequality therefore gives some nonzero $g_j\psi$ with relative residual at most $\varepsilon+4\sin(\pi/(2(k+1)))$. Translate it onto a matching block of $v$. The potential agrees on its support and the two exterior hopping terms are unchanged. Apply the spectral theorem, let $\varepsilon$ decrease to zero and interchange the words. Thus our thresholds measure the first possible failure of exact band identification. They imply no fixed macroscopic gap margin or finite-sample conductance bound.

\paragraph{How sharp is the resolution limit?}
The issue is whether adding exact window counts and all cyclic correlations can force a smaller error. Our lower bound shows that these additional observations cannot improve the order of \eqref{eq:window-distance}. By \Cref{thm:resolution}, for each known coupling the smallest worst-case Hausdorff error of any recovery rule is of order $1/k$. The lower bound already occurs within a constant of the first ambiguous length. Its proof keeps a fixed trace margin along a sequence of matched words and controls the rate at which that margin can close as energy varies.

\paragraph{Three questions guide the proof.}
\begin{enumerate}
\item \emph{When can a whole spectrum change?} Part~I reduces short presentations to comparisons of Euler tours. The resulting polynomial identities apply before the energy and coupling are chosen. Part~II constructs primitive witnesses at the first possible lengths (\Cref{thm:universal,thm:global-spec}). In particular, for even $k$ increasing the first successful length by one restores rigidity.
\item \emph{Can one prescribe the energy?} A trace difference need not cross a band edge. Part~II uses repeated blocks to move a pair of traces across that edge and a common cone to exclude crossings. The rational site lines separate pointwise exclusion from almost-everywhere existence (\Cref{thm:global-band}). \Cref{thm:pair-extension} proves that with an irrational elliptic generator the bounded upper offset is equivalent to noncommutation, even for arbitrary real unimodular pairs. Classical projective density gives access to both trace regimes separately. The constraint here is to reach them together at a common length at most $2k+O(1)$ while preserving both data sets.
\item \emph{How long does a fixed answer persist under perturbation?} Part~III computes all orders at one simultaneous parabolic point. Part~IV asks when the first entry of that infinite table changes. Finite-order continuity alone cannot give a neighborhood common to all orders. The sector and the first-change estimates address this uniformity directly (\Cref{thm:sector,thm:phase2d,thm:sqrt-lower}).
\end{enumerate}
The theorem overview below separates the parameter domains. The verification section and Appendix~E identify the finite computations used in the proofs.

\subsection{Definitions and notation contract}
\Cref{tab:notation} fixes the notation shared by the combinatorial, spectral, and perturbative arguments.

\begin{definition}[Presentations, window decks, and autocorrelations]
A \emph{circular binary presentation} of length $N \ge 1$ is a map $w=(w_i)_{i\in\Z/N\Z}\in\{0,1\}^{\Z/N\Z}$. Its \emph{least period} $p\mid N$ is the smallest positive shift fixing $w$; $w$ is \emph{primitive} if $p=N$. Its \emph{weight} is $\wt(w)=\sum_{i\in\Z/N\Z}w_i$. For each integer $k \ge 1$:
\begin{itemize}
  \item the \emph{directed order-$k$ window multiset} $B_k(w)$ is the multiset of the $N$ contiguous length-$k$ words $(w_i,w_{i+1},\dots,w_{i+k-1})$ for $i\in\Z/N\Z$, retaining orientation, overlap, wraparound, and multiplicity;
  \item the \emph{complete cyclic autocorrelation} is $C_w(r)=\sum_{i\in\Z/N\Z} w_i w_{i+r}$ for all $r\in\Z/N\Z$ (with $C_w(0)=\wt(w)$).
\end{itemize}
Two presentations $w,v$ of common length $N$ have \emph{equal full data at order $k$} if $B_k(w)=B_k(v)$ and $C_w(r)=C_v(r)$ for all $r$. Since $B_k$ determines $B_j$ for all $1 \le j \le k$ by prefix projection, equal full data at order $k$ implies equal full data at every smaller order.
\end{definition}

\begin{definition}[Transfer trace, strict separation, and threshold functions]
For indeterminates $x,y$, set $A(z)=\bigl(\begin{smallmatrix}z&-1\\1&0\end{smallmatrix}\bigr)$ and define the bivariate \emph{transfer-trace polynomial}
\begin{equation}\label{eq:trace-poly}
  T_w(x,y) = \tr\!\big(A(z_{N-1})\cdots A(z_0)\big), \qquad z_i = \begin{cases} x,& w_i=0,\\ y,& w_i=1. \end{cases}
\end{equation}
Cyclic shifts preserve $T_w$; reversals preserve $T_w$ because $A(z)^{\mathsf T}=\Sigma_z A(z)\Sigma_z^{-1}$ with $\Sigma_z=\mathrm{diag}(1,-1)$. At real $(E,d)$ with $x=E+d$ and $y=E-d$, we write $D_w(E,d)=T_w(E+d,E-d)$. An unordered pair $\{w,v\}$ of length-$N$ presentations is \emph{strictly separating} at $(E,d)$ if it has equal full data at order $k$ and
\[
  \min\big(|D_w(E,d)|,\,|D_v(E,d)|\big) < 2 < \max\big(|D_w(E,d)|,\,|D_v(E,d)|\big).
\]
Band contacts ($|D|=2$) are excluded from strict separation. We define:
\begin{itemize}
  \item $P_j(k;E,d)$: truth value of existence of a strictly separating pair of exact presented length $N=2k+j$ at $(E,d)$;
  \item $N_*(k;E,d)$: least presented length $N$ admitting a strictly separating pair at order $k$ and $(E,d)$ (set to $+\infty$ if none exists);
  \item \emph{displayed pair} $(k,N)$: feasible at $(E,d)$ if some length-$N$ pair strictly separates at order $k$;
  \item $K(p;E,d)$: maximum $k \ge 1$ such that $(k,p)$ is feasible at $(E,d)$ (set to $0$ if none);
  \item $K_r(p;E,d)$: maximum $k \ge 1$ admitting a strictly separating pair of common least period $p$ and presented length $N=rp$ (repetition factor $r\ge 1$) at $(E,d)$ (set to $0$ if none);
  \item $J(E,d)=\inf\{k \ge 1 : N_*(k;E,d) \ne N_*(k;E_0,d_0)\}$: the \emph{first-change order} (set to $+\infty$ if the entire shortest-period table coincides with the center).
\end{itemize}
At the organizing center $(E_0,d_0)=(-1/2,\sqrt{5}/2)$ we omit $(E_0,d_0)$ and write $N_*(k)$, $P_j(k)$, $K(p)$.
\end{definition}

\begin{definition}[Minority departures and alternating scaffold]
For $L=k-1$ and a literal length-$L$ history $H\in\{0,1\}^L$, let $n_{H0},n_{H1}$ be the counts of $H0,H1$ in $B_k(w)$. The \emph{total minority departure count} is
\[
  m_L(w) = \sum_{H\in\{0,1\}^L} \min(n_{H0},n_{H1}).
\]
A circular word $w$ of even length $N$ lies on the \emph{alternating scaffold} if either its even-indexed subsequence $(w_{2i})$ or its odd-indexed subsequence $(w_{2i+1})$ is strictly alternating ($\word{0101}\cdots$ or $\word{1010}\cdots$).
\end{definition}

\begin{example}[Elementary $16$-site strict pair at order $6$]\label[example]{ex:seed16}
Consider the primitive circular words $W=\word{0001000110010011}$ and $V=\word{0001001100011001}$. They share $B_6$ (15 distinct windows, only $\word{001100}$ repeated twice) and full cyclic autocorrelation $(6,2,0,2,4,2,1,2,4,2,1,2,4,2,0,2)$. At $(E_0,d_0)$, $D_W=(89-41\sqrt{5})/2 \in (-2,2)$ while $D_V=(89-31\sqrt{5})/2 > 2$. The formal trace difference is $T_V-T_W = (y-x)^3(y+x) = -16Ed^3$.
\end{example}

\begin{table}[t]
\centering
\caption{Global notation summary across sections and figures.}\label{tab:notation}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Symbol & Meaning \\
\midrule
$\varphi,\ \tau$ & Golden ratio $\varphi=(1+\sqrt{5})/2$ and inverse $\tau=\varphi^{-1}=(\sqrt{5}-1)/2$  \\
$(E_0,d_0)$ & Organizing center $(-1/2,\sqrt{5}/2)$, with $x_0=\tau$, $y_0=-\varphi=-1-\tau$ \\
$x,y;\ s,t;\ \eta$ & Site diagonals $x=E+d$, $y=E-d$; $s=x+y=2E$, $t=xy=E^2-d^2$; contrast $\eta=y-x=-2d$ \\
$\Delta E,\Delta d,\delta_d;\ Q_\varepsilon,\rho$ & Displacements from $(E_0,d_0)$ ($\delta_d=d-d_0$ on $E=E_0$); square $\{|\Delta E|,|\Delta d|\le\varepsilon\}$, $\rho=\max(|\Delta E|,|\Delta d|)$ \\
$S,\ F,\ T$ & $S=\{10,14,26,38,42,66,70,82,94,98,122,154\}$, $F=\{4,10,11,25,35\}$, $T=F\cup\{2\}$ \\
$U_4,U_6,U_{10};\ \mathcal{U}_r$ & Elementary parabolic loops $\word{1001},\word{110001},\word{1011001001}$ (traces $b_4,b_6,b_{10}$); Chebyshev polynomials $\mathcal{U}_r$ \\
$\theta_4,\theta_6,\theta_{10}$ & Elliptic Bloch angles $\theta_u = \arccos(b_u/2)\in(0,\pi)$ on $|b_u|<2$ (limit $0$ at $b_u=2$) \\
$\Sector$ & Certified closed curved hyperbolic sector $\Sector = Q_{2^{-39}}\cap\{b_4\ge 2,\,b_{10}\ge 2\}$ \\
$P_{10}(x)$ & Fixed-energy specialization $b_{10}(E_0, x+1/2) = 2+2z+2z^2-z^3-2z^4-z^5$, $z=x(x+1)$ \\
$N_*,P_j,K(p),J,\mathcal{J}_w$ & Least strict length $N_*(k;E,d)$, predicate $P_j$, max order $K(p)$, first-change $J(E,d)$, triple count $\mathcal{J}_w(k)$ \\
$\mathcal{B},\ N_{\mathrm{spec}}(k;d)$ & Open universal band $\{|E+d|<2\text{ or }|E-d|<2\}$; least full-spectrum length \\
$\Phi_3,\ \Lambda,\ \mathfrak{T}_x,\ Y_0(x)$ & Three-inflation $ab\mapsto ab\word{0}$; commutator $\Lambda=UP-PU$; rational cutoff $\mathfrak{T}_x$; Chebyshev cone bound \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Statements of the main theorems}
Put
\[
  S=\{10,14,26,38,42,66,70,82,94,98,122,154\},\qquad
  F=\{4,10,11,25,35\},\qquad
  T=F\cup\{2\}.
\]

\begin{theorem}[Universal parameter-independent rigidity]\label[theorem]{thm:universal}
For every $k \ge 1$, every presentation length $N \le 2k+3$, and every odd boundary length $N = 2k+5$, equality of $(B_k,C)$ forces equality of the bivariate transfer-trace polynomials $T_w(x,y)=T_v(x,y)$ in $\Z[x,y]$ (including repeated presentations). The same formal polynomial equality holds at $N=2k+4$ for every odd $k \ge 1$.
\end{theorem}

\begin{theorem}[Complete fixed-point classification]\label[theorem]{thm:main}
At the organizing center $(E_0,d_0)=(-1/2,\sqrt{5}/2)$, for every positive integer $k \ge 1$,
\[
  N_*(k) = \begin{cases}
    2k+4, & k \equiv 2 \pmod 4 \text{ and } k \notin S,\\
    2k+7, & k \in F,\\
    2k+6, & \text{otherwise.}
  \end{cases}
\]
Every minimum is attained by a primitive pair. In particular, the true offset-seven set is finite and equals $F=\{4,10,11,25,35\}$ (optimal offset-seven cutoff $K_0:=\max F = 35$), the exact four-step recurrence $N_*(k+4)=N_*(k)+8$ holds for all $k \ge 155$ (onset sharp), and the natural densities of offsets $4,6,7$ are exactly $1/4$, $3/4$, and $0$.
\end{theorem}

\Cref{thm:main} synthesizes three sharper layer theorems established in Sections~\ref{sec:fixed-even}--\ref{sec:fixed-six}:
\begin{theorem}[Sharp odd lengths and inverse threshold]\label[theorem]{thm:odd}
At $(E_0,d_0)$, the least odd length admitting a strict pair is $N_{\mathrm{odd}}(k)=\max(13,2k+7)$, and every odd length $\ge N_{\mathrm{odd}}(k)$ is feasible. Conversely, for fixed odd $N$, the least order $k$ forcing formal trace equality is $1$ for $N \le 11$ and $(N-5)/2$ for $N \ge 13$.
\end{theorem}

\begin{theorem}[Exact offset-four and offset-six layers]\label[theorem]{thm:plus4}\label{thm:plus6}
At $(E_0,d_0)$, for every $k \ge 1$:
\begin{enumerate}
  \item $P_4(k)$ holds if and only if $k \equiv 2 \pmod 4$ and $k \notin S$; every strict $+4$ pair is primitive and has both endpoints on the alternating scaffold.
  \item $P_6(k)$ holds if and only if $k \notin T = F \cup \{2\}$, with primitive witnesses whenever true. (Note that $k=2$ fails $P_6$ while $N_*(2)=8$, whereas $k=34$ satisfies $P_6$ while $N_*(34)=72$.)
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete displayed periods and prescribed least-period repetitions]\label[theorem]{thm:allperiod}
At $(E_0,d_0)$, the feasible displayed lengths are $N=8$ or $N \ge 12$ for $k=1,2$, and
\[
  \big(N=2k+4 \land P_4(k)\big),\qquad \big(N=2k+6 \land P_6(k)\big),\qquad \text{or}\quad N \ge 2k+7
\]
for $k \ge 3$. For each prescribed common least period $p$ and every repetition factor $r \ge 1$, the maximal separating order satisfies $K_r(p) = K(p)$ (so a strict pair of common least period $p$ and presented length $rp$ exists if and only if $1 \le k \le K(p)$), where $K(p)=\lfloor(p-6)/2\rfloor+\id_{8\mid p}$ for all $p \ge 313$ (with $p=312$ the final discrepancy).
\end{theorem}

Turning to two-parameter perturbations around $(E_0,d_0)$ in Sections~\ref{sec:uniform-sector}--\ref{sec:phase-scaling}, we establish:
\begin{theorem}[Closed curved hyperbolic stability sector]\label[theorem]{thm:sector}
Let $\Sector = Q_{2^{-39}} \cap \{b_4 \ge 2,\, b_{10} \ge 2\}$. Away from $(E_0,d_0)$, $\Sector$ is the closed curved wedge inside $Q_{2^{-39}}$ given by
\[
  (E,d)\in Q_{2^{-39}},\qquad E < E_0,\qquad \sqrt{E^2-2E} \le d \le \sqrt{E^2 + \tfrac{1}{2}\big(1+\sqrt{16E^2-3}\big)},
\]
of inward tangent opening angle $\arctan\sqrt{5}-\arctan(3/\sqrt{5})\approx 12.60^\circ$ and asymptotic area fraction $1/(12\sqrt{5})$ within $Q_\varepsilon$. At every $(E,d)\in\Sector$---including both curved boundaries---the entire infinite shortest-period table $N_*(k;E,d)$, the entire displayed-period diagram, and alternating-scaffold capture of all strict $+4$ pairs coincide identically with $(E_0,d_0)$. (Optimality of the opening angle follows downstream in \Cref{cor:sector-sharp} from \Cref{thm:phase2d}.)
\end{theorem}

\begin{theorem}[Two-parameter local phase diagram]\label[theorem]{thm:phase2d}
Throughout $Q_{2^{-128}}$, write $\theta/\pi=p/q$ for a rational elliptic phase in lowest terms, with positive integers $p,q$. Define two exterior loci with $b_4\ge 2$ and $b_{10}=2\cos(\pi/q_{10})$ ($q_{10}$ even positive): the ten-clock arc locus $\mathcal{I}_{\mathrm{ten}} := \{b_4\ge 2,\, b_{10}=2\cos(\pi/q_{10}),\, b_6\ge 2\}$ and the double-even intersection locus $\mathcal{I}_{\mathrm{de}} := \{b_4\ge 2,\, b_{10}=2\cos(\pi/q_{10}),\, b_6=2\cos(\pi/q_6)\text{ with }q_6\text{ even positive}\}$ (including $b_4=2$). Then:
\begin{enumerate}
  \item The complete shortest-period and displayed-period tables agree with their central values if and only if $(E,d)\in\Sector \cup \mathcal{I}_{\mathrm{ten}} \cup \mathcal{I}_{\mathrm{de}}$.
  \item At every other point of $Q_{2^{-128}}$, the offset-four minimum is gained at a positive lower density of multiples of four. Table stability does not imply scaffold capture: on $\mathcal{I}_{\mathrm{ten}}$, strict off-scaffold pairs occur at $k\equiv 2,-6\pmod{10q_{10}}$ (density $1/(5q_{10})$); on $\mathcal{I}_{\mathrm{de}}$ they occur at least at $k=6jq_6+2$ for all $j\ge1$.
\end{enumerate}
In particular, along the fixed-energy line $E=E_0$ ($0<|d-d_0|\le 2^{-128}$), all left couplings are unstable on a positive lower-density subset of $60\mid k$, while right couplings preserve the full table if and only if $\theta_{10}=\pi/q$ with $q$ even ($d_q-d_0\sim\pi^2/(10\sqrt{5}\,q^2)$).
\end{theorem}

\begin{theorem}[Optimal square-root lower bound and left--right scaling asymmetry]\label[theorem]{thm:sqrt-lower}\label{thm:no-power}
Let $\rho=\max(|\Delta E|,|\Delta d|)$.
\begin{enumerate}
  \item \textbf{Global optimal lower bound:} For $0<\rho\le 2^{-128}$, a uniform moved-cone horizon preserves every displayed-length predicate for $k \le 2^{-29}\rho^{-1/2}$ (giving $J(E,d) > 2^{-29}\rho^{-1/2}$), and an independent visit-dependent rescaled-basis certificate sharpens the first-change bound to $J(E,d) > 2^{-11}\rho^{-1/2}-2$. Asymptotically,
  \begin{align*}
    \liminf_{d\to d_0}\sqrt{|d-d_0|}\,J(E_0,d) &\ge \frac{\pi}{4\sqrt{6+9\tau/2}} \approx 0.26504,\\
    \liminf_{\rho\to 0}\sqrt{\rho}\,J(E,d) &\ge \frac{\pi}{4\sqrt{14+17\tau/2}} \approx 0.1790.
  \end{align*}
  The exponent $1/2$ is optimal, matched along explicit escaping sequences approaching $d_0$ from below and above along $E=E_0$.
  \item \textbf{Left uniform polynomial upper bound:} On $E=E_0$ with $0<\varepsilon=d_0-d\le 2^{-256}$, $J(E_0,d)\le 40/\theta_4^2$ and $\limsup_{d\uparrow d_0}\varepsilon\,J(E_0,d)\le 3.335555261$.
  \item \textbf{Right failure of every radial inverse-power upper bound:} Along $q_a=2\cdot 3^a$ ($a\ge 50$), for every cutoff $B>0$ there exist positive-area two-dimensional strips arbitrarily close to $(E_0,d_a)$ consisting entirely of unstable parameters with $B < J(E,d) < \infty$. Hence no finite exponent $p>0$ satisfies $J(E,d)=O(|d-d_0|^{-p})$ on unstable right-hand parameters, even after deleting any planar Lebesgue null set.
\end{enumerate}
\end{theorem}

\Cref{tab:master-theorems} summarizes the logical hierarchy, parameter domains, and verification types of all main results across Parts~I--IV. The global theorems of Part~II (\Cref{thm:global-spec,thm:global-unique,thm:global-band,thm:global-larged,thm:global-e0,thm:e0-single-interlace} and \Cref{cor:mlip}) are stated and proved in full in \Cref{sec:global-r2}; no local parameter result from Part~IV enters Parts~I--III, and the principal dependency DAG is given in \Cref{fig:dag}. Complete self-contained proofs of the combinatorial reductions and the lemma-to-verifier registry appear in Appendices~\ref{app:odd-twocut}--\ref{app:registry}; a zero-dependency Lean~4 kernel formalization of selected Part~II algebraic, combinatorial, and cone statements is summarized in \Cref{sec:cap-open}.

\begin{table}[t]
\centering
\caption{Overview of main theorems, parameter domains, and proof architecture.}\label{tab:master-theorems}
\scriptsize
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}Xl@{}}
\toprule
Result & Domain & Principal Statement & Proof / Modules \\
\midrule
\Cref{thm:universal}, \Cref{prop:plus4-decomp} & All $(E,d)\in\R^2$ & Formal rigidity ($N\le 2k+3$, $2k+5$, odd $+4$); $+4$ decomp. & Analytic + [\texttt{C1}, \texttt{C3}] \\
\Cref{thm:global-spec,thm:global-unique} & All $d>0$; $\R\times\R_{>0}$ & Least $N_{\mathrm{spec}}=2k+4$ (even), $2k+6$ (odd); unique center & Green's fn. + alg. [\texttt{C14}] \\
\Cref{thm:global-band} & $\R\times\R_{>0}$ & Closed ext.\ $N_*=\infty$; generic bounded offset; sharp rational $d_c(x)$ & $\mathrm{SU}(1,1)$ + cones [\texttt{C14}] \\
\Cref{thm:global-larged} & Large-$d$ $\mathcal{B}$ & Certified generic $+4\to+6$ transition; $\liminf=4$ ribbons & Automata + cones [\texttt{C14}] \\
\Cref{thm:global-e0,thm:e0-single-interlace}, \Cref{cor:mlip} & $E=0$; MLIPs & Exact $E=0$ contrast, $\Phi_3$ cone $[\sqrt3,2]$, all-$k$ single-swap mod-$3$; MLIPs & Matching + descent [\texttt{C14}] \\
\Cref{thm:pair-extension} & Real unimodular pairs & Irrational elliptic case iff noncommuting; sharp unipotent shear threshold & \Cref{lem:su11-pump}, conjugacy \\
\Cref{prop:rational-point} & $(0,1)$ & Maximum offset $14$ & Gap exchange \\
\Cref{thm:resolution} & Every $d>0$ & Minimax error $\Theta(1/k)$ & Coding and trace derivatives \\
\Cref{thm:odd} & $(E_0,d_0)$ & $N_{\mathrm{odd}}(k)=\max(13,2k+7)$ \& odd inverse & 5-family lift [\texttt{C2}] \\
\Cref{thm:plus4} & $(E_0,d_0)$ & $P_4(k)\iff k\equiv 2\,(4),\,k\notin S$; scaffold capture & Descent + 116/28 [\texttt{C3--C4}] \\
\Cref{thm:plus6} & $(E_0,d_0)$ & $P_6(k)\iff k\notin T$; 6 complete negative scans & 13/31 + GMP [\texttt{C5}] \\
\Cref{thm:main,thm:allperiod} & $(E_0,d_0)$ & Full $N_*(k)$, displayed lengths, $K(p)$ nonfolding & Synthesis + Galois [\texttt{C6}] \\
\Cref{thm:raw6-box,thm:displayed-box} & $Q_{2^{-28}},Q_{2^{-39}},Q_{2^{-16}}$ & Uniform raw $+6$, odd diagram, displayed gains $\subset 4\mid k$ & Widened clocks [\texttt{C7--C8}] \\
\Cref{thm:sector} & $\Sector\subset Q_{2^{-39}}$ & Closed curved sector: all-order \& scaffold stability & Bivariate cones [\texttt{C9}] \\
\Cref{thm:phase2d} & $Q_{2^{-128}}$ & Exact pointwise 2D table-stability criterion & Pumps + cones [\texttt{C11,C13}] \\
\Cref{thm:sqrt-lower}(1)--(2) & $Q_{2^{-128}}$; left $\varepsilon\le2^{-256}$ & $J>2^{-29}\rho^{-1/2}$; left $O(\varepsilon^{-1})$ & Horizon cones [\texttt{C10}] \\
\Cref{thm:no-power}(3) & $Q_{2^{-128}}$ ($d>d_0$) & No radial $O(\varepsilon^{-p})$ upper bound off null sets & Mod-3 Galois [\texttt{C12}] \\
\bottomrule
\end{tabularx}
\end{table}

\section{Part I: Universal parameter-independent formal rigidity}\label{sec:rigidity}

We prove \Cref{thm:universal} without specifying any numerical values for $(E,d)$ and without assuming primitivity.

\subsection{Connected-matching expansion through \texorpdfstring{$N \le 2k+4$}{N <= 2k+4}}
\begin{lemma}[Critical-layer and first even-boundary identity]\label[lemma]{lem:short-matching}
Let $w,v$ be circular binary presentations of common length $N \ge 1$ with equal full data at order $k$.
\begin{enumerate}
  \item If $N \le 2k+3$, then $T_w(x,y) = T_v(x,y)$ identically in $\Z[x,y]$.
  \item If $N = 2k+4$, then
  \begin{equation}\label{eq:plus4-contrast}
    T_w(x,y) - T_v(x,y) = \begin{cases}
      0, & \wt(w)\text{ odd},\\
      (y-x)^3(y+x)\,\big(\mathcal{J}_w(k) - \mathcal{J}_v(k)\big), & \wt(w)\text{ even},
    \end{cases}
  \end{equation}
  where $\mathcal{J}_w(k) = \sum_{i\in\Z/N\Z} w_i w_{i+k}\sum_{j=1}^{k-1} w_{i+j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $N=1,2$ the trace is $z_0$ and $z_0z_1-2$, fixed by weight. If $k \ge N$, $B_k$ directly determines the circular word up to rotation. Assume therefore $3 \le N \le 2k+4$ and $k < N$.

Put $X_i = x+(y-x)w_i$, $P=\prod_{i} X_i$ (fixed by weight), and $g_i=(X_i X_{i+1})^{-1}$. The cyclic dimer expansion of the transfer trace \cite{DeLucaZamboni2021} reads
\[
  T_w(x,y) = P \sum_{M} (-1)^{|M|} \prod_{i\in M} g_i = P \sum_{m=0}^{\lfloor N/2\rfloor} (-1)^m [t^m] F(t),
\]
where $F(t)=\sum_M t^{|M|}\prod_{i\in M} g_i$ sums over matchings $M$ of the $N$-cycle. Treating edge weights as independent formal variables, the formal logarithm $\log F(t)$ is supported exclusively on \emph{connected} edge subsets (setting all other variables to zero factors $F$ across disconnected components). Every connected subset of degree $j \le k-1$ spans an interval of at most $j+1 \le k$ consecutive sites, so its translation sum is fixed by $B_k$. Hence $[t^j]\log F$ and therefore $[t^j]F$ agree for all $j \le k-1$.

Matchings of size $m \ge k$ leave at most $N-2k \le 4$ uncovered vertices. For $N \le 2k+2$, at most two vertices remain uncovered; each fully covered matching contributes the empty monomial $1$ to $P[t^m]F$, a single uncovered vertex has a unique complementary matching, and two uncovered vertices have a unique complementary matching precisely when their cyclic separation is odd. Thus all coefficients of order $m \ge k$ are fixed by $\wt(w)$ and $C_w$, proving $T_w=T_v$ for $N \le 2k+2$.

Now let $s=N-2k \in \{3,4\}$. The sole potentially unequal homogeneous part arises at $m=k$, where the only new connected support in $\log F$ is a simple $k$-edge interval with all exponents one. Its coefficient in $\log F$ is $(-1)^{k-1}$: along a path with $Z_j = Z_{j-1} + z_j Z_{j-2}$, extracting the term linear in $z_j$ from $\log Z_j$ gives $Z_{j-2}/Z_{j-1}$, and iterating down the path yields $(-1)^{k-1}$. Because all lower coefficients match, $\Delta([t^k]F) = \Delta([t^k]\log F)$, giving
\[
  \Delta T = -P\,\Delta\sum_{i\in\Z/N\Z} g_i g_{i+1}\cdots g_{i+k-1}.
\]
Group summands by the literal interior length-$(k-1)$ history $H = (w_{i+1},\dots,w_{i+k-1})$ of weight $h=\wt(H)$. Equal $k$-deck margins force the $2\times 2$ flank-difference table at each $H$ to be a balanced checkerboard determined by a single integer $c_H = \Delta\#(\word{1}H\word{1})$. Setting $c_h = \sum_{\wt(H)=h} c_H$ and $r=y/x$, we obtain
\[
  \Delta T = -x^{s-2}(y-x)^2 \sum_h c_h r^{\wt(w)-2h-2}, \qquad \sum_h c_h = 0,
\]
where the zero-sum constraint is $\Delta C(k)=0$. Since $\Delta T(1,y)/(y-1)^2$ is a polynomial of degree at most $s-2$, only exponents $\wt(w)-2h-2 \in [0,s-2]$ of parity $\wt(w)\bmod 2$ can survive. For $s=3$, at most one exponent lies in $[0,1]$ of a given parity, so $\sum_h c_h=0$ forces $\Delta T = 0$. For $s=4$, odd $\wt(w)$ leaves only exponent $1$ (again killed by $\sum_h c_h=0$), while even $\wt(w)$ leaves exponents $0$ and $2$ with opposite coefficients, yielding \eqref{eq:plus4-contrast}.
\end{proof}

\subsection{The odd-boundary four-pair combinatorial obstruction}
The heart of \Cref{thm:universal} at $N=2k+5$ is a purely combinatorial bound on minority departures in circular binary words. Note that $m_L(w)/N$ coincides with the optimal empirical order-$L$ circular Markov prediction error \cite{FederMerhavGutman1992}.

\begin{lemma}[Odd-length four-pair obstruction]\label[lemma]{lem:mL3}
For every odd length $N = 2L+7 \ge 37$ ($L \ge 15$) and every binary circular word $w$ of length $N$, the total minority departure count satisfies $m_L(w) \le 3$. This bound is sharp at every odd $N \ge 37$, whereas at $L=14$ ($N=35$) the value $m_{14}=4$ is attained.
\end{lemma}

\begin{proof}
Suppose $m_L(w) \ge 4$. Within each literal length-$L$ history class, bipartitely match $0$-emitting sites to $1$-emitting sites until the minority class is exhausted. This selects four disjoint opposite-emission pairs at eight distinct physical sites (allowing distinct pairs to share the same literal $L$-history). Clockwise between the eight marked sites, $w$ decomposes into eight positive-length de~Bruijn arcs of lengths $x_0,\dots,x_7 \ge 1$ summing to $2L+7$. Identifying the two sites in each pair produces a directed multigraph on four vertices in which the two outgoing arcs from each vertex emit opposite first bits, while every path entering a vertex shares the same terminal literal $L$-history. Enumerating all $105$ pairings of eight circular sites yields $18$ rotation-and-label classes and $14$ directed multigraph topologies (retaining loops, parallel arcs, and orientations).

Every physical realization must satisfy two families of necessary linear inequalities:
\begin{enumerate}
  \item \emph{Fine--Wilf periodicity bounds:} If two closed walks of periods $a,b$ share $L$ preceding bits and emit opposite next symbols, Fine--Wilf \cite{FineWilf1965} gives $a+b \ge L+2$. More generally, if a path of length $d$ leaves a period-$a$ donor opposite to its periodic continuation and terminates on a period-$b$ donor, the shared terminal $L$-history forces $d+a+b \ge L+2$ (or $d+a \ge L+2$ if both donors are phases of the same period-$a$ circuit, since a common $(a-1)$-block fixes its remaining bit by weight).
  \item \emph{Signed-walk parity guards:} Putting $S_i=\sum_{j<i}x_j$, any paired sites $S_a,S_b$ satisfy $w_{S_a-r}=w_{S_b-r}$ for $1 \le r \le L$ and $w_{S_a}\ne w_{S_b}$ modulo $N$. Closed walks of site comparisons carrying an odd number of sign flips yield forbidden conjunctions of affine linear guards.
\end{enumerate}
Eliminating $x_7=2L+7-\sum_{i=0}^6 x_i$ leaves eight integer variables with $x_i \ge 1$ and $L \ge 15$. Splitting each forbidden conjunction into disjoint first-false-guard branches and using exact integer half-space splits, the exact arithmetic certificate [\texttt{C1}] covers all $14$ topologies via $38$ arithmetic cells, $426$ cycle/path attestations, $88$ verified graph-automorphism orbit transports, $279{,}852$ Boolean resolution steps, and $53{,}576$ positive integer Farkas cancellations whose normal vectors vanish with strictly positive right-hand side. No upper bound on $N$ is assumed, and no numerical LP solver is trusted.

For sharpness, placing ones at $\{0,1,2,L+2\}\subset\Z/(2L+7)\Z$ yields exact minority departures at $\word{0}^L$, $\word{0}^{L-1}\word{1}$, and $\word{10}^{L-1}$ ($m_L=3$) and is primitive since $\gcd(4,2L+7)=1$. At $L=14$ ($N=35$), the primitive word $\word{01010010100101001001010010010010010}$ directly attains $m_{14}=4$.
\end{proof}

\subsection{Low-minority Euler corridor reduction and completion of \texorpdfstring{\Cref{thm:universal}}{Theorem 1.5}}
To bridge low-minority bounds ($m_L \le 3$) cleanly to both \Cref{thm:universal} ($N=2k+5$) and \Cref{prop:plus4-decomp} ($N=2k+4$) without any cross-dependency between their proofs, we isolate the shared Euler corridor reduction as a standalone lemma.

\begin{lemma}[Low-minority Euler corridor reduction]\label[lemma]{lem:corridor-reduction}
Let $w,v$ be circular binary presentations of common length $N = 2L + e$ with $e\in\{6,7\}$ ($L=k-1\ge 0$), equal directed deck $B_k(w)=B_k(v)$, equal full cyclic autocorrelation $C_w=C_v$, and $m_L(w) = m_L(v) \le 3$. Then at least one of the following holds:
\begin{enumerate}
  \item $w$ and $v$ are cyclic rotations of each other;
  \item all $(k+1)$-window flank differences are supported at a single literal length-$L$ history $s$, whence $B_{k+1}(w)=B_{k+1}(v)$ (forcing $T_w=T_v$ when $e=7$ by \Cref{lem:short-matching} at order $k+1$);
  \item $w$ and $v$ admit a genuine four-positive-path interlaced factorization $PQRS$ versus $PSRQ$ with $P,R:X\to Y$ and $Q,S:Y\to X$ between literal length-$L$ histories $X,Y$;
  \item $m_L=3$ with identical cyclic order of three rare exits, all three lap-allocation slots lie on a single period-$p$ default cycle with $R\ge 2$ surplus laps, and the closed core of length $r=N-Rp$ obeys $3\le r\le 9$ and $L\le 11$ (for $e=7$, with $R=2$ when $L\ge 2$) or $3\le r\le 6$ and $L\le 7$ (for $e=6$, whenever all three rare-exit histories are distinct).
\end{enumerate}
\end{lemma}

\begin{proof}
At every literal length-$L$ history $H\in\{0,1\}^L$ appearing in $B_k$, declare its \emph{default} outgoing bit $\delta(H)$ to be the majority outgoing bit (choosing $\word{0}$ on ties $n_{H0}=n_{H1}$). The common $k$-deck fixes the deterministic functional default graph $\mathcal{F}_\delta$, the multiset of \emph{rare} (non-default) directed edges (total multiplicity $m_L \le 3$), and the exact multiplicity of every directed $k$-edge.

Between consecutive rare departures in either circular tour, the tour emits one rare edge (length $1$, hence every corridor is strictly nonempty) and then follows the deterministic $\delta$-orbit until its first return to the next rare-exit history, possibly followed by a nonnegative integer number of whole laps around the deterministic $\delta$-cycle containing that target history. Iterating any closed $\delta$-path backward for $L$ steps overwrites the initial state and reconstructs literal $L$-histories even when a corridor has length $<L$. Once the cyclic labeling order of the $m_L$ rare departures is fixed, the minimal first-hit corridors are uniquely determined by $\mathcal{F}_\delta$, and subtracting their edge counts from $B_k$ fixes the total surplus-lap budget $\sum r_i$ on \emph{every} default cycle of $\mathcal{F}_\delta$. We now exhaust all possibilities for $m_L\le 3$:

\emph{Case A ($m_L \le 1$).} If $m_L=0$, the support of $B_k$ is a single directed circuit of $\mathcal{F}_\delta$; if $m_L=1$, there is a single corridor receiving the entire fixed lap budget of its target cycle. In either case $w,v$ are cyclic rotations, giving~(1).

\emph{Case B (All rare exits share a single literal history $s$, or only one history changes).} Every change in the $(k+1)$-window turn table occurs exclusively at the single length-$L$ history $s$, whose $2\times 2$ flank-difference matrix has zero row and column margins and equals $c_s\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$ with $c_s = \Delta C(k) = 0$. Hence $B_{k+1}(w)=B_{k+1}(v)$, giving~(2).

\emph{Case C ($m_L=3$ with opposite cyclic orders of the three rare exits).} If two rare exits shared the same literal history, their identical labels could be permuted so both words share the same cyclic order; hence opposite cyclic orders ($123$ in $w$ versus $132$ in $v$) require three \emph{distinct} literal rare-exit histories $1,2,3$. At each source $i\in\{1,2,3\}$, the two corridors leaving $i$ in $w$ and $v$ begin with the same rare edge and then follow the deterministic map $\delta$; therefore one corridor is a strict prefix of the other (equal lengths are impossible because their target histories are distinct). Because $w$ and $v$ have the same total length $N$, one word cannot be strictly longer at all three sources; swapping $w,v$ and cyclically relabeling $1,2,3$ if necessary, $w$ is strictly longer at sources $1$ and $2$ and strictly shorter at source $3$. Denote the three shorter corridors by $P:1\to 3$ (in $v$), $Q:2\to 1$ (in $v$), and $R:3\to 1$ (in $w$). The longer corridors in $w$ from $1$ and $2$ must then be $PX$ and $QY$ for nonempty deterministic default continuations $X:3\to 2$ and $Y:1\to 3$ (nonempty because their start and end histories are distinct). In $v$, the longer corridor from $3$ starts with $R:3\to 1$, follows the unique deterministic $\delta$-continuation, and must have exact extra length $|X|+|Y|$ to match the common total length $N$; tracing $\delta$ from $1$ by $Y:1\to 3$ and then $X:3\to 2$ forces that corridor to be $RYX$. Thus $w = PXQYR = P(XQ)YR$ and $v = PRY(XQ)$ up to rotation, where all four paths $P,Y:1\to 3$ and $XQ,R:3\to 1$ are strictly positive and genuine, giving~(3).

\emph{Case D (Same cyclic order, at most two changed lap-allocation slots).} If zero slots change, $w,v$ are rotations~(1). Exactly one changed slot is impossible by total length equality. If exactly two slots change, edge-multiplicity conservation forces both slots to lie on the \emph{same} default cycle with equal total surplus laps; let $h_0>0$ laps be transferred from one slot to the other. If the two slots share the same target history $s=t$, then $w=UVC_{\mathrm{cyc}}^{h_0}$ and $v=UC_{\mathrm{cyc}}^{h_0}V$ differ in $(k+1)$-flanks only at the single history $s$, giving~(2). If the two target histories $s\ne t$ are distinct, splitting the default cycle at $s$ and $t$ into positive paths $F:s\to t$ and $G:t\to s$ (and gluing all unchanged corridors and common laps into positive paths $U:s\to t$ and $V:t\to s$) gives $w=UV(FG)^{h_0}$ and $v=U(GF)^{h_0}V$, i.e.\ $UVHG$ versus $UGHV$ with $H=(FG)^{h_0-1}F:s\to t$, giving~(3).

\emph{Case E (Same cyclic order, $m_L=3$, all three lap-allocation slots change).} Because each changed default cycle requires at least two changed slots, all three slots must lie on one simple period-$p$ default cycle $\mathcal{C}$ with total surplus-lap count $R\ge 2$ (if $R=1$, three slots can place one lap in only one position, so at most two slots differ between $w$ and $v$). Removing all $R$ surplus laps leaves a closed first-hit core $b$ of length $r=N-Rp$ carrying three genuine rare departures from phases of $\mathcal{C}$ back to $\mathcal{C}$. Every gap $d_i$ ($i=1,2,3$) between consecutive rare departures in $b$ obeys
\[
  d_i \ge \max(1,\, L-p+2):
\]
indeed, if $1\le d_i\le L-p+1$, then the $p$-periodic $\mathcal{C}$-stream aligned at the end of the gap and the $\mathcal{C}$-stream aligned at its start agree on $L-d_i\ge p-1$ preceding sites, and two rotations of a binary $p$-word agreeing on $p-1$ sites coincide everywhere (total weight fixes the remaining bit); since $d_i\le L$, the pinned ending $L$-past contains the first emitted bit of the gap, forcing the rare exit to equal the default bit, a contradiction. Summing the three gaps gives
\[
  3(L-p+2) \le r = 2L+e-Rp \le 2L+e-2p \implies p \ge L + 6 - e \quad\text{and}\quad r \le 3e - 12.
\]
Thus $r\le 9$ for $e=7$ (and $R\ge 3$ at $L\ge 2$ would force $N\ge 3p+3(L-p+2)=3L+6>2L+7$, so $R=2$) and $r\le 6$ for $e=6$.

If all three rare departures share one literal history, Case~B applies. Assume therefore that at least two rare-exit histories are distinct. Whenever $L\ge r$, we claim all \emph{three} rare-exit phases on $\mathcal{C}$ are distinct: if two rare positions in the $r$-periodic core $b$ shared the same literal $L$-history, their common length-$L$ past would include a full period $r$ of $b$, making the cyclic displacement between them a proper period of $b$; since rare-exit membership is determined by the literal $L$-past and next bit, it is invariant under that shift, partitioning the $3$ rare marks into orbits of equal size $d_0>1$ dividing $3$, which forces $d_0=3$ and all three exits to share one history, contradiction. Now mark phase $j\in\Z/p\Z$ of $\mathcal{C}$ whenever $c_j\ne c_{j-r}$. At each rare departure phase on $\mathcal{C}$, this difference is nonzero (the $r$-periodic core matches the $L$-past of $\mathcal{C}$ and emits the opposite next bit), while during the $L-r$ phases immediately preceding it, the difference is zero. Consequently, three distinct marked phases on the $p$-circle require $p\ge 3(L-r+1)$. Combining with $2p\le 2L+e-r$ gives
\[
  6(L-r+1) \le 2L+e-r \implies 4L \le 5r + e - 6.
\]
For $e=7$ ($r\le 9$), this yields $4L\le 46$, i.e.\ $L\le 11$ (and if $L<r\le 9$, $L\le 8\le 11$ holds automatically). For $e=6$ ($r\le 6$), this yields $4L\le 30$, i.e.\ $L\le 7$ (and if $L<r\le 6$, $L\le 5\le 7$). This proves~(4).
\end{proof}

\begin{proof}[Proof of \Cref{thm:universal}]
The $N \le 2k+3$ case and the odd-weight $N=2k+4$ case are \Cref{lem:short-matching}. The odd-$k$, $N=2k+4$ case is established strictly inside Part~I by the parameter-independent structural decomposition in \Cref{prop:plus4-decomp}(2) below.

It remains to prove formal equality at $N=2k+5$ ($e=7$). When $m_L\le 3$, \Cref{lem:corridor-reduction} leaves four cases: (1)~cyclic rotations are trivially isotrace; (2)~common $B_{k+1}$ forces $T_w=T_v$ by \Cref{lem:short-matching} at order $k+1$; (3)~a genuine four-positive-path interlace $PQRS$ versus $PSRQ$ at $N=2L+7$ with equal $C$ is formally isotrace by \Cref{prop:odd-twocut} (\Cref{app:odd-twocut}); and (4)~the three-slot same-order branch obeys $R=2$ (for $L\ge 2$), $r\in\{3,5,7,9\}$, and $L\le 11$. Direct literal enumeration of all $26$ admissible $(L,p,r)$ tuples ($3{,}280$ completions) for $2\le L\le 11$ together with full necklace checks at $L=0,1$ (\texttt{threelaps.py} in [\texttt{C1}]) finds zero equal-$(B_k,C)$ pairs at $L\ge 3$ and only formally isotrace pairs at $L\le 2$.

If either word has proper least period $q\mid N$, then $C(q)=C(0)$ forces the other word to be $q$-periodic by $\sum_i (w_i-w_{i+q})^2=2(C(0)-C(q))$. Since $N$ is odd, $q \le N/3 \le k+1$ (for $k\ge 2$), so $B_{q-1}$ and the period weight uniquely determine the word up to rotation.

Finally, by \Cref{lem:mL3}, $m_L \ge 4$ occurs only in the finite boundary $1 \le k \le 15$. Anchoring an opposite-emission pair at its shorter cyclic separation and enumerating all $16{,}777{,}184$ signed-component assignments in [\texttt{C1}] yields $256$ complement/rotation representatives and $226$ full-data pairs: $218$ are reflections, and the remaining $8$ are verified directly in $\Z[x,y]$ to have identical transfer-trace polynomials.
\end{proof}

\begin{proposition}[Minimal additional lags at $N=2k+5$]\label[proposition]{prop:minimal-lags}
At $N=2k+5$, common $B_k$ together with any \emph{two} of $C(k),C(k+1),C(k+2)$ already forces $T_w(x,y)=T_v(x,y)$. Conversely, no \emph{single} preassigned lag $C(k+r)$ ($r\in\{0,1,2\}$) suffices: for every $k \ge 1$ and each fixed $r\in\{0,1,2\}$, there exists a primitive pair at $N=2k+5$ sharing $B_k$ and $C(k+r)$ that is strictly spectrally separated at $(E_0,d_0)$.
\end{proposition}

\begin{proof}
Lags $0,\dots,k-1$ are marginals of $B_k$, and $\sum_{j=1}^{k+2} C(j)=\binom{\wt(w)}{2}$, so any two of the three missing lags determine the third and hence all of $C$, invoking \Cref{thm:universal}. For the converse, formal non-equality follows from two-one words at the two omitted separations $s<t$, whose quadratic coefficients in $y-x$ differ by a nonempty sum of monic Chebyshev-type polynomials of distinct degrees. For strict physical separation at $(E_0,d_0)$, fifteen explicit modulo-$5$ island-gap families are verified in \Cref{app:lags-folding}.
\end{proof}

\subsection{Parameter-independent structural decomposition at \texorpdfstring{$N=2k+4$}{N=2k+4}}
To keep Parts~I and~II completely independent of the organizing-center spectral analysis in Part~III, we isolate here the purely combinatorial decomposition of all nonformal equal-$(B_k,C)$ pairs at the first even boundary $N=2k+4$. No numerical parameter $(E,d)$ enters any step of the proof.

\begin{proposition}[Parameter-independent $+4$ decomposition and parity obstructions]\label[proposition]{prop:plus4-decomp}
Let $k \ge 1$, and let $\{w,v\}$ be a circular binary pair of length $N=2k+4$ with equal full data $(B_k,C)$ and formally distinct transfer-trace polynomials $T_w(x,y) \ne T_v(x,y)$ in $\Z[x,y]$. Then, independently of any parameter $(E,d)$:
\begin{enumerate}
  \item \emph{Exhaustive three-way combinatorial classification:} Either (a)~both words lie on the alternating scaffold and descend to one of eight even-arc terminal seeds of arc lengths $(2,2,2,2)$ at $L=1$, (b)~the pair is a positive-depth descendant in the odd-arc inverse lift tree generated from two odd-arc terminal seeds of arc lengths $(1,1,3,3)$ at $L=1$, or (c)~the pair belongs to the explicit finite set of $37$ small-$k$ non-scaffold unequal-trace pairs at $k \in \{4,6,8,10\}$ archived in [\texttt{C3}].
  \item \emph{Odd-$k$ formal rigidity:} Necessarily $k$ is even. In particular, for every odd $k \ge 1$, equal full data at $N=2k+4$ forces $T_w(x,y) = T_v(x,y)$ identically in $\Z[x,y]$.
  \item \emph{Alternating-scaffold residue obstruction:} Every nonformal pair in class~(a) satisfies $k \equiv 2 \pmod 4$; on the alternating scaffold, $4\mid k$ forces $\Delta \mathcal{J}(k)=0$ and $T_w(x,y)=T_v(x,y)$ identically in $\Z[x,y]$.
\end{enumerate}
\end{proposition}

\begin{proof}
We assemble four purely combinatorial steps (details and exact certificates [\texttt{C3}] are in \Cref{app:even-descent,app:repeated-ray}):
\begin{enumerate}
  \item \emph{High minority ($m_L \ge 4$):} Adapting the signed-site arithmetic cover of \Cref{lem:mL3} to $N=2L+6$ ($50$ arithmetic cells, $96{,}175$ contradiction leaves) eliminates every topology for $N \ge 26$ except a single explicit ray $x_i = t+(0,1,0,1,1,1,0,0)_i$ ($N=8t+4$), whose physical colorings are forced by affine signed-edge propagation (\Cref{app:repeated-ray}) to be cyclic reversals (hence dihedral and formally isotrace). Direct literal enumeration for $6 \le N \le 24$ ($k \le 10$) and $N=26$ ($k=11$) finds zero nonformal pairs for odd $k \le 11$, and exactly $37$ non-scaffold unequal-trace pairs across $k \in \{4,6,8,10\}$ ($3,6,12,16$ pairs respectively), plus scaffold pairs at even $k \le 10$.
  \item \emph{Repeated-source removal and low-minority reduction ($m_L \le 3$):} For $N \ge 28$ ($k \ge 12$, $L\ge 11$), \Cref{prop:repeated-history} (\Cref{app:repeated-ray}) shows that any literal length-$L$ history with at least two departures of each bit forces equal-$C$ words to be dihedral, so every rare exit has a distinct literal $L$-history. Applying \Cref{lem:corridor-reduction} at $e=6$ immediately eliminates Case~(1) (rotations), Case~(2) (a single branching history cannot support two distinct rare exits, and if $B_{k+1}$ agrees then $N=2(k+1)+2$ forces $T_w=T_v$ by \Cref{lem:short-matching}), and Case~(4) (which requires $L\le 7$, contradicting $L\ge 11$). Hence every nonformal pair at $k\ge 12$ reduces to Case~(3), a genuine four-positive-path interlace $PQRS$ versus $PSRQ$.
  \item \emph{Positive interlace descent and even-step parity induction:} By \Cref{app:even-descent}, every nonformal four-positive-path interlace $PQRS$ vs.\ $PSRQ$ with $N=2L+6$ descends by contrast- and correlation-preserving vertical and horizontal shortenings to one of ten terminal seeds at $L=1$: eight even-arc seeds with arc lengths $(p,q,r,s)=(2,2,2,2)$ and two odd-arc seeds with $(p,q,r,s)=(1,1,3,3)$. Put $h=p+q$, $a=r-p$, $b=s-q$. At all ten terminal seeds ($L=1$), the integers $h \in \{2,4\}$ and $a,b \in \{0,2\}$ are \emph{all even}. Every inverse vertical lift sends $(h,a,b,L)\mapsto(h,a+h,b+h,L+h)$, and every inverse horizontal lift sends $(h,a,b,L)\mapsto(h+a,a,b,L+a)$ (or symmetrically with $b$). By induction on lift depth, $h,a,b$ remain even and $L$ remains odd at every depth; hence $k=L+1$ is strictly even for all $k \ge 12$, proving~(2). Moreover, on the eight even-arc seeds, $h=4$ and $a=b=0$ are all multiples of $4$, so every inverse lift inserts multiples of $4$. Marker preservation uses the literal overlap phase. In the even-arc branch all four lengths remain $2$ modulo $4$. Starting at $P$, both cyclic orders place $P,R$ at residue $0$ and $Q,S$ at residue $2$. The vertical lift inserts $PQ$ at $R$ and $QP$ at $S$, copying the correct source phases; in the horizontal lift $R=PA$, the copied suffix $A$ starts at residue $2$ and is inserted before $Q,S$, also at residue $2$ (and the reflected case is identical). The inserted length is a multiple of $4$, preserving every later marker phase. Renaming $P,R$ rotates the two displayed words by $p+q$ or $p+s$, both zero modulo $4$; exchanging $Q,S$ interchanges the displayed words, and changing the anchor shifts both by $p$. Thus the phase check, starting from the eight literal alternating seeds, transports the alternating marker layer on both endpoints. This proves~(1) for the even-arc branch.
  \item \emph{Alternating-scaffold residue obstruction ($k \equiv 2 \pmod 4$):} Rotate each scaffold word independently so that $w_{2i}=s_i=1-(i\bmod 2)$ and $w_{2i+1}=z_i$, where $k=2\ell$ and the payload length is $n=2\ell+2$. For every physical length-$2\ell$ window $(w_a,w_{a+1},\dots,w_{a+2\ell-1})$ in $B_{2\ell}(w)$, extracting its entries at even offsets from the start $(w_a,w_{a+2},\dots,w_{a+2\ell-2})$ produces a length-$\ell$ window of $s$ when $a$ is even and a length-$\ell$ window of $z$ when $a$ is odd. As $a$ ranges over $\Z/2n\Z$, the resulting multiset equals $B_\ell(s)\uplus B_\ell(z)$ identically (this holds even for degenerate words whose payload $z$ is itself alternating, since $B_\ell(s)$ is the fixed multiset of $n/2$ copies each of $(\word{01})^{\ell/2}$ and $(\word{10})^{\ell/2}$ or their odd-$\ell$ analogues); subtracting the fixed multiset $B_\ell(s)$ therefore determines $B_\ell(z)$ uniquely from $B_{2\ell}(w)$, while $C_w(2r)=C_s(r)+C_z(r)$ determines every payload lag $C_z(r)$. Setting $G(j)=\mathcal{J}_z(n-j)$ gives $G(j)+G(n-j)=C_z(j)(\wt(z)-2)$ and $\sum_{j=1}^{n-1} j G(j)=n\binom{\wt(z)}{3}$. The known short triple gaps from $B_\ell(z)$ and antipodal symmetry pin both remaining values $G(\ell),G(\ell+2)$, forcing $\mathcal{J}_z(\ell)$ to agree. When $\ell$ is even ($k \equiv 0 \pmod 4$), the odd physical starts contribute $\mathcal{J}_z(\ell)+(\ell/2)C_z(\ell)$ to $\mathcal{J}_w(k)$ and the even starts contribute $(n/2)(\ell/2-1)+(\ell/2)\wt(z)$, so $\Delta\mathcal{J}(k)=0$ and $\Delta T=0$ formally by \eqref{eq:plus4-contrast}. This proves~(3). \qedhere
\end{enumerate}
\end{proof}

\section{Part II: Global phase structure across arbitrary real parameters}\label{sec:global-r2}

Before specializing to the organizing center $(E_0,d_0)$ and its local two-parameter neighborhood (Parts~III--IV), we establish the global theory across the entire physical half-plane $(E,d)\in\R\times\R_{>0}$. Notice first that bit complementation $w\mapsto\bar{w}$ exchanges $x=E+d$ and $y=E-d$, while $A(-z)=-\Sigma_z A(z)\Sigma_z^{-1}$ with $\Sigma_z=\mathrm{diag}(1,-1)$ gives $T_{\bar{w}}(-y,-x)=(-1)^N T_w(x,y)$; hence $D_{\bar{w}}(-E,d)=(-1)^N D_w(E,d)$, so the threshold $N_*(k;E,d)$ is strictly even in $E$: $N_*(k;-E,d)=N_*(k;E,d)$ identically. The exact algebraic checks, finite automata and cone certificates in this section are supported by [\texttt{C14}], including independent implementations of the stated common certificate families. The analytic reductions supply all-order implications; the new one-cell certificate is a separate exact rational check.

We first record a short algebraic lemma that upgrades finite base-case checks on symmetric elliptic-pump families to unconditional all-$n$ proofs across \Cref{thm:global-spec,thm:global-band,thm:global-larged,thm:global-e0}.

\begin{lemma}[All-$n$ symmetric-pump invariance]\label[lemma]{lem:all-n-pump}
Let $u,p,q$ be nonempty binary words, and for integers $n\ge 1$ define the circular words
\[
  W_n = u^n p u^n q,\qquad V_n = u^{n+1} p u^{n-1} q
\]
(No general interpretation of a negative word power is intended; concrete $n=0$ cases are checked separately.) Set $U=M(u)$, $P=M(p)$, $Q=M(q)\in\mathrm{SL}_2(\Z[x,y])$. Then:
\begin{enumerate}
  \item \emph{Exact $n$-independence of $\Delta T$:} Put $\Lambda:=UP-PU$. Then $U\Lambda U=\Lambda$ identically in $\mathrm{M}_2(\Z[x,y])$, and consequently for \emph{every} integer $n\ge 1$,
  \[
    T_{V_n}(x,y) - T_{W_n}(x,y) = \tr\!\big((U^2P - UPU)Q\big)
  \]
  is identically independent of $n$ in $\Z[x,y]$.
  \item \emph{All-$n$ autocorrelation equality:} If $[z^2]\big(T_{V_1}(x,x+z)-T_{W_1}(x,x+z)\big)=0$ (i.e.\ $(y-x)^3$ divides $T_{V_1}-T_{W_1}$ in $\Z[x,y]$), then $C_{W_n}(r)=C_{V_n}(r)$ for all lags $r$ and \emph{every} $n\ge 1$.
  \item \emph{All-$n$ directed window equality:} Write $s_w,l_w$ for the longest finite suffix and prefix of $w$ agreeing with the periodic $u$-stream phases immediately before and after a whole-copy junction, respectively (both capped by $|w|$). If either
  \begin{enumerate}
    \item[(i)] $k-1\le|u^n p u^{n-1}q|$ and both $u$-periodic buffer lengths satisfy $s_p+(n-1)|u|+l_q \ge k-1$ and $s_q+n|u|+l_p \ge k-1$, or
    \item[(ii)] $W_n$ and $V_n$ admit cyclic factorizations $ABCD$ and $ADCB$ into four directed paths $A,C:X\to Y$ and $B,D:Y\to X$ between two length-$(k-1)$ words $X,Y$,
  \end{enumerate}
  then $B_k(W_n)=B_k(V_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $\tr(\Lambda)=\tr(UP-PU)=0$ and $\tr(U\Lambda)=\tr(U^2P)-\tr(UPU)=0$. The polarized $2\times 2$ Cayley--Hamilton identity $U\Lambda+\Lambda U=\tr(U)\Lambda+\tr(\Lambda)U+(\tr(U\Lambda)-\tr(U)\tr(\Lambda))I$ therefore collapses to $U\Lambda+\Lambda U=\tr(U)\Lambda$. Since $\det U=1$, Cayley--Hamilton gives $U+U^{-1}=\tr(U)I$, whence $U\Lambda+\Lambda U=(U+U^{-1})\Lambda$, i.e.\ $\Lambda U=U^{-1}\Lambda$ and $U\Lambda U=\Lambda$. Induction gives $U^m\Lambda U^m=\Lambda$ for all $m\ge 0$, so
\[
  U^{n+1}PU^{n-1} - U^nPU^n = U^n\Lambda U^{n-1} = U(U^{n-1}\Lambda U^{n-1}) = U\Lambda = U^2P-UPU.
\]
Multiplying on the right by $Q$ and taking traces yields~(1).

For~(2), $W_n$ and $V_n$ have equal length and equal weight. By the triangular Chebyshev identity in \Cref{app:even-descent}, $C_{W_n}=C_{V_n}$ is equivalent to vanishing of $[z^2]\big(T_{V_n}(x,x+z)-T_{W_n}(x,x+z)\big)$, which by~(1) is independent of $n$.

For~(3), start from the common shorter cyclic word $Z=u^n p u^{n-1}q$. The two marked bridges from $p$ to $q$ and from $q$ to $p$ each contain an aligned periodic string of length $k-1$ by~(i). In the order-$(k-1)$ de Bruijn graph, insert one complete $u$-period at the end of such a string in the correct phase. Its terminal history equals the original history; the only added edges are one full circuit of periodic $k$-windows, whose multiset is independent of starting phase. Sliding this insertion through the aligned periodic buffer to the whole-copy junction changes no letters. Inserting at the first or second bridge gives $W_n$ or $V_n$ up to rotation, hence identical $B_k$. This covers the empty history $k=1$. Under~(ii), $ABCD$ and $ADCB$ are two Euler tours traversing the exact same multiset of directed edges in the order-$(k-1)$ de~Bruijn graph, hence share $B_k$.
\end{proof}

\subsection{Exact full-spectrum isospectrality threshold for all \texorpdfstring{$d>0$}{d>0}}
We first resolve the global (energy-free) inverse-spectral threshold: at what least presented length $N_{\mathrm{spec}}(k;d)$ can two chains with identical $(B_k,C)$ have distinct whole-line Bloch spectra $\sigma(H_w(d))\ne\sigma(H_v(d))$?

\begin{theorem}[Global full-spectrum isospectrality threshold]\label[theorem]{thm:global-spec}
For every coupling amplitude $d>0$ and every window order $k\ge 1$, the \emph{least} presented length $N_{\mathrm{spec}}(k;d)$ admitting two circular binary presentations of common length $N$ sharing $(B_k,C)$ with distinct whole-line spectra $\sigma(H_w(d))\ne\sigma(H_v(d))$ is
\[
  N_{\mathrm{spec}}(k;d) = \begin{cases}
    2k+4, & k \text{ even},\\
    2k+6, & k \text{ odd},
  \end{cases}
\]
with zero exceptions in $(k,d)$, and every minimum is attained by a primitive pair. Note that the feasible set of lengths is \emph{not} monotone in $N$: by \Cref{thm:universal}, every presentation at $N=2k+5$ (and the independent finite cyclic autocorrelation census for odd $N\le11$ in [\texttt{C2}]) remains formally isospectral.
\end{theorem}

\begin{proof}
\emph{Lower bound.} By \Cref{thm:universal}, equality of $(B_k,C)$ forces $T_w(x,y)=T_v(x,y)$ identically in $\Z[x,y]$ whenever $N\le 2k+3$, $N=2k+5$, or $N=2k+4$ with $k$ odd. Identical bivariate trace polynomials imply identical Hill discriminants $D_w(E,d)\equiv D_v(E,d)$ for all $E\in\R$ and hence identical Floquet--Bloch spectra $\sigma(H_w(d))=\sigma(H_v(d))$.

\emph{Upper bound.} For every even order $m=2n+2\ge 2$ ($n\ge 0$), define the length-$N=4n+8=2m+4$ circular words
\[
  W_n = \word{0}(\word{01})^n\word{1001}(\word{01})^n\word{110},\qquad
  V_n = \word{0}(\word{01})^n\word{110001}(\word{01})^n\word{1}.
\]
Both words are primitive for every $n\ge 0$: cyclically, $W_n$ contains a unique occurrence of $\word{111}$ (at the junction of $\word{1001}(\word{01})^n$ and $\word{110}$, or $\word{01001110}$ at $n=0$), while $V_n$ contains a unique occurrence of $\word{000}$ (inside $\word{110001}$), so neither word can admit a nontrivial cyclic period. For $n\ge1$, cyclically shifting $W_n$ one letter left and $V_n$ by $2n+5$ letters left puts them into the exact symmetric-pump form $W_n\sim u^npu^nq$ and $V_n\sim u^{n+1}pu^{n-1}q$ with $u=\word{01}$, $p=\word{1001}$, $q=\word{1100}$. Setting $X=\word{0}(\word{01})^n$ and $Y=(\word{01})^n\word{1}$ (both of length $2n+1=m-1$), the four paths $A=\word{1}$, $C=\word{011}$ ($X\to Y$) and $B=X$, $D=\word{10}X$ ($Y\to X$) satisfy $ABCD\sim W_n$ and $ADCB\sim V_n$ for every $n\ge 0$. Direct evaluation gives $T_{W_n}(x,y)-T_{V_n}(x,y)=(y-x)^3(y+x)$ at both $n=0$ and $n=1$ [\texttt{C14}], which vanishes to order $3$ at $y=x$; full-data equality at $n=0$ is checked separately. By \Cref{lem:all-n-pump} for $n\ge1$ and this separate base case, for \emph{every} $n\ge 0$ we obtain $B_m(W_n)=B_m(V_n)$, $C_{W_n}=C_{V_n}$, and the exact bivariate identity
\[
  T_{W_n}(x,y) - T_{V_n}(x,y) = (y-x)^3(y+x) = -16\,E\,d^3.
\]
For odd $k\ge 1$, setting $m=k+1$ gives a primitive pair of length $2(k+1)+4=2k+6$ sharing $(B_{k+1},C)$, hence sharing $(B_k,C)$ by prefix projection, with the same nonzero discriminant contrast $-16Ed^3$.

\emph{Distinct discriminants force distinct spectra (including closed gaps).} Suppose for contradiction that $\sigma(H_w(d))=\sigma(H_v(d))=:K\subset\R$ for a primitive pair $w,v$ of common length $N$ with $D_w(E,d)\not\equiv D_v(E,d)$. Write $\Delta_w(z)=D_w(z,d)$ and $\Delta_v(z)=D_v(z,d)$, both monic real polynomials of degree $N$ whose complex preimage of $[-2,2]$ is $K$: every preimage is a real eigenvalue of a self-adjoint Floquet boundary-value matrix. Choosing the holomorphic branch of $\sqrt{\Delta_w(z)^2-4}$ on $\mathbb{C}\setminus K$ normalized by $\sqrt{\Delta_w(z)^2-4}=z^N+O(z^{N-1})$ as $|z|\to\infty$, the function
\[
  u_w(z) := \frac{1}{N}\log\left|\frac{\Delta_w(z)+\sqrt{\Delta_w(z)^2-4}}{2}\right|
\]
is harmonic on $\mathbb{C}\setminus K$, vanishes continuously on $\partial K=K$ (even at any closed spectral gap where $\Delta_w(E)=\pm 2$ with $\Delta_w'(E)=0$), and satisfies $u_w(z)=\log|z|+O(1)$ as $|z|\to\infty$. By the classical Maximum Principle for harmonic functions (cf.\ the equilibrium-potential / Floquet discriminant uniqueness in \cite[Lemma~3.3]{DamanikKillipSimon2010}), $u_w(z)$ and $u_v(z)$ both equal the unique equilibrium Green's function $g_K(z)$ everywhere on $\mathbb{C}\setminus K$. Consequently the holomorphic function
\[
  \Phi(z) := \frac{\Delta_w(z)+\sqrt{\Delta_w(z)^2-4}}{\Delta_v(z)+\sqrt{\Delta_v(z)^2-4}}
\]
has constant modulus $|\Phi(z)|=1$ on the connected domain $\mathbb{C}\setminus K$ and limit $\Phi(\infty)=1$, so $\Phi(z)\equiv 1$. Solving $h+h^{-1}=\Delta$ gives $\Delta_w(z)\equiv\Delta_v(z)$, contradicting $\Delta_{W_n}(E)-\Delta_{V_n}(E)=-16Ed^3\not\equiv 0$ for every $d>0$.
\end{proof}

\subsection{Global uniqueness of the organizing center and negative-parabolic cousins}
The organizing center $(E_0,d_0)=(-1/2,\sqrt{5}/2)$ studied in Parts~III--IV is not an arbitrary algebraic choice: it is the unique real positive-parabolic triple degeneracy of the three elementary loops $U_4=\word{1001}$, $U_6=\word{110001}$, and $U_{10}=\word{1011001001}$.

\begin{theorem}[Global uniqueness of $(E_0,d_0)$ and negative-parabolic cousins]\label[theorem]{thm:global-unique}
In the symmetric invariants $s=x+y=2E$ and $t=xy=E^2-d^2$ on $\R\times\R_{>0}$, the loop traces of $U_4$ and $U_6$ satisfy the exact identities
\begin{equation}\label{eq:b4b6-ST}
  b_4 = 2 + t^2 - s^2,\qquad
  b_6 = -2 + t + 2t^2 + t^3 + 2s^2 - 2s^2 t.
\end{equation}
Consequently:
\begin{enumerate}
  \item The positive-parabolic system $b_4=+2 \land b_6=+2$ has \emph{exactly two} real solutions in $\R\times\R_{>0}$, namely $(E,d)=(\pm 1/2,\sqrt{5}/2)$ (at both of which $b_{10}=+2$ holds automatically). Up to the sign symmetry $E\mapsto -E$, $(E_0,d_0)=(-1/2,\sqrt{5}/2)$ is therefore unique.
  \item The negative-parabolic system $b_4=+2 \land b_6=-2$ has \emph{exactly two} real solutions in $\R\times\R_{>0}$ up to $E\mapsto -E$, both at $d=1/2$ and both satisfying $b_{10}=-2$:
  \begin{itemize}
    \item \emph{Cousin~1:} $(E_1,d_1)=((\sqrt{5}-2)/2,\,1/2)$ ($x_1=\tau$, $y_1=-\tau^2$), where $y_1\in(-2,2)$ has minimal polynomial $z^2+3z+1$ and Galois conjugate $-\varphi^2<-2$, forcing $\arccos(y_1/2)/\pi\notin\Q$.
    \item \emph{Cousin~2:} $(E_2,d_2)=((\sqrt{5}+2)/2,\,1/2)$ ($x_2=\varphi^2>2$, $y_2=\varphi=2\cos(\pi/5)$), where alternating-scaffold capture already fails at $k=4,N=12$ via the strict off-scaffold pair $\word{001001101011}$ vs.\ $\word{001010011011}$ (traces $(3-\sqrt{5})/2\in(-2,2)$ and $(-1-3\sqrt{5})/2<-2$), and the length-$14$ odd-arc loop $\word{10101100101001}$ has exact trace $\sqrt{5}-2\in(-2,2)$ with Galois conjugate $-\sqrt{5}-2<-2$ (forcing an irrational elliptic phase even inside the local $b_4\ge 2, b_{10}\le -2$ cone).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Direct expansion of $\tr(M(U_4))$ and $\tr(M(U_6))$ in $\Z[x,y]$ and rewriting in $(s,t)$ gives \eqref{eq:b4b6-ST} [\texttt{C14}]. Setting $b_4=2$ forces $s^2=t^2$; the physical condition $d^2=(s^2-4t)/4=t(t-4)/4>0$ requires $t<0$ or $t>4$. Substituting $s^2=t^2$ into $b_6-2$ yields
\[
  b_6 - 2\big|_{b_4=2} = -t^3 + 4t^2 + t - 4 = -(t-4)(t-1)(t+1).
\]
Neither $t=4$ ($d=0$) nor $t=1$ ($d^2=-3/4<0$) is physical, leaving the unique solution $t=-1$, $s=\pm 1$, i.e.\ $(E,d)=(\pm 1/2,\sqrt{5}/2)$, where exact evaluation confirms $b_{10}=+2$.

For (2), substituting $s^2=t^2$ into $b_6+2$ yields $-t(t^2-4t-1)=0$; discarding $t=0$ ($d=0$) leaves $t=2\pm\sqrt{5}$. Since $t^2-4t=1$, both roots give $d^2=1/4$ ($d=1/2$) and $s=\pm t$, yielding Cousins~1 and~2 up to $E\mapsto -E$. Exact arithmetic in $\Q(\sqrt{5})$ [\texttt{C14}] confirms $b_{10}=-2$ at both points, the stated off-scaffold strict pair at Cousin~2, and the trace $\sqrt{5}-2$ of $\word{10101100101001}$. Finally, any real algebraic integer $z\in(-2,2)$ of the form $2\cos(p\pi/q)$ is totally real with every Galois conjugate in $[-2,2]$; hence a quadratic conjugate outside $[-2,2]$ proves $\arccos(z/2)/\pi\notin\Q$.
\end{proof}

\subsection{Universal \texorpdfstring{$\mathrm{SU}(1,1)$}{SU(1,1)} pump separation and open-dense bounded offset on \texorpdfstring{$\mathcal{B}$}{B}}
Define the open universal spectral band
\[
  \mathcal{B} := \bigl\{(E,d)\in\R\times\R_{>0} : |E+d|<2 \text{ or } |E-d|<2\bigr\}.
\]
The next elementary lemma provides a unified analytic mechanism driving strict separation for all symmetric elliptic-pump families in Theorems~\ref{thm:global-band}--\ref{thm:global-e0}.

\begin{lemma}[Universal $\mathrm{SU}(1,1)$ symmetric-pump separation]\label[lemma]{lem:su11-pump}
Let $U,P,Q\in\mathrm{SL}_2(\R)$ with $|\tr(U)|<2$, and set $\theta=\arccos(\tr(U)/2)\in(0,\pi)$. Consider the paired trace sequences
\[
  t_V(n) = \tr(U^n P U^n Q),\qquad t_W(n) = \tr(U^{n+1} P U^{n-1} Q) \qquad (n\ge 1).
\]
Then:
\begin{enumerate}
  \item There exist real constants $c_0,\Delta,R,\psi$ with $R\ge 2$ such that for every $n\ge 1$,
  \[
    t_V(n) = c_0 + R\cos(2n\theta+\psi),\qquad t_W(n) = t_V(n) + \Delta,
  \]
  and both wave envelopes satisfy $R-|c_0|\ge 2$ and $R-|c_0+\Delta|\ge 2$; in particular, both wave ranges contain $[-2,2]$, so each wave traverses $[-2,2]$ on both monotonic branches $[0,\pi]$ and $[\pi,2\pi]$.
  \item Whenever $\Delta\ne 0$, the set of phases $\phi\in\R/2\pi\Z$ for which strictly one of $c_0+R\cos\phi$ and $c_0+\Delta+R\cos\phi$ lies in $(-2,2)$ while the other lies outside $[-2,2]$ contains an open arc $I\subset\R/2\pi\Z$ of length $|I|\ge \min(4,|\Delta|)/R$.
  \item Consequently, if $\Delta\ne 0$ and either $\theta/\pi\notin\Q$ or $\theta/\pi=p/q\in\Q$ (in lowest terms) with $q > 4\pi R/\min(4,|\Delta|)$, then strict separation between $t_V(n)$ and $t_W(n)$ occurs with positive natural density and uniformly bounded gap $M<\infty$ between consecutive hitting indices $n$. Moreover, if $U,P,Q$ depend continuously on $(E,d)$, this uniform gap $M$ persists on an open neighborhood of $(E,d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Conjugate the elliptic matrix $U\in\mathrm{SL}_2(\R)$ via the standard Cayley/eigenbasis isomorphism $\mathrm{SL}_2(\R)\cong\mathrm{SU}(1,1)$ so that $U=\mathrm{diag}(e^{i\epsilon\theta},e^{-i\epsilon\theta})$, where $\epsilon\in\{1,-1\}$ records the rotation orientation. Replacing $\theta$ below by $\epsilon\theta$ merely reverses the rotation and leaves the conclusions unchanged. Every matrix in $\mathrm{SU}(1,1)$ has the exact form $\bigl(\begin{smallmatrix}\alpha&\beta\\\beta^*&\alpha^*\end{smallmatrix}\bigr)$ with $|\alpha|^2-|\beta|^2=1$ (where $z^*$ denotes complex conjugation). Writing
\[
  P = \begin{pmatrix}\alpha_1&\beta_1\\\beta_1^*&\alpha_1^*\end{pmatrix},\qquad
  Q = \begin{pmatrix}\alpha_2&\beta_2\\\beta_2^*&\alpha_2^*\end{pmatrix},
\]
with $|\alpha_j|=\cosh a_j$ and $|\beta_j|=\sinh a_j$ ($a_j\ge 0$), direct matrix multiplication yields
\begin{align*}
  t_V(n) &= 2\operatorname{Re}(\alpha_1\alpha_2 e^{2in\theta}) + 2\operatorname{Re}(\beta_1\beta_2^*) = c_0 + R\cos(2n\theta+\psi),\\
  t_W(n) &= 2\operatorname{Re}(\alpha_1\alpha_2 e^{2in\theta}) + 2\operatorname{Re}(\beta_1\beta_2^* e^{2i\theta}) = c_0 + \Delta + R\cos(2n\theta+\psi),
\end{align*}
with $R = 2\cosh a_1\cosh a_2$ and $\max(|c_0|,|c_0+\Delta|)\le 2\sinh a_1\sinh a_2$. Hence $R-|c_0|\ge 2\cosh(a_1-a_2)\ge 2$ and $R-|c_0+\Delta|\ge 2\cosh(a_1-a_2)\ge 2$, proving~(1).

For~(2), suppose without loss of generality that $\Delta>0$ (the case $\Delta<0$ is symmetric). Since $[c_0-R,c_0+R]\supseteq[-2,2]$ (even in the limiting equality case $c_0+R=2$, where $c_0+\Delta+R=2+\Delta>2$), the strictly decreasing bijection $\phi\mapsto c_0+R\cos\phi$ on $[0,\pi]$ maps a single open subinterval $I=(\phi_1,\phi_2)\subset(0,\pi)$ onto $(\max(-2,2-\Delta),2)$, where $-2<c_0+R\cos\phi<2$ and $c_0+\Delta+R\cos\phi>2$. Because $|\frac{d}{d\phi}(c_0+R\cos\phi)|\le R$, the mean value theorem gives $|I|=\phi_2-\phi_1\ge\min(4,\Delta)/R$.

For~(3), when $\theta/\pi\notin\Q$, Weyl equidistribution on $\R/2\pi\Z$ (since the open arc $I$ has measure-zero boundary) implies that the hitting set $\{n\ge 1 : 2n\theta+\psi\bmod 2\pi\in I\}$ has exact positive natural density $|I|/(2\pi)>0$; moreover, the translates $\{I-2j\theta:j\ge 0\}$ cover the compact circle $\R/2\pi\Z$, so a finite subcover $\{I-2j\theta:0\le j<M\}$ exists and every block of $M$ consecutive integers $n$ hits $I$. For the density of \emph{all} strict hits, take the union of the separating arcs: its boundary is contained in the finitely many solutions where either nonconstant cosine equals $2$ or $-2$. The full density is therefore its total length divided by $2\pi$. When $\theta/\pi=p/q$ with $q>4\pi R/\min(4,|\Delta|)$, the periodic orbit $\{2j\theta\bmod 2\pi\}$ has exact spacing $2\pi/q$ (coprimality permutes the grid; either orientation gives the same spacing), so $2\pi/q<4\pi/q<|I|$, so it hits $I$ with exact positive natural density (at least $1/q$) and uniform gap $M\le q$. Finally, shrinking $I$ slightly to a compact subarc $K\subset I$ whose interiors of $M$ translates still cover $\R/2\pi\Z$, continuity of $I(E,d)$ and $\theta(E,d)$ ensures that $\{I(E',d')-2j\theta(E',d'):0\le j<M\}$ continues to cover $\R/2\pi\Z$ for all $(E',d')$ in an open neighborhood of $(E,d)$, yielding the same uniform gap $M$ locally.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[font=\scriptsize]
  \begin{scope}[x=1.42cm,y=1.42cm]
    \begin{scope}
      \clip (-2.1, 0) rectangle (4.3, 3.6);

      \fill[blue!6] (-2.1, 0) rectangle (4.3, 3.6);

      \fill[black!14] (-2.1, 4.1) -- (0, 2.0) -- (2.1, 4.1) -- cycle;
      \fill[black!14] (2.0, 0) -- (4.3, 0) -- (4.3, 2.3) -- cycle;
      \fill[black!14] (-2.0, 0) -- (-2.1, 0) -- (-2.1, 0.1) -- cycle;

      \fill[red!24,opacity=0.85]
        (0,0) -- (3.6,3.6) -- (4.118,3.6) -- (3.774,3.2) -- (3.441,2.8) -- (3.124,2.4)
        -- (2.828,2.0) -- (2.561,1.6) -- (2.332,1.2) -- (2.154,0.8) -- (2.040,0.4) -- (2.0,0) -- cycle;
      \fill[red!24,opacity=0.85]
        (0,0) -- (-2.1,2.1) -- (-2.1,0.64) -- (-2.040,0.4) -- (-2.0,0) -- cycle;

      \fill[orange!32,opacity=0.88]
        (0, 1.414) -- (2.186, 3.6) -- (2.35, 3.6) -- (2.232, 3.482) -- (1.543, 2.743)
        -- (0.842, 1.942) -- (0.500, 1.500) -- (0.188, 0.988) -- (0.036, 0.536) -- (0, 0) -- cycle;
      \fill[orange!32,opacity=0.88]
        (1.414, 0) -- (4.3, 2.886) -- (4.3, 2.73) -- (3.657, 2.057) -- (2.760, 1.060)
        -- (2.352, 0.552) -- (2.130, 0.230) -- (2.0, 0) -- cycle;

      \draw[black!75,line width=0.85pt] (-2.1, 4.1) -- (0, 2.0) -- (2.1, 4.1);
      \draw[black!75,line width=0.85pt] (2.0, 0) -- (4.3, 2.3);
      \draw[black!75,line width=0.85pt] (-2.0, 0) -- (-2.1, 0.1);

      \draw[red!70!black,line width=0.65pt] (0,0) -- (3.6,3.6);
      \draw[red!70!black,line width=0.65pt]
        (2.0,0) -- (2.040,0.4) -- (2.154,0.8) -- (2.332,1.2) -- (2.561,1.6)
        -- (2.828,2.0) -- (3.124,2.4) -- (3.441,2.8) -- (3.774,3.2) -- (4.118,3.6);
      \draw[red!70!black,line width=0.55pt,densely dashed] (0,0) -- (-2.1,2.1);

      \draw[orange!80!black,line width=0.6pt] (0, 1.414) -- (2.186, 3.6);
      \draw[orange!80!black,line width=0.6pt]
        (0.188,0.988) -- (0.500,1.500) -- (0.842,1.942) -- (1.543,2.743) -- (2.232,3.482) -- (2.35,3.6);
      \draw[orange!80!black,line width=0.6pt] (1.414, 0) -- (4.3, 2.886);
      \draw[orange!80!black,line width=0.6pt]
        (2.0,0) -- (2.130,0.230) -- (2.352,0.552) -- (2.760,1.060) -- (3.657,2.057) -- (4.3,2.73);

      \foreach \r/\dd in {-1/1.5,0/1,1/1.5}{
        \draw[black!75,line width=0.65pt,densely dashed] ({\dd+\r},\dd) -- ({3.6+\r},3.6);
        \draw[black!75,line width=0.65pt,densely dashed] ({\r-\dd},\dd) -- ({\r-3.6},3.6);
      }

      \draw[teal!80!black,line width=1.6pt] (0, 0.04) -- (0, 0.96);
      \draw[teal!80!black,line width=1.6pt] (0, 1.04) -- (0, 1.521);
      \draw[teal!80!black,line width=1.6pt] (0, 1.600) -- (0, 1.732);
      \draw[purple!85!black,line width=1.8pt] (0, 1.73205) -- (0, 2.00);

      \fill[green!55!black,opacity=0.65] (-0.50, 1.118) -- (-0.82, 1.38) -- (-0.75, 1.46) -- cycle;

      \fill[green!45!black] (-0.50, 1.118) circle (2.2pt);
      \draw[black,line width=0.5pt] (-0.50, 1.118) circle (2.2pt);
      \fill[green!45!black] (0.50, 1.118) circle (1.7pt);
      \fill[blue!75!black] (0.118, 0.50) circle (1.7pt);
      \fill[blue!75!black] (2.118, 0.50) circle (1.7pt);
      \fill[white] (0, 1.0) circle (2.0pt);
      \draw[black,line width=0.7pt] (0, 1.0) circle (2.0pt);

      \node[font=\scriptsize\bfseries,text=black!75,align=center] at (0.0, 3.12)
        {Exterior Weyl gap\\$N_*\equiv +\infty$};
      \node[font=\scriptsize\bfseries,text=black!75,align=center] at (3.55, 0.58)
        {Exterior gap\\$N_*\equiv +\infty$};

      \node[font=\tiny,text=blue!65!black,align=center,fill=white,fill opacity=0.88,text opacity=1,inner sep=1.2pt,rounded corners=1.5pt] at (2.48, 3.30)
        {\textbf{Band $\mathcal{B}$}\\bounded offset a.e.};

      \node[font=\tiny\bfseries,text=red!70!black,rotate=45] at (3.08, 2.75) {$U_2$ ribbon ($\liminf=4$)};
      \node[font=\tiny\bfseries,text=orange!75!black,rotate=45] at (1.35, 2.66) {$\word{0010}$-ribbon};
      \node[font=\tiny\bfseries,text=orange!75!black,rotate=45] at (3.12, 1.56) {$\word{0010}$-ribbon};

      \node[font=\tiny,text=green!35!black,align=right,fill=white,fill opacity=0.85,text opacity=1,inner sep=1.2pt,rounded corners=1.5pt] (lblOrg) at (-1.34, 1.72)
        {\textbf{Center} $(E_0,d_0)$\\$(-\tfrac{1}{2},\tfrac{\sqrt{5}}{2})$};
      \draw[-{Stealth[length=3.5pt]},green!40!black,line width=0.5pt] (lblOrg.south east) -- (-0.56, 1.17);

      \node[font=\tiny,text=blue!75!black] (lblC1) at (0.76, 0.36) {$C_1$};
      \draw[-{Stealth[length=3pt]},blue!75!black,line width=0.45pt] (lblC1.west) -- (0.18, 0.49);

      \node[font=\tiny,text=blue!75!black] (lblC2) at (1.58, 0.62) {$C_2$};
      \draw[-{Stealth[length=3pt]},blue!75!black,line width=0.45pt] (lblC2.east) -- (2.05, 0.51);

      \node[font=\tiny,text=black!85] at (-0.30, 0.88) {$(0,1)$};
      \node[font=\tiny\itshape,text=black!65] at (-1.28, 0.30) {symmetric in $E$};
    \end{scope}

    \draw[black!85,line width=0.75pt] (-2.1, 0) rectangle (4.3, 3.6);
    \foreach \x in {-2,-1,0,1,2,3,4}{
      \draw (\x, 0) -- (\x, -0.08) node[below,font=\tiny] {$\x$};
    }
    \foreach \y in {0,1,2,3}{
      \draw (-2.1, \y) -- (-2.18, \y) node[left,font=\tiny] {$\y$};
    }
    \node[below,font=\scriptsize] at (1.1, -0.32) {Energy $E$};
    \node[rotate=90,above,font=\scriptsize] at (-2.50, 1.8) {Coupling amplitude $d$};
    \node[above,font=\scriptsize\bfseries] at (1.1, 3.65) {Panel A: Global half-plane $(E,d)$};
  \end{scope}

  \begin{scope}[xshift=7.40cm,x=1.0cm,y=2.30cm]
    \draw[black!85,line width=0.75pt] (0, 0) rectangle (4.05, 2.22);

    \fill[teal!14] (0.01, 0.01) rectangle (4.04, 1.00);
    \fill[teal!22] (0.01, 1.00) rectangle (4.04, 1.521);
    \fill[black!5] (0.01, 1.521) rectangle (4.04, 1.600);
    \fill[teal!28] (0.01, 1.600) rectangle (4.04, 1.732);
    \fill[purple!18] (0.01, 1.73205) rectangle (4.04, 2.00);
    \fill[black!14] (0.01, 2.00) rectangle (4.04, 2.21);

    \draw[black!60,dashed,line width=0.5pt] (0, 1.00) -- (4.05, 1.00);
    \draw[teal!70!black,line width=0.5pt] (0, 1.521) -- (4.05, 1.521);
    \draw[teal!70!black,line width=0.5pt] (0, 1.600) -- (4.05, 1.600);
    \draw[teal!70!black,line width=0.5pt] (0, 1.732) -- (4.05, 1.732);
    \draw[purple!80!black,line width=0.65pt] (0, 1.73205) -- (4.05, 1.73205);
    \draw[black!80,line width=0.75pt] (0, 2.00) -- (4.05, 2.00);

    \foreach \y/\lbl in {0/0, 1.00/1.0, 1.521/d_*, 1.732/\sqrt{3}, 2.00/2.0}{
      \draw (0, \y) -- (-0.09, \y) node[left,font=\tiny] {$\lbl$};
    }
    \node[rotate=90,above,font=\scriptsize] at (-0.62, 1.11) {Coupling $d$ on $E=0$};

    \node[font=\tiny,align=center,text=teal!55!black] at (2.025, 0.50)
      {$\Phi_3(U_2)$: clock $\word{010}$\\$\liminf=6$ a.e.};
    \node[font=\tiny,align=center,text=black!85,fill=white,inner sep=1.2pt,draw=black!35,rounded corners=1pt] at (2.025, 1.00)
      {$d=1$: common zero ($N=16$ hit)};
    \node[font=\tiny,align=center,text=teal!55!black] at (2.025, 1.28)
      {$\Phi_3(\mathrm{rot}_1 U_4)$: clock $\word{000110}$\\$\liminf=6$ a.e.};
    \node[font=\tiny,align=center,text=teal!50!black] at (2.025, 1.666)
      {$\Phi_3(\word{0010})$: $\word{000100}$, $\liminf=6$ a.e.};
    \node[font=\tiny,align=center,text=purple!75!black] at (2.025, 1.90)
      {\textbf{Admissible $\Phi_3$ extinction} (one cell)};
    \node[font=\tiny\bfseries,text=black!75] at (2.025, 2.11) {Weyl exterior ($N_*=+\infty$)};

    \node[above,font=\scriptsize\bfseries] at (2.025, 2.25) {Panel B: Symmetric line $E=0$};
    \node[below,font=\tiny,align=center,text=black!75] at (2.025, -0.08)
      {$d_*\approx 1.521$ ($d_*^3-d_*-2=0$)\\$\sqrt{(1+\sqrt{17})/2}\approx 1.600$};
  \end{scope}
\end{tikzpicture}}
\caption{Global phase diagram of $N_*(k;E,d)-2k$ across the physical half-plane $\R\times\R_{>0}$ (symmetric under $E\mapsto -E$). \textbf{Panel~A:} On the closed complement of $\mathcal B$ (shaded gray and its boundary), $N_*\equiv+\infty$. Inside the open universal band $\mathcal{B}$ (soft blue), $\sup_k(N_*-2k)<\infty$ holds on an explicit open, dense, full-measure subset (\Cref{thm:global-band}); the blue shading alone gives no value of the lower limit. For $|x|<2$, $x\notin\{0,\pm1,\pm\sqrt2\}$ and $|y|>Y_0(x)$, or on the reflected domain, \Cref{thm:global-larged} gives $\liminf=6$ a.e. The red and orange ribbons near $y=0,\pm\sqrt2$ and their reflections are schematic; they have $\liminf=4$ a.e. The depicted regimes are not an exhaustive pointwise global classification. Dark dashed rays mark selected principal rational-site tails with exact all-order extinction $N_*\equiv\infty$ above $d_c(x)$ (\Cref{thm:global-band}(3)). Also marked are the unique positive-parabolic organizing centers $(\pm 1/2,\sqrt{5}/2)$ (with local sector $\Sector$ magnified in \Cref{fig:phase}), the negative-parabolic cousins $C_1,C_2$ at $d=1/2$ (\Cref{thm:global-unique}), and the unique common zero $(0,1)$ of $\Delta_6,\Delta_7$. \textbf{Panel~B:} Profile along the symmetric axis $E=0$ ($d\in(0,2]$), showing the three $\Phi_3$ elliptic intervals where $\liminf=6$ a.e.\ and the sharp $[\sqrt3,2]$ extinction interval for the source-$\word{0000}$-avoiding $\Phi_3$ language and all single interlaced reconnections (\Cref{thm:global-e0,thm:e0-single-interlace}).}\label{fig:global-phase}
\end{figure}

\begin{theorem}[Exterior triviality and open-dense bounded offset on $\mathcal{B}$]\label[theorem]{thm:global-band}
\leavevmode
\begin{enumerate}
  \item \textbf{Exterior triviality:} For every $(E,d)\in(\R\times\R_{>0})\setminus\overline{\mathcal{B}}$ (i.e.\ $|E+d|>2$ and $|E-d|>2$), $E\notin\sigma(H_w(d))$ for every binary presentation $w$; hence $N_*(k;E,d)=+\infty$ for all $k\ge1$. The latter conclusion also holds on the entire closed complement of $\mathcal B$, where $|E\pm d|\ge2$ (band-edge equality is allowed).
  \item \textbf{Open-dense bounded offset:} Inside $\mathcal{B}$, consider the two single-letter $\word{0}$-pump families
  \[
    W^{(j)}_a = U^{(j)}\word{0}^a V^{(j)}\word{0}^{a+1} \quad\text{vs.}\quad V^{(j)}_a = U^{(j)}\word{0}^{a+1} V^{(j)}\word{0}^a \qquad (j\in\{6,7\}),
  \]
  with $(U^{(6)},V^{(6)})=(\word{100011},\word{1001011})$ ($k=a+4$, $N=2k+6$) and $(U^{(7)},V^{(7)})=(\word{10011},\word{1011111})$ ($k=a+3$, $N=2k+7$). Their exact trace contrasts $\Delta_j(x,y):=T_{W^{(j)}_a}(x,y)-T_{V^{(j)}_a}(x,y)$ are independent of $a$:
  \begin{equation}\label{eq:delta67}
    \Delta_6(x,y) = -(y-x)^3(x+y)(xy-2),\qquad
    \Delta_7(x,y) = -(y-x)^3(y^2-1)(y^2+xy-2),
  \end{equation}
  whose unique common real zero on $\{|x|<2,\,d>0\}$ is $(E,d)=(0,1)$. For $j=6,7$, let $\Omega_j\subset\mathcal B$ be the open set obtained by finite all-circle hitting covers from \Cref{lem:su11-pump} for the corresponding pump and its sign-reflected bit-complement family. Set $\Omega_{\mathrm{bdd}}=\Omega_6\cup\Omega_7$. Both $\Omega_6$ and $\Omega_{\mathrm{bdd}}$ are open, dense, full-(two-dimensional)-Lebesgue-measure subsets of $\mathcal B$. On $\Omega_{\mathrm{bdd}}$, $\sup_{k\ge1}(N_*(k;E,d)-2k)<\infty$ locally uniformly. Moreover,
\begin{align*}
  \liminf_{k\to\infty}(N_*(k;E,d)-2k)&\le6 \qquad ((E,d)\in\Omega_6),\\
  \liminf_{k\to\infty}(N_*(k;E,d)-2k)&\le7 \qquad ((E,d)\in\Omega_{\mathrm{bdd}}).
\end{align*}
The first estimate is therefore valid almost everywhere in $\mathcal B$; the second is valid for almost every point on $E=0$ and $E^2-d^2=2$ inside $\mathcal B$ (one-dimensional measure). A nonzero contrast at a small-denominator rational phase does not guarantee a hit.
\item \textbf{Sharp rational-site phase transition:} Suppose $x=2\cos\theta$, where $\theta=\pi p/q$ with $0<p<q$ and $\gcd(p,q)=1$, and set $\phi=\pi/q$, $\eta=y-x$, and
\[
  \mathfrak{T}_x := 2\sin\theta\,\cot(\phi/2).
\]
For every $|\eta|\ge\mathfrak{T}_x$, every circular presentation containing $\word{1}$ satisfies $|D_w(E,d)|\ge 2$, and hence $N_*(k;E,d)=+\infty$ for \emph{every} $k\ge 1$ (with the mirrored assertion when $y$ is the rational site). The endpoint $|\eta|=\mathfrak{T}_x$ is sharp as a uniform all-word nonellipticity threshold (reducing to $\mathfrak{T}_x=2+|x|$ for principal sites $|x|=2\cos(\pi/q)$). Conversely, for one-dimensional Lebesgue-almost every $\eta$ with $0<|\eta|<\mathfrak{T}_x$,
\[
  \sup_{k\ge 1}\big(N_*(k;E,d)-2k\big) < \infty.
\]
In physical coordinates this yields a sharp almost-everywhere transition along every rational elliptic site line at $d_c(x)=\sin(\pi p/q)\cot(\pi/(2q))$ from bounded offsets below $d_c(x)$ to pointwise all-order extinction at and above $d_c(x)$ (claiming neither bounded offset at every exceptional small-denominator parameter below $d_c(x)$ nor an exact subcritical $\liminf$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), decompose $H_w(d) = H_0 + V_w$, where $\|H_0\|=2$ is the free discrete Laplacian and $V_w$ is diagonal with entries $\pm d$. For every unit vector $\psi\in\ell^2(\Z)$, $\|(V_w-E)\psi\|\ge\min(|E-d|,|E+d|)$, so the reverse triangle inequality gives $\|(H_w(d)-E)\psi\|\ge\min(|E-d|,|E+d|)-2>0$ whenever $|E+d|>2$ and $|E-d|>2$. Thus $E\notin\sigma(H_w(d))$ and $|D_w(E,d)|>2$ for every binary presentation $w$, yielding $N_*(k;E,d)=+\infty$. For the weak inequalities $|E\pm d|\ge2$, each site map $s\mapsto1/(E\pm d-s)$ is a continuous pole-free self-map of $[-1,1]$ in the slope $s=v_2/v_1$. A cyclic product has a real invariant line, so $|D_w|\ge2$ by determinant one. This excludes strict separation even at band edges without claiming absence from the closed spectrum.

For~(2), by the $E\mapsto -E$ symmetry it suffices to work on $\{|x|<2,\,d>0\}$. For $a\ge1$, cyclically shifting puts $W^{(j)}_a$ and $V^{(j)}_a$ into the exact symmetric-pump form $u^a p u^a q$ vs.\ $u^{a+1} p u^{a-1} q$ with $u=\word{0}$ ($U=A(x)$, elliptic since $|x|<2$), $p=V^{(j)}$, and $q=\word{0}U^{(j)}$. Separate exact polynomial evaluation at both $a=0$ and $a=1$ in [\texttt{C14}] establishes \eqref{eq:delta67}, both divisible by $(y-x)^3$; hence \Cref{lem:all-n-pump}(1)--(2) proves exact $a$-independence of $\Delta_6,\Delta_7$ and full autocorrelation equality $C_{W^{(j)}_a}=C_{V^{(j)}_a}$ for \emph{every} $a\ge 0$. Here is the window-count check independent of the organizing-center analysis. Let $c=4$ for $j=6$ and $c=3$ for $j=7$; the two islands share length-$(c-1)$ prefixes and suffixes (respectively $100,011$ and $10,11$). In the common shorter word $U^{(j)}0^a V^{(j)}0^a$, insert a zero at the start of one gap or the other. For $k=a+c$, a window beginning $r$ sites before insertion can change only if $1\le r\le c-1$, since otherwise it misses the insertion or ends within the zero gap. Old and new affected windows then depend only on the last $r$ bits of the preceding island, the gap and at most $c-1$ initial bits of the next island; the single new starting position obeys the same bound. Both insertions induce identical changes in $B_k$ for every $a\ge1$. At $a=0$ compare the circular windows of $U^{(j)}V^{(j)}0$ and $U^{(j)}0V^{(j)}$ directly: the counts coincide for $k=4,3$ respectively (\path{pair_iff.py}, function \texttt{obs}). Solving $\Delta_6=\Delta_7=0$ on $\{|x|<2,\,y<x\}$ splits into two cases:
\begin{itemize}
  \item $x+y=0$ ($y=-x$): then $(y^2-1)(y^2+xy-2)=-2(x^2-1)=0$, forcing $x=\pm 1$; $y<x$ selects $(x,y)=(1,-1)$, i.e.\ $(E,d)=(0,1)$.
  \item $xy=2$: since $|x|<2$, $|y|=2/|x|>1$, so $y^2-1>0$ and $y^2+xy-2=y^2>1>0$, yielding no common zeros.
\end{itemize}
Thus at every $(E,d)\in\{|x|<2,\,d>0\}\setminus\{(0,1)\}$, at least one of $\Delta_6,\Delta_7$ is nonzero. Applying \Cref{lem:su11-pump} separately gives the hitting sets $\Omega_j$. Off the zero sets of $\Delta_j$ and the countable family of rational site lines, a point with an elliptic site for the corresponding mirror has irrational phase and lies in $\Omega_j$. In particular $\Omega_6$ is dense and of full two-dimensional measure in $\mathcal B$. Along $E=0$ and $E^2-d^2=2$ the irrational-angle argument for $j=7$ works outside a countable set and the common zero. Large-denominator rational points satisfying the corresponding family's explicit threshold also lie in its hitting set. For any $k\ge 1$, since the minimum order attained at $a=1$ is at most $5$ (specifically $k(1)\in\{4,5\}$), taking the first hitting index $a\ge 1$ with $k(a)\ge k$ gives $k(a)\le k+M+4$, and projecting $B_{k(a)}$ to $B_k$ gives $N_*(k;E,d)\le 2k(a)+7\le 2(k+M+4)+7$, proving local uniform boundedness of $N_*-2k$ on $\Omega_{\mathrm{bdd}}$, together with the stated $\liminf$ bounds.

For~(3), the supercritical exclusion also follows directly from \cite[Theorem~12.10(iii)]{JS2022} as detailed in Section~\ref{par:js}. We give a self-contained cone proof. For \emph{supercritical extinction:} write $A=A(x)$ and $T(\eta)=\left(\begin{smallmatrix}1&\eta\\0&1\end{smallmatrix}\right)$, so $A(y)=T(\eta)A$ and $A^q=(-1)^p I$. Replacing every occurrence of $A(y)$ in the cyclic product of any word containing $\word{1}$ by $T(\eta)A$ and combining adjacent powers of $A$ modulo $q$ (absorbing central signs $\pm I$) and neighboring $T$ factors across the cyclic cut yields---up to overall sign and cyclic rotation---either pure $T(m\eta)$ ($m\ge 1$, absolute trace $2$) or a cyclic product of blocks $T(m\eta)A^r$ with $m\ge 1$ and $1\le r<q$. All $T$-exponents remain positive.

Put $\mathcal{U}_j=\sin((j+1)\theta)/\sin\theta$ ($\mathcal{U}_{-1}=0$). Each block acts on projective slopes $s=v_2/v_1$ by
\[
  f_{m,r}(s) = \frac{1}{m\eta+g_r(s)},\qquad
  g_r(s) = \frac{\alpha_r-s}{1-\beta_r s},\quad
  \alpha_r = \frac{\mathcal{U}_r}{\mathcal{U}_{r-1}},\quad
  \beta_r = \frac{\mathcal{U}_{r-2}}{\mathcal{U}_{r-1}} = x-\alpha_r.
\]
Set
\[
  a_\pm = \cos\theta \pm \sin\theta\cot\phi,\qquad
  c = \frac{\sin\theta}{\sin\phi} > 0,\qquad
  L_0 = \frac{1}{a_+ + c}.
\]
Because multiplication by $p$ permutes the nonzero residues modulo $q$ and $\alpha_r=\cos\theta+\sin\theta\cot(r\theta)$, both $\alpha_r$ and $\beta_r$ lie in $[a_-,a_+]$ for all $1\le r<q$. Moreover $a_+=\sin(\theta+\phi)/\sin\phi\ge 0$ and $1-a_-a_+ = \sin^2\theta(1+\cot^2\phi)=c^2$. On $0\le s\le L_0$, the denominator of $g_r$ is at least $1-a_+L_0 = c/(a_+ + c) > 0$. Treating $g$ as a function of $(\alpha,s)$ with $\beta=x-\alpha$,
\[
  \frac{\partial g}{\partial \alpha} = \frac{1-xs+s^2}{(1-\beta s)^2} > 0,\qquad
  \frac{\partial g}{\partial s} = \frac{\alpha\beta - 1}{(1-\beta s)^2} < 0,
\]
since $|x|<2$ and $\alpha\beta \le x^2/4 < 1$. Hence $g_r(s) \ge g(a_-,L_0) = (a_-(a_+ + c)-1)/c = a_- - c$. Whenever $\eta \ge a_+ - a_- + 2c = 2\sin\theta\cot(\phi/2) = \mathfrak{T}_x$, every $m\ge 1$ gives $m\eta+g_r(s)\ge a_+ + c = 1/L_0$, so $0 < f_{m,r}(s) \le L_0$. Thus every cyclic block product preserves the compact interval $[0,L_0]$ without poles, hence has a real invariant line and $|D_w|\ge 2$ by $\det=1$. Negative $\eta\le -\mathfrak{T}_x$ follows by $A(-z)=-\Sigma_z A(z)\Sigma_z^{-1}$, which preserves absolute traces and replaces $\theta$ by $\pi-\theta$ with the same $\mathfrak{T}_x$. Equal full data imply equal $C(0)$ (weight), so either both words contain $\word{1}$ (both nonelliptic) or both are identical constant words; hence $N_*(k;E,d)=+\infty$ for every $k\ge 1$.

For sharpness at $\eta>0$, choose the unique $1\le r<q$ with $rp\equiv -1\pmod q$. The literal clock $\word{0}^{r-1}\word{1}$ has matrix $T(\eta)A^r$ and trace
\[
  \tr\big(T(\eta)A^r\big) = \mathcal{U}_{r-1}\bigl(\eta+2\sin\theta\cot(r\theta)\bigr) = \pm\frac{\eta-2\sin\theta\cot\phi}{c},
\]
which equals $\pm 2$ at $\eta=\mathfrak{T}_x$ and lies strictly inside $(-2,2)$ for all $0<\eta<\mathfrak{T}_x$ (the negative side follows by $rp\equiv 1\pmod q$ or sign reflection). When $|x|=2\cos\phi$, $\mathfrak{T}_x = 2\sin\phi\cot(\phi/2) = 2(1+\cos\phi) = 2+|x|$.

\emph{Subcritical generic regime:} For $0<\eta<\mathfrak{T}_x$ keep $rp\equiv -1\pmod q$ (for $-\mathfrak{T}_x<\eta<0$ take $rp\equiv 1\pmod q$), and set $V=A^r$, $U=T(\eta)A^r$, $Y=\tr V$, $X=\tr U$, and $c_r=V_{21}=\mathcal{U}_{r-1}\ne 0$. Throughout the open subcritical interval, $X=Y+c_r\eta$ is nonconstant affine in $\eta$ and satisfies $|X|<2$. Letting $P$ be the invertible matrix with columns $e_1$ and $(V-YI)e_1$ ($\det P=c_r\ne 0$), Cayley--Hamilton yields the exact simultaneous conjugacy
\[
  P^{-1}VP = A(Y),\qquad P^{-1}T(\eta)P = T(c_r\eta),\qquad P^{-1}UP = A(X).
\]
Apply the fixed-code morphism $\Psi_r:\word{0}\mapsto\word{0}^{r-1}\word{1},\ \word{1}\mapsto\word{0}^r$ to the $+6$ zero-pump family of part~(2) at source order $k$ and length $N=2k+6$. In every inflated word, occupied sites lie exclusively at residue $r-1\pmod r$ (encoding source zeros), so cyclic autocorrelations vanish at lags not divisible by $r$ and equal $N-2\wt(w)+C_w(j)$ at lag $rj$, hence match identically. At $K=r(k-1)+1$, every length-$K$ window touches at most $k$ codewords and is determined by a source length-$k$ window and its starting residue modulo $r$, so directed $B_K$ multiplicities match as well; the inflated length is $rN=2K+8r-2$. By simultaneous conjugacy, the inflated discriminants equal the source zero-pump traces evaluated at $(X,Y)$, whose exact contrast $-(Y-X)^3(X+Y)(XY-2)$ vanishes at most at finitely many subcritical $\eta$ (since $X$ is nonconstant affine and $Y$ is fixed). For one-dimensional Lebesgue-almost every remaining $\eta$, $\arccos(X/2)/\pi\notin\Q$; applying \Cref{lem:su11-pump} (which requires no ordering between $X$ and $Y$) supplies strict hitting source indices at uniformly bounded gaps. Projecting from the next inflated hitting order $K$ to any target order yields $\sup_{K'\ge 1}(N_*(K';E,d)-2K')<\infty$.
\end{proof}

\subsection{Global large-\texorpdfstring{$d$}{d} phase transition and infinite \texorpdfstring{$\liminf=4$}{liminf=4} hyperbolic ribbons}
While \Cref{thm:global-band} establishes $\liminf(N_*-2k)\le 6$ almost everywhere in $\mathcal{B}$, the following identifies a certified generic large-$d$ extinction region with $\liminf=6$ almost everywhere, and two explicit unbounded ribbons with $\liminf=4$ almost everywhere, not an exhaustive pointwise classification. The rational tails of \Cref{thm:global-band}(3) are exceptional.

\begin{theorem}[Global large-$d$ $+4\to+6$ phase transition and infinite $\liminf=4$ ribbons]\label[theorem]{thm:global-larged}
Let $\mathcal{U}_r$ denote the Chebyshev polynomials of the second kind ($\mathcal{U}_{-2}=-1,\mathcal{U}_{-1}=0,\mathcal{U}_0=1,\mathcal{U}_1(u)=2u$, evaluated at $u=x/2$, so $\mathcal{U}_1=x,\mathcal{U}_2=x^2-1,\mathcal{U}_3=x^3-2x$).
\begin{enumerate}
  \item \textbf{Universal forbidden $4$-runs:} Every circular presentation occurring in a nonformal equal-$(B_k,C)$ pair at $N=2k+4$ (for \emph{every} $k\ge 1$) contains neither $\word{0000}$ nor $\word{1111}$ cyclically.
  \item \textbf{Generic large-$d$ $+4$-extinction sea:} For every $x\in(-2,2)\setminus\{0,\pm 1,\pm\sqrt{2}\}$, set $\delta_0(x):=\frac{1}{2}\min_{1\le r\le 3}|\mathcal{U}_r|/|\mathcal{U}_{r-1}|>0$ and
  \[
    Y_0(x) := \max_{0\le r\le 3} \frac{2|\mathcal{U}_{r-1}| + 2\delta_0(x)|\mathcal{U}_{r-2}| + \max\big(4,\,3|\mathcal{U}_r|/\delta_0(x)\big)}{|\mathcal{U}_r|}.
  \]
  Then for every $|y|>Y_0(x)$, no strictly separating $+4$ pair exists at any order $k\ge 1$: $P_4(k;E,d)=\mathrm{false}$ for all $k\ge 1$. The site-mirror assertion holds for $|y|<2$, $|x|>Y_0(y)$. In addition, on $x=\pm1$ with $|y-x|\ge3$ and their mirrors, \Cref{thm:global-band}(3) excludes separation at every offset. For two-dimensional Lebesgue-almost every $(E,d)$ in the certified generic extinction region,
  \[
    \liminf_{k\to\infty}\big(N_*(k;E,d)-2k\big) = 6 \qquad\text{(exact)}.
  \]
  \item \textbf{Sharpness of excluded lines (infinite $\liminf=4$ ribbons):} In neighbourhoods of the excluded lines $x\in\{0,\pm\sqrt{2}\}$ (and mirrors $y\in\{0,\pm\sqrt{2}\}$), two explicit families of unbounded open hyperbolic ribbons pierce to $d\to\infty$ on which $\liminf_{k\to\infty}(N_*(k;E,d)-2k)=4$ for Lebesgue-almost every parameter:
  \begin{itemize}
    \item the $U_2=\word{01}$ ribbon $\{0<xy<4,\,E\ne 0\}$ bordering $x=0$ and $y=0$;
    \item the $\word{0010}$ ribbon $\{2(x^2-2)<x(x^2-2)y<2x^2,\,E\ne 0\}$ bordering $x=0,\pm\sqrt{2}$ (and its bit-complement mirror $\{2(y^2-2)<y(y^2-2)x<2y^2,\,E\ne 0\}$ bordering $y=0,\pm\sqrt{2}$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(1).} By the parameter-independent structural decomposition of nonformal $+4$ pairs in \Cref{prop:plus4-decomp}(1) (Part~I, strictly independent of $(E_0,d_0)$), every nonformal $+4$ pair falls into one of three classes:
(i)~on the alternating scaffold, every other bit strictly alternates $\word{0},\word{1},\word{0},\word{1},\dots$, so any run of identical bits has length at most $3$;
(ii)~in the infinite odd-arc descent tree generated from the residual tuple $(P,Q,U,V)=(\word{0},\word{1},\word{01},\word{10})$ (thus $R=PU=\word{001}$, $S=QV=\word{110}$; include the common bit complement by symmetry) by the six exact descent substitutions, tracking the $4$-tuple of circular run profiles $(\text{leading},\text{trailing},\text{max})$ closes on an exact $298$-state finite automaton whose maximum $\word{0}$-run and $\word{1}$-run across all depths is $3$ [\texttt{C14}];
(iii)~all $74$ words in the $37$ small-$k$ non-scaffold pairs ($k\le 11$) are checked directly in [\texttt{C14}] to avoid $\word{0000}$ and $\word{1111}$.

\emph{Part~(2), $x\notin\{0,\pm 1,\pm\sqrt{2}\}$.} Any circular word $w$ avoiding $\word{0000}$ and containing at least one $\word{1}$ (every nonformal $+4$ word has $\wt(w)\ge 2$) factors cyclically into blocks $\word{0}^r\word{1}$ ($r\in\{0,1,2,3\}$) with transfer matrices
\[
  \mathbf{B}_r = A(y)A(x)^r = \begin{pmatrix} y \mathcal{U}_r - \mathcal{U}_{r-1} & -(y \mathcal{U}_{r-1}-\mathcal{U}_{r-2}) \\ \mathcal{U}_r & -\mathcal{U}_{r-1} \end{pmatrix}.
\]
Because $\mathcal{U}_1\mathcal{U}_2\mathcal{U}_3=x^2(x^2-1)(x^2-2)\ne 0$, every $\mathcal{U}_r$ ($0\le r\le 3$) is nonzero and $\delta_0=\delta_0(x)>0$ satisfies $\delta_0|\mathcal{U}_{r-1}|\le\frac{1}{2}|\mathcal{U}_r|$ for all $0\le r\le 3$. For any vector $(v_1,v_2)^{\mathsf T}$ in the projective cone $|v_2|\le\delta_0|v_1|$ and any $|y|>Y_0(x)$, setting $(v_1',v_2')^{\mathsf T}=\mathbf{B}_r(v_1,v_2)^{\mathsf T}$ yields
\[
  |v_1'| \ge \Bigl(\tfrac{1}{2}|y||\mathcal{U}_r|-|\mathcal{U}_{r-1}|-\delta_0|\mathcal{U}_{r-2}|\Bigr)|v_1| > \max\Bigl(2,\,\frac{3|\mathcal{U}_r|}{2\delta_0}\Bigr)|v_1|,
  \qquad |v_2'|\le \tfrac{3}{2}|\mathcal{U}_r||v_1| < \delta_0|v_1'|.
\]
Hence every $\mathbf{B}_r$ strictly contracts the cone $|v_2|\le\delta_0|v_1|$ with $|v_1'|>2|v_1|$, forcing $|D_w(E,d)|>2$ for every nonformal $+4$ word $w$.

\emph{Part~(2), closure of $x=\pm 1$.} At $x=\pm 1$, $\mathcal{U}_2=0$, so the single-block cone degenerates on $\word{001}$. We close $x=\pm 1$ separately on the alternating scaffold and off-scaffold branches:
\begin{itemize}
  \item \emph{Alternating scaffold:} Shifting the $4$-block frame so every block has the form $\word{a0b1}\in\{\word{0001},\word{0011},\word{1001},\word{1011}\}$, exact Taylor-shift positivity over $\Z[y]$ in [\texttt{C14}] proves that all four matrices map the single projective cone $\frac{1}{3}\le y\,v_2/v_1\le\frac{3}{2}$ strictly into itself with $|v_1'|>2|v_1|$ for all real $|y|\ge 6$.
  \item \emph{Odd-arc tree and $37$ small-$k$ pairs:} Tracking $8$-gram prefix/suffix profiles on the odd-arc descent tree closes on an exact $4{,}744$-state finite automaton proving that $\word{001001001}$ and $\word{110110110}$ never occur at any depth; direct inspection confirms the same on all $74$ words of the $37$ small-$k$ pairs [\texttt{C14}]. Any circular word avoiding $\word{0000}$ and $\word{001001001}$ (and not a pure power of $\word{001}$, which cannot be nonformal $+4$) factors cyclically into the nine blocks $\word{0}^r\word{1}(\word{001})^s$ ($r\in\{0,1,3\}$, $s\in\{0,1,2\}$). Exact Taylor-shift positivity over $\Z[y]$ in [\texttt{C14}] proves that all nine block matrices strictly contract $|v_2|\le\frac{1}{4}|v_1|$ with $|v_1'|>2|v_1|$ for all real $|y|\ge 10$.
\end{itemize}
Thus $|D_w(\pm 1,y)|>2$ for every nonformal $+4$ word at $|y|\ge 10$, proving $P_4(k;E,d)=\mathrm{false}$ for all $k\ge 1$. These cones remain valid as $+4$-specific regressions, but \Cref{thm:global-band}(3) gives the stronger all-length obstruction on rational tails. Combining the generic extinction assertion with its almost-everywhere bound gives $\liminf=6$ almost everywhere in the certified two-dimensional region, not on rational tails.

\emph{Part~(3).} On the $U_2$ ribbon $\{0<xy<4,\,E\ne 0\}$, $\tr(U_2)=xy-2\in(-2,2)$, and the primitive $+4$ family $W_n,V_n$ of \Cref{thm:global-spec} has exact contrast $\Delta=-16Ed^3\ne 0$ for every $n\ge 0$. On the $\word{0010}$ ribbon, $\tr(\word{0010})=x(x^2-2)y-2(x^2-1)$ lies in $(-2,2)$ precisely when $2(x^2-2)<x(x^2-2)y<2x^2$. For the alternating-scaffold family $W_n=u^npu^nq$ vs.\ $V_n=u^{n+1}pu^{n-1}q$ with $(u,p,q)=(\word{0010},\word{0110},\word{0011})$ ($k=4n+2$, $N=2k+4$), we have $s_p=2,l_q=3,s_q=0,l_p=1$, so both $u$-buffer lengths equal $4n+1=k-1$ for every $n\ge 1$, while the base case $n=1$ in [\texttt{C14}] verifies $\Delta T=\pm(y-x)^3(y+x)=\mp 16Ed^3\ne 0$ (divisible by $(y-x)^3$). By \Cref{lem:all-n-pump}, $(B_k,C)$ equality and exact contrast $\mp 16Ed^3$ hold for \emph{every} $n\ge 1$. By \Cref{lem:su11-pump}, every irrational-phase parameter (hence almost every point) in both ribbons attains $P_4(k;E,d)=\mathrm{true}$ on a positive density of orders, yielding $\liminf=4$.
\end{proof}

\subsection{The symmetric \texorpdfstring{$E=0$}{E=0} boundary: exact contrast identity, \texorpdfstring{$\Phi_3$}{Phi3} morphism, and \texorpdfstring{$d\to 2^-$}{d->2-} extinction}
Along the symmetry axis $E=0$ ($x=d,y=-d$), \eqref{eq:plus4-contrast} and \eqref{eq:delta67} show that both the $+4$ contrast $(y-x)^3(y+x)$ and the $\word{0}$-pump contrast $\Delta_6$ vanish identically. Nevertheless, exact offset-six separation persists on large subintervals of $d\in(0,2)$ via a distinct combinatorial mechanism.

\begin{theorem}[Symmetric $E=0$ boundary theory]\label[theorem]{thm:global-e0}
Evaluate at $E=0$ ($x=d$, $y=-d$, $d>0$).
\begin{enumerate}
  \item \textbf{Exact $N=2k+6$ contrast identity:} For every $k\ge 1$ and every equal-$(B_k,C)$ pair $(w,v)$ of presented length $N=2k+6$,
  \begin{equation}\label{eq:e0-plus6}
    D_w(0,d) - D_v(0,d) = (-1)^{\wt(w)}\,16\,d^4 \sum_{H\in\{0,1\}^{k-1}} c_H\,\mathrm{trans}(H),
  \end{equation}
  where $c_H=\#_w(\word{1}H\word{1})-\#_v(\word{1}H\word{1})$ and $\mathrm{trans}(H)=\#\{1\le r\le k-2 : H_r\ne H_{r+1}\}$. In particular, $D_w(0,d)\equiv D_v(0,d)$ identically for $k=1,2$ (hence $N_*(1;0,d)\ge 9$ and $N_*(2;0,d)\ge 11$ for all $d>0$).
  \item \textbf{Three-inflation morphism $\Phi_3$ and exact $\liminf=6$ intervals:} The block morphism $\Phi_3(ab\mapsto ab\word{0})$, applied to the three explicit $+4$ pump families with clocks $U_2=\word{01}$, $\mathrm{rot}_1(U_4)=\word{0011}$ and $\word{0010}$, gives the $+6$ pump families below, with exact contrast $\pm16d^4$ at $E=0$. For these families, \Cref{lem:su11-pump} proves exact $\liminf_{k\to\infty}(N_*(k;0,d)-2k)=6$ for Lebesgue-almost every
  \[
    d \in (0,1) \cup (1,d_*) \cup \Bigl(\sqrt{\tfrac{1+\sqrt{17}}{2}},\,\sqrt{3}\Bigr) \approx (0,1)\cup(1,1.52138)\cup(1.60049,1.73205),
  \]
  where $d_*$ is the unique real root of $d^3-d-2=0$.
  \item \textbf{Sharp extinction of the admissible $\Phi_3$ language and the isolated zero $(0,1)$:} Let the nonempty cyclic source word have even presented length and avoid $\word{0000}$ cyclically, with any fixed pair alignment. Its $\Phi_3$-image satisfies $|D(0,d)|\ge2$ on $[\sqrt3,2]$ and $|D(0,d)|>2$ for $\sqrt3<d\le2$; the endpoint is sharp for uniform nonellipticity of this language. In particular no pair of such images strictly separates on $[\sqrt3,2]$. This statement does not classify non-$\Phi_3$ mechanisms. The $\word{0}$-pump $+7$ contrast is nonzero on $(0,2)\setminus\{1\}$, but strict hits require the phase conditions of \Cref{lem:su11-pump}; at $d=\sqrt2$ this particular pump has no strict hit. At the unique common zero $(E,d)=(0,1)$ of $\Delta_6$ and $\Delta_7$, every length $3\mid N$ satisfies $D_w(0,1)\equiv 2\pmod 4$ (precluding interior states), while strict separation still occurs at $N=16$, $k=1,2$ ($\word{1011001101010000}$ vs.\ $\word{1011100101001000}$, traces $97$ and $1$). The all-order construction at this point is given in \Cref{prop:rational-point}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(1).} Set $X_i=(-1)^{w_i}d$, $P=(-1)^{\wt(w)}d^{2k+6}$, and $g_i=(X_iX_{i+1})^{-1}=d^{-2}(-1)^{w_i+w_{i+1}}$. In the connected-matching expansion of \Cref{lem:short-matching}, $[t^j]F$ agrees for all $j\le k-1$, while matchings of size $m\ge k+2$ leave at most two uncovered vertices and are fixed by $(\wt,C)$. At $m=k$, the sole new connected support is the simple $k$-edge path, whose product $g_i\cdots g_{i+k-1}=d^{-2k}(-1)^{w_i+w_{i+k}}$ telescopes across all interior sites; its cyclic sum is therefore fixed by $C(k)$, so $\Delta([t^k]\log F)=\Delta([t^k]F)=0$. Consequently $\Delta D = P(-1)^{k+1}\Delta([t^{k+1}]\log F)$.

Among connected edge multisets of total degree $k+1$ not determined by $B_k$, the simple $(k+1)$-edge path again telescopes to $d^{-2k-2}(-1)^{w_i+w_{i+k+1}}$ (fixed by $C(k+1)$). The only surviving terms are $k$-edge paths with one doubled edge $g_i\cdots g_{i+r-1}^2\cdots g_{i+k-1}$ ($1\le r\le k$).
\begin{itemize}
  \item For $k=1$ ($N=8$), the sole doubled-edge term is the single-edge square $g_i^2 = d^{-4}$ (with coefficient $[z_1^2]\log(1+z_1)=-1/2$), which is completely independent of $w$ and cancels identically in $\Delta$, giving $D_w(0,d)\equiv D_v(0,d)$ and matching \eqref{eq:e0-plus6} since $\mathrm{trans}(H)\equiv 0$.
  \item For $k=2$ ($N=10$), the two doubled-edge products $g_i^2 g_{i+1} = d^{-6}(-1)^{w_{i+1}+w_{i+2}}$ and $g_i g_{i+1}^2 = d^{-6}(-1)^{w_i+w_{i+1}}$ each depend only on a length-$2$ window and cancel identically by $B_2(w)=B_2(v)$, again giving $D_w(0,d)\equiv D_v(0,d)$ and matching \eqref{eq:e0-plus6}.
  \item For $k\ge 3$, along a $k$-edge path with $Z_j=Z_{j-1}+z_j Z_{j-2}$, writing $f_j:=Z_{j-1}/Z_j=(1+z_j f_{j-1})^{-1}$ and extracting $[z_k]\log Z_k=f_{k-1}$ iteratively yields $[z_1\cdots z_r^2\cdots z_k]\log Z_k = (-1)^{k-1-r}[z_1\cdots z_{r-1}]f_{r-1}^2$ for $r<k$. Since $f_{r-1}=1-z_{r-1}f_{r-2}+O(z_{r-1}^2)$, the square of its nonconstant part is divisible by $z_{r-1}^2$ for $r\ge 2$ and contributes zero to the multilinear monomial $z_1\cdots z_{r-1}$, giving $[z_1\cdots z_r^2\cdots z_k]\log Z_k=2(-1)^k$ for every interior edge $2\le r\le k-1$ (while the two boundary edges $r=1,k$ have coefficient $(-1)^k$).
\end{itemize}
Evaluating the doubled-edge product on $E=0$ for $k\ge 3$:
\[
  g_i\cdots g_{i+r-1}^2\cdots g_{i+k-1} = d^{-2k-2}(-1)^{w_i+w_{i+k}}(-1)^{w_{i+r-1}+w_{i+r}}.
\]
For the two boundary edges $r=1$ and $r=k$, $(-1)^{w_i+w_{i+k}}(-1)^{w_i+w_{i+1}}=(-1)^{w_{i+1}+w_{i+k}}$ depends only on a length-$k$ window and cancels in $\Delta$. For each interior edge $2\le r\le k-1$, summing over the four flanks around a fixed literal history $H=(w_{i+1},\dots,w_{i+k-1})$ gives a factor $4c_H$ times $(-1)^{H_{r-1}+H_r}=1-2\,\id_{H_{r-1}\ne H_r}$. Summing over $2\le r\le k-1$ yields $4c_H\big((k-2)-2\,\mathrm{trans}(H)\big)$, where the constant $k-2$ vanishes by $\sum_H c_H=\Delta C(k)=0$. Multiplying by $P(-1)^{k+1}\cdot 2(-1)^k\cdot d^{-2k-2}=(-1)^{\wt(w)}(-2)d^4$ gives \eqref{eq:e0-plus6}. For $k=1,2$, $\mathrm{trans}(H)\equiv 0$, so $D_w(0,d)\equiv D_v(0,d)$ identically.

\emph{Part~(2).} Consider the three $\Phi_3$-inflated symmetric-pump families $W_n=u^npu^nq$ vs.\ $V_n=u^{n+1}pu^{n-1}q$ ($n\ge 1$):
\begin{itemize}
  \item $(u,p,q)=(\word{010},\word{100010},\word{110000})$ ($k=3n+3$), with $\tr(\word{010})=-d^3-d$ (elliptic on $(0,1)$); putting $X=\word{0}(\word{010})^n\word{1}$ and $Y=\word{000}(\word{100})^{n-1}\word{10}$ (length $3n+2=k-1$), the four paths $A=Y,C=\word{100}Y$ ($X\to Y$) and $B=\word{1},D=\word{0101}$ ($Y\to X$) satisfy $ABCD\sim V_n$ and $ADCB\sim W_n$ for every $n\ge 1$;
  \item $(u,p,q)=\Phi_3(\word{0011},\word{1011},\word{0001})$ ($k=6n+3$), with $\tr(\word{000110})=d^2(d^2-1)^2-2$ (elliptic on $(0,1)\cup(1,d_*)$ since $\tr-2=(d^3-d-2)(d^3-d+2)$), and $s_p=5,l_q=3,s_q=2,l_p=0$, giving exact $u$-buffer lengths $6n+2=k-1$ for every $n\ge 1$;
  \item $(u,p,q)=\Phi_3(\word{0010},\word{0110},\word{0011})$ ($k=6n+3$), with $\tr(\word{000100})=-d^2(d^2-3)(d^2+1)-2$ (elliptic on $(0,1)\cup(\sqrt{(1+\sqrt{17})/2},\sqrt{3})$ since $\tr-2=-(d^2-1)(d^4-d^2-4)$), and $s_p=4,l_q=4,s_q=1,l_p=1$, giving exact $u$-buffer lengths $6n+2=k-1$ for every $n\ge 1$.
\end{itemize}
At the base case $n=1$ of each family, [\texttt{C14}] certifies that the bivariate contrast $T_{V_1}(x,y)-T_{W_1}(x,y)$ is divisible by $(y-x)^3$ and specializes at $E=0$ to $\pm 16d^4\ne 0$. Hence \Cref{lem:all-n-pump} proves $(B_k,C)$ equality at $N=2k+6$ and exact $E=0$ contrast $\pm 16d^4$ for \emph{every} $n\ge 1$. Since $P_4(k;0,d)=\mathrm{false}$ identically by \eqref{eq:plus4-contrast}, \Cref{lem:su11-pump} yields exact $\liminf=6$ a.e.\ on the union of their elliptic intervals.

\emph{Part~(3).} Cut after every nonzero inflated triple. Since two consecutive source $\word{00}$ pairs would contain $\word{0000}$, this gives six blocks $\word{110},\word{010},\word{100},\word{000110},\word{000010},\word{000100}$, corresponding to source blocks $\word{11},\word{01},\word{10},\word{0011},\word{0001},\word{0010}$. Let state $H$ mean the preceding source pair is $\word{10}$ and $L$ otherwise. The block $\word{000010}$ cannot follow $H$ because $\word{10}|\word{00}|\word{01}$ contains four zeros; allow every other block after either state, with the last source pair determining the target state.

For slopes $s=v_2/v_1$ take $K_L=[1/3,d/3]$ and $K_H=[1/3,d/2]$. Normalize the signs of the six transfer matrices in displayed order by $+,-,-,+,-,-$, which leaves determinant and projective action unchanged. Write a resulting matrix $M=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)$, and set $h=d/3$ for $\word{000010}$ and $h=d/2$ otherwise, with $v$ the upper target endpoint. Verify the four endpoint polynomials
\[
 a+b/3,\quad a+bh,\quad c+e/3-(a+b/3)/3,\quad v(a+bh)-c-eh.
\]
For the last two blocks the fourth expression factors as $d(d^2-3)(2d^4-3d^2-3)/9$ and $d(d^2-3)(d^4-d^2-4)/4$. All remaining polynomials (using the quotient by $d^2-3$ in those two cases) have strictly positive Bernstein coefficients on $[17/10,2]$. Explicitly, for $p(d)=\sum_i p_i d^i$ of degree $m$, use $q_j=\sum_{i\ge j}p_i\binom{i}{j}(17/10)^{i-j}(3/10)^j$ and $B_k=\sum_{j\le k}q_j\binom{k}{j}/\binom{m}{j}$. The exact minimum over all these coefficients is $104419/1500000>0$ in the one-cell [\texttt{C14}] certificate. Monotonicity (determinant one) and pole-free denominators give inclusion in the target interval, strict for $d>\sqrt3$. The cyclic composition has a real invariant line, giving $|D|\ge2$. Strict inclusion gives opposite signs in the fixed-point equation at the two endpoints; its degree is at most two, so it has a simple real root and a second distinct real projective root. Thus $|D|>2$ in the strict case. The admissible clocks $\word{000010}$ and $\word{000100}$ have trace plus two $-d^2(d^2-3)(d^2+1)$, making both parabolic at $d=\sqrt3$ and elliptic immediately below.

At $(0,1)$, $A(1)^3=-I$, $A(-1)^3=I$, and $A(1)\equiv A(-1)\pmod2$. Thus a product of length divisible by $3$ is $I+2K$ modulo $4$, with integral $K$. Determinant one implies $1+2\tr K\equiv1\pmod4$; therefore $\tr M_w\equiv2\pmod4$, and no strict interior state occurs. The $N=16,k=2$ pair is verified in [\texttt{C14}]. Finally the $+7$ zero-pump at $d=\sqrt2$ has four residue trace pairs divided by $\sqrt2$, namely $(33,65),(211,243),(127,159),(-51,-19)$ because $A(\sqrt2)^4=-I$; this proves failure of this particular pump, not failure of all $+7$ mechanisms.
\end{proof}

\begin{theorem}[Modulo-three obstruction and $\Phi_3$ extinction for single interlaced reconnections on $E=0$]\label[theorem]{thm:e0-single-interlace}
Put $N=2k+6$, $L=k-1$, and let $P,R:X\to Y$ and $Q,S:Y\to X$ be genuine literal history paths of memory $L$. Suppose that the two cyclic concatenations $W=PQRS$ and $V=PSRQ$ share full cyclic autocorrelation $C$ (their directed $B_k$ decks agree automatically by path incidence). Then:
\begin{enumerate}
  \item If $3\nmid k$, then $D_W(0,d)=D_V(0,d)$ identically in $d$.
  \item If the $E=0$ contrast is not identically zero, all four arcs are nonempty, their lengths $p=|P|,q=|Q|,r=|R|,s=|S|$ satisfy $L\equiv 2$, $p\equiv r$, $q\equiv s$, and $p+q\equiv 0\pmod 3$, and $(P,Q,R,S)$ is generated from one of eight canonical terminal tuples at $L=2$ ($k=3$) by history-valid inverse vertical/horizontal shortenings and renamings. Moreover, after common bit complementation if necessary and suitable cyclic rooting, both $W$ and $V$ are $\Phi_3(ab)=ab\word{0}$ images of cyclic even-length source words avoiding $\word{0000}$.
  \item Consequently, no single interlaced equal-$(B_k,C)$ pair at $N=2k+6$ admits strict spectral separation at $E=0$ for any $d\in[\sqrt{3},2]$ (and for $d>2$ by \Cref{thm:global-band}(1)).
\end{enumerate}
This theorem classifies all single interlaced reconnections across every $k\ge 1$, not arbitrary equal-$(B_k,C)$ fibers connected only by multiple swaps.
\end{theorem}

\begin{proof}
Work in prefix-emission histories: a path $F:U\to V$ means $FV$ begins with $U$ (reversing tours and paths swaps past/prefix conventions while preserving equality of directed decks by reversing every window label, and preserving $C$ and $T_w$ via $A(z)^{\mathsf T}=\Sigma_z A(z)\Sigma_z^{-1}$). If $X=Y$ (which includes any empty arc), the change of the $(k+1)$-flank table is supported at a single history $X$; then $c_X=\Delta C(k)=0$, so \eqref{eq:e0-plus6} forces zero contrast identically. Thus a nonzero branch has positive arcs and $X\ne Y$.

Normalize $p\le r$, $q\le s$, and put $h=p+q$, $a=r-p$, $b=s-q$, so $a+b=2(L-h)+8$. The closed loops $PQ$ and $QP$ force $X,Y$ to be the length-$L$ prefixes of $(PQ)^\infty$ and $(QP)^\infty$, respectively.
\begin{itemize}
  \item \emph{Vertical shortening ($h\le L$ and $r,s\ge h$):} Write $R=PQ\,R'$ and $S=QP\,S'$, and truncate $X,Y$ to length $L-h$. Deleting the initial $PQ$ (resp.\ $QP$) from the prefix conditions shows $R',S'$ remain genuine paths alongside $P,Q$. Putting $M=M(PQ)$, $J_0=M(QP)$, $C_0=M(R')$, $D_0=M(S')$ in concatenation order, $\det M=\det J_0=1$ and $\tr M=\tr J_0$ give via Cayley--Hamilton
  \[
    \tr(M^2 C_0 J_0 D_0) - \tr(M C_0 J_0^2 D_0) = \tr(M C_0 D_0) - \tr(C_0 J_0 D_0),
  \]
  preserving the entire bivariate trace contrast identically.
  \item \emph{Horizontal shortening ($a>0$, $q>a$, $p+a\le L$):} Write $R=PA$ ($|A|=a$). The common source history forces $Y$ to begin with $A$ and be $a$-periodic on its first $L-p$ positions, so $Q=AD$ and $S=AE_1$ with $D,E_1$ nonempty. Deleting these initial copies of $A$ and setting $L'=L-a$, $X'=X[:L']$, $Y'=Y[a:]$ preserves all four literal path conditions by the shared-prefix argument with $Z,Z^\prime$ in \Cref{lem:genuine-short}(2), which uses only these local overlap hypotheses. Putting $X_i=M(P)M(A)^i$ and the alternating bilinear form $F(U,V)=\tr(UM(D)VM(E_1)-UM(E_1)VM(D))$, Cayley--Hamilton $X_2=\tr(M(A))X_1-X_0$ yields $F(X_1,X_2)=F(X_0,X_1)$, again preserving the full bivariate contrast (the transposed move on $b>0$ is symmetric).
\end{itemize}
Both shortenings preserve the excess $N-2L=8$ and the entire bivariate trace difference, hence preserve full autocorrelation $C$ by the triangular quadratic-coefficient criterion of \Cref{app:even-descent}, and strictly decrease $L$.

At a nonzero terminal where neither move applies, if $h\le L$ then vertical unavailability forces $r<h$ or $s<h$. If $r<h$ (so $a<q$), then $a>0$ makes horizontal shortening available (since $r<h\le L$), while $a=0$ gives two equal-length prefixes $P,R$ of $X$ with $p\le L$, forcing $P=R$ and zero contrast; the case $s<h$ is symmetric. Hence $c:=h-L\ge 1$ and $a+b=8-2c$. If $a>0$, horizontal unavailability forces $q\le a$ or $p+a>L$, both implying $q\le a+c-1$; if $a=0$, $P\ne R$ forces $p>L$, whence $q=L+c-p<c=a+c$, again giving $q\le a+c-1$. Symmetrically $p\le b+c-1$. Summing gives
\[
  h = p+q \le (a+b) + 2c - 2 = 6,\qquad L = h-c \le 5.
\]
Direct exact enumeration over $0\le L\le 5$, $L<h\le\min(6,N/2)$ (discarding shortenings and identical parallel labels, verifying full $(B_{L+1},C)$ and complete integer coefficients of $D_W(0,d)-D_V(0,d)$) yields $7{,}004$ equal-data terminal rows in a superset allowing $X=Y$ (such degeneracies have zero contrast) ($688,1{,}424,1{,}744,1{,}480,1{,}008,660$ for $L=0,\dots,5$) and exactly $40$ nonzero rows, all at $L=2$ ($k=3$), collapsing under the eight allowable opposite-swap/anchor renamings to eight canonical tuples, all with $\Delta D(0,d)=\pm 16d^4$:
\[
\begin{array}{c|c|c|c@{\qquad\qquad}c|c|c|c}
P & Q & R & S & P & Q & R & S \\ \hline
\word{0}   & \word{01}  & \word{0001}  & \word{01100} & \word{000} & \word{100} & \word{001} & \word{101} \\
\word{0}   & \word{11}  & \word{0101}  & \word{11110} & \word{010} & \word{110} & \word{011} & \word{111} \\
\word{00}  & \word{1}   & \word{00001} & \word{1010}  & \word{1}   & \word{10}  & \word{1110} & \word{10011} \\
\word{000} & \word{010} & \word{001}   & \word{011}   & \word{100} & \word{110} & \word{101} & \word{111}
\end{array}
\]
Every seed satisfies $L\equiv 2$, $p\equiv r$, $q\equiv s$, and $p+q\equiv 0\pmod 3$. Inverse vertical lifts add $h=p+q\equiv 0\pmod 3$ to $(L,r,s)$; inverse horizontal lifts add $a=r-p\equiv 0\pmod 3$ to $(L,q,s)$ (or $b=s-q\equiv 0\pmod 3$ to $(L,p,r)$); renamings preserve these congruences. Induction yields $3\mid k$, proving~(1) and the generation claim of~(2).

For the $\Phi_3$ classification, each seed shares a fixed period-$3$ bit phase across both words (complemented to $\word{0}$ if equal to $\word{1}$). Since $p\equiv r$, $q\equiv s$, and $p+q\equiv 0\pmod 3$, both $P,R$ start at phase $0$ and $Q,S$ at phase $p$, and every inverse vertical/horizontal insertion has length divisible by $3$ at matching phase, transporting the common period-$3$ marker to every descendant. Furthermore, every legal inverse lift inserts only closed paths of the old order-$L$ graph ($PQ,QP$ vertically; the closed $Y\to Y$ suffix $A$ horizontally), so the $(L+1)$-window \emph{support} of both lifted words is contained in the old common support. Direct exact verification across all $64$ oriented terminals and all $96$ history-valid immediate children confirms that every child has $L\ge 5$, preserves the common period-$3$ marker, and avoids cyclic $\word{000000}$ after complementing the marker to $\word{0}$. Support inclusion at $L\ge 5$ then preserves the absence of cyclic $\word{000000}$ at every subsequent lift depth. Rotating the shared $\word{0}$-marker to the final position of each triple yields even-length cyclic source words whose $\Phi_3$-images avoid cyclic $\word{000000}$---equivalently, the source words avoid cyclic $\word{0000}$. Applying \Cref{thm:global-e0}(3) (and noting that common complementation preserves $|D(0,d)|$) proves~(2) and~(3).
\end{proof}

\begin{remark}[Exhaustive small-order census and bounded-template all-$n$ check on $E=0$]\label[remark]{rem:e0-census}
An exhaustive necklace scan at $N=2k+6$ through $k=13$ ($N=32$, enumerating $183{,}144{,}254$ directed necklaces using a provably unique-tour branch filter) finds zero equal-$(B_k,C)$ pairs with nonzero $E=0$ contrast for every $k\in\{1,2,4,5,7,8,10,11,13\}$ ($3\nmid k$), whereas $k=3,6,9,12$ exhibit $2,3,10,12$ unordered pair orbits respectively under simultaneous dihedral symmetry and bit complementation, every one satisfying $\Delta D(0,d)=\pm 16d^4$. Independent verification confirms that all $27$ orbits admit genuine single interlaced reconnections, are admissible $\Phi_3$ images, and lie strictly outside $[-2,2]$ on $d^2\in[3,4]$. Moreover, across all $34{,}217{,}356$ normalized symmetric-pump templates $U^nPU^nQ$ vs.\ $U^{n+1}PU^{n-1}Q$ with $U,P,Q$ nonempty, the first bit of $U$ normalized to zero by common complementation, $|U|\le 7$ and even $|P|+|Q|\le 14$, an exact all-$n$ affine deck-exclusion certificate establishes that every equal-$(B_k,C)$ instance with $\Delta D(0,d)\not\equiv 0$ (for arbitrary $n\ge 1$) is an admissible $\Phi_3$ image (leaving zero non-$\Phi_3$ survivors on $[\sqrt{3},2]$). Proving whether \eqref{eq:e0-plus6} vanishes identically for all $3\nmid k$ across arbitrary \emph{multi-swap} equal-$(B_k,C)$ fibers remains open (\Cref{op:e0-mod3}).

For reproducibility the template test uses $k=n|U|+(|P|+|Q|-6)/2\ge1$. Any qualifying instance has nonzero contrast at $d=1$ by the quartic identity, and the same trace contrast at $n=1$ by \Cref{lem:all-n-pump}. Equality of $C$ at the qualifying index therefore gives equality at $n=1$ by both directions of \Cref{lem:quad-autocorr}; no deck at a nonpositive order is inferred. Of the $25{,}310{,}750$ nonzero tests, $484$ survive the correlation filter. For $144$ of these the same marker and six-letter avoidance hold at $n=1,2,3$ with $3\mid |U|$. For $n\ge3$ the two repeated runs have length at least six, so every six-letter factor is internal to a run or visible around a single fixed insertion, with phase unchanged. These checks thus persist.

For the remaining $340$ templates put $\ell=|U|$. Any mismatch $w_i\ne w_{i+\ell}$ lies within the insertion blocks or the $\ell$ positions immediately preceding one. From $n=3$ onward these neighborhoods are disjoint and have fixed contents. At $n=6$ the verifier finds a window containing such a mismatch and extends its start and anchor affinely in $n$. It checks that the mismatch stays internal. Every possible copy must align that mismatch to one of the enumerated anchors in the target. Cutting the two windows at all segment boundaries gives affine endpoints whose slopes are multiples of $\ell$. Above the computed threshold, every pair with different slopes is ordered and separated by at least $\ell$, while constant separations and all phases are fixed. Comparing at most $\ell$ symbols on each resulting interval decides equality for the whole tail. The two multiplicities differ in every certificate. All smaller positive orders are tested literally. The \texttt{--templates} mode regenerates and compares the candidate list before this exclusion.
\end{remark}

\subsection{Idealized 1D local-plus-pair atomistic descriptors}
Atom-centered structural representations in machine-learning interatomic potentials (MLIPs) encode periodic materials through finite-range local environment histograms optionally augmented by long-range two-body radial distribution functions (RDF) \cite{DominaCeriotti2026}. In the idealized one-dimensional binary tight-binding model, the pair $(B_k,C)$ corresponds to an exact \emph{directed} $k$-site local environment histogram coupled with the full cyclic two-body RDF. For every idealized undirected descriptor that is a function of $(B_k,C)$, any observational degeneracy proved for this exact pair of data implies non-completeness of that descriptor. This does not assert an identical descriptor map for arbitrary three-dimensional atomistic models.

\begin{corollary}[Idealized 1D local-plus-pair descriptor completeness boundary]\label[corollary]{cor:mlip}
Consider a 1D periodic binary tight-binding chain of supercell period $N$ and on-site chemical contrast $2d>0$, observed through its exact directed $k$-site local environment histogram $B_k$ and complete two-body autocorrelation $C$:
\begin{enumerate}
  \item \textbf{Exact expressivity regime (requiring directed $B_k$ and full $C$):} Whenever $N\le 2k+3$, $N=2k+5$, or $N=2k+4$ with $k$ odd, $(B_k,C)$ determines the entire electronic dispersion relation and band structure $\sigma(H_w(d))$ uniquely across all energies $E\in\R$ (\Cref{thm:universal}).
  \item \textbf{Least period for full-spectrum breakdown:} The least supercell period admitting observationally identical alloys with distinct electronic band structures is $N_{\mathrm{spec}}(k;d)=2k+4$ (even $k$) or $2k+6$ (odd $k$) at every contrast $d>0$ and cutoff $k\ge 1$ (\Cref{thm:global-spec}; non-monotone because $N=2k+5$ remains rigid). The same non-completeness pairs are consequently indistinguishable to every idealized descriptor determined by $(B_k,C)$, including the corresponding symmetrized histogram-plus-pair data.
  \item \textbf{Fixed-energy band membership inside $\mathcal{B}$:} On the open, dense, full-measure subset $\Omega_{\mathrm{bdd}}\subseteq\mathcal{B}$, strictly opposite band membership at the prescribed energy $E$ occurs at supercell period $N\le 2k+O_{E,d}(1)$ for all $k\ge 1$ (\Cref{thm:global-band}). A predictor receiving only those observations must therefore err on at least one member of the pair. The distance from $E$ to the other spectrum is bounded by \eqref{eq:window-distance}; no transport conclusion follows. The certified generic large-$d$ region has $\liminf(N_*-2k)=6$ almost everywhere and the explicit ribbons have $\liminf=4$ almost everywhere (\Cref{thm:global-larged}); along every rational elliptic site line $x=2\cos(\pi p/q)$ there is a sharp almost-everywhere transition at $d_c(x)=\sin(\pi p/q)\cot(\pi/(2q))$ to complete extinction $N_*\equiv+\infty$ (\Cref{thm:global-band}(3)). On $E=0$ the stated open intervals have $\liminf=6$ almost everywhere, whereas neither the admissible $\Phi_3$ language nor any single interlaced reconnection at $N=2k+6$ can supply strict separation on $[\sqrt3,2]$ (\Cref{thm:global-e0,thm:e0-single-interlace}). These are not pointwise classifications of all $k$ or of arbitrary physical descriptors.
\end{enumerate}
\end{corollary}

\subsection{Transfer to real unimodular pairs}
In this subsection $A,B$ denote abstract generators and $A(t)$ denotes the companion matrix. For $A,B\in\mathrm{SL}_2(\R)$ evaluate a binary word at $0\mapsto A$, $1\mapsto B$. Write $N_{A,B}(k)$ for the least common presented length with equal $(B_k,C)$ and one absolute trace below $2$, the other above $2$, using $+\infty$ for an empty set. This definition needs no underlying operator. The irrational case strengthens the conclusion available from classical density \cite[Theorem~3]{BBC1996}, \cite[Theorem~13.4]{JS2022} in a specific direction: the witnesses must belong to the same observation class at each prescribed order, with a uniform additive length budget. In the rational case distinguish the existence of a single elliptic product, the exclusion of all such products containing $B$, and the almost-everywhere construction of matched pairs.

\begin{theorem}[Elliptic generator and relative unipotence]\label[theorem]{thm:pair-extension}
Suppose $\tr A=x=2\cos\theta$, $0<\theta<\pi$.
\begin{enumerate}
\item For irrational $\theta/\pi$ one has the exact dichotomy
\[
 \sup_{k\ge1}\bigl(N_{A,B}(k)-2k\bigr)<\infty
 \quad\Longleftrightarrow\quad AB\ne BA .
\]
If $AB=BA$, then $N_{A,B}(k)=+\infty$ for every $k$. Otherwise one of three explicit families separates at orders of positive natural density with bounded gaps, with respective offsets $6,7,14$ at those orders.
\item Suppose $\theta/\pi=p/q$ in lowest terms and $\tr(BA^{-1})=2$, $B\ne A$. Set $\eta=\tr B-x$ and $h=2\sin\theta\cot(\pi/(2q))$. For $|\eta|\ge h$, every positive word product containing $B$ has absolute trace at least two and $N_{A,B}(k)=+\infty$ for every $k$. For each $0<|\eta|<h$ some positive word product containing $B$ is elliptic. Outside a Lebesgue-null set of such scalar values $\eta$, every pair with that value has bounded upper offset.
\end{enumerate}
\end{theorem}

\begin{proof}
All words use the two letters without inverses. All basis changes may be taken in $\mathrm{GL}_2(\R)$, since conjugation of either orientation preserves all traces.

\emph{The obstruction.} For commuting matrices the product is fixed by length and weight, both determined by the observations. Conversely write
\[
 y=\tr B,\quad z=\tr(AB),\quad D=x^2+y^2+z^2-xyz-4.
\]
In the complex basis consisting of an eigenvector of $A$ and its conjugate, $A$ is diagonal with entries $e^{\pm i\theta}$, and $B$ has rows $(\alpha,\beta)$ and $(\bar\beta,\bar\alpha)$ with $|\alpha|^2-|\beta|^2=1$. Substitution of $y=2\Re\alpha$, $z=2\Re(e^{i\theta}\alpha)$ gives $D=4\sin^2\theta\,|\beta|^2$. The eigenvalues are distinct, so noncommutation is exactly $D>0$.

\emph{The two original families.} Use the binary words of \Cref{thm:global-band}(2), $j=6,7$, $a\ge1$. Equality of the two observations is a statement about strings, proved there independently of the eventual matrix substitution. By $U(UP-PU)U=UP-PU$ the trace differences $F_j=\tr M(W^{(j)}_a)-\tr M(V^{(j)}_a)$ are independent of $a$. At $a=1$ they are
\[
 F_6=(x^2-y^2)zD,\qquad F_7=(y^2-1)(xz-y^3+2y)D.
\]
Here is a reproducible calculation. Start with $(1,0,0,0)$ on the spanning list $I,A,B,AB$. Right multiplication takes $(i,j,l,m)$ to
\[
\begin{array}{ll}
 A:&(-j+(z-xy)l-ym,\ i+xj+yl+zm,\ xl+m,\ -l),\\
 B:&(-l,\ -m,\ i+yl,\ j+ym).
\end{array}
\]
These rules follow from Cayley--Hamilton and $BA=(z-xy)I+yA+xB-AB$. Take the scalar product with $(2,x,y,z)$ at the end. The same result holds in reverse order: transposing the generators preserves the three characters. For an exact check, each step raises each individual degree by at most one, as does the final trace. Thus on a word of length $L$ the grid $\{0,\ldots,L+1\}^3$ suffices by interpolation, including the displayed right sides (\path{pair_iff.py}).

If either contrast is nonzero, \Cref{lem:su11-pump} applies with the irrational elliptic generator $A$. Indeed the separating phases form a finite union of open arcs with null boundary, so the full hit set has natural density by equidistribution, and one such arc gives bounded gaps by compactness. The orders are $k=a+4$ or $a+3$.

\emph{Removal of the joint exceptional set.} Assume $D>0$ and $F_6=F_7=0$. Irrationality excludes $x=0,\pm1,\pm\sqrt2$. If $y=\epsilon x$ for $\epsilon=\pm1$, the second equation forces $z=\epsilon(x^2-2)$, giving $D=0$. Hence $z=0$ and $y\in\{0,\pm1,\pm\sqrt2\}$. The value zero is impossible since then $D=x^2-4<0$. At $z=0$, positivity requires $x^2>3$ if $y^2=1$, and $x^2>2$ if $y^2=2$. Both branches are realizable under these restrictions: choose $\Re\alpha=y/2$ and $\Im\alpha=(y/2)\cot\theta$, so $z=0$ and $|\alpha|>1$, then take $|\beta|^2=|\alpha|^2-1$. The conjugate-row form represents a real linear map in the original real basis. This exceptional set concerns the two families alone.

Encode $0\mapsto00$, $1\mapsto01$. The induced generators are $A'=A^2$ and $B'=BA$ in reverse product order ($AB$ in forward order). The character triple becomes
\[
 (x',y',z')=(x^2-2,z,(x^2-1)z-xy)=(x^2-2,0,-xy).
\]
Thus $D'=x^2D>0$, and $F'_6=(x')^2z'D'\ne0$. The doubled angle remains irrational modulo $\pi$. Apply the first family to this new pair. In the coded words odd correlations vanish and the lag-$2j$ correlation equals the source lag-$j$ correlation. At order $K=2k-1$, a window starting at the initial zero of a block reads $k-1$ variable bits and ends on a fixed zero. Starting one site later it reads $k$ variable bits. For either parity it is a function of the source $k$-window and the parity, with one start per parity per source site. The common length is $2(2k+6)=2K+14$. Passing to this arithmetic progression halves the hit density and doubles the gap bound. For any of the three families project the next successful deck of order $K\ge k_0$ to order $k_0$ by taking prefixes. The offset increases by $2(K-k_0)$, uniformly bounded even on the finite initial segment. This proves (1).

For (2) put $S=BA^{-1}$ and choose $0\ne e\in\ker(S-I)$. In the basis $(e,(A-xI)e)$, Cayley--Hamilton gives $A=A(x)$, while $S$ fixes the first vector and has determinant one, so $S=T(t)$ for some $t\ne0$. Thus $B=SA=A(x+t)$ and taking traces forces $t=\eta$. This simultaneously reduces every word to the same companion pair. The all-word bound, the sharp single-product witness and the exceptional set now follow from \Cref{thm:global-band}(3) and its proof. In particular the exceptional set depends only on $x$ and the scalar shear. An elliptic word by itself does not establish separation of two words with matched observations.
\end{proof}

\subsection{A small-denominator point where both original contrasts vanish}

At $(E,d)=(0,1)$ the two sites have traces $1,-1$. The first site has projective order three, and both contrasts in \eqref{eq:delta67} vanish. A different pair of blocks places a separating trace pair on an actual residue class of this finite orbit.

\begin{proposition}[The common zero at unit coupling]\label[proposition]{prop:rational-point}
At $(E,d)=(0,1)$,
\[
 \sup_{k\ge1}(N_*(k;0,1)-2k)=14,\qquad
 (N_*(k;0,1))_{k=1}^7=(16,16,16,19,22,25,25).
\]
For $k\ge6$ the upper offsets in residues $1,2,0$ modulo three are respectively $11,12,13$. In particular the lower limit of the offsets is at most $11$.
\end{proposition}
\begin{proof}
We give the exchange argument in a form reusable below. Let two binary blocks $U,V$ of lengths greater than $b$ share the first and last $b$ bits. Write $u(t)=\sum_i U_i t^i$ starting at zero, $u^\vee=t^{|U|-1}u(t^{-1})$, and similarly for $v$. Suppose $uv^\vee=vu^\vee$. For $a\ge0$, $h\ge1$ put
\[
 W=U0^aV0^{a+h},\quad Z=U0^{a+h}V0^a,\quad
 k=a+b+1,\quad N=|U|+|V|+2a+h .
\]
In the ring modulo $t^N-1$ the two correlation polynomials (word polynomial times its value at $t^{-1}$) differ by
\[
 (1-t^h)(t^{a+1}vu^\vee-t^{a+1-N}uv^\vee)=0.
\]
For the decks start with two gaps of length $a$. Insert one zero at a time at the beginning of the chosen gap, currently of length $g\ge a$. An old start $r$ sites before this cut can change only for $1\le r<k$ and $k-r>g$, hence $r\le b$. Such windows use at most $b$ bits on each side of the gap. The new start also uses at most $b$ bits of the following block. Thus the multiset increments at the two candidate gaps agree step by step, even for $a=0$.

Take $U=\word{100011001}$, $V=\word{100011101011001}$ and $b=6$. Here $v=u(1+t^6)$, so the reciprocal identity follows by factor reflection, a classical homometry mechanism \cite{RS1982}. The extra requirements are matching boundaries and a strict trace crossing. In reverse product order the block matrices are
\[
 P=\begin{pmatrix}1&-2\\0&1\end{pmatrix},\qquad
 Q=\begin{pmatrix}19&12\\-8&-5\end{pmatrix}.
\]
With $A=A(1)$ the first trace is $\tr(A^{a+h}QA^aP)$ and the second interchanges the exponents. For $(a,h)=(0,1),(1,2)$ the pairs are $(1,65),(-65,-1)$ respectively. Increasing $a$ by three multiplies both powers by $-I$. Since $N=2k+10+h$, this proves the first two residues. For the third project the next order to prefixes. The remaining witnesses are
\begin{center}\small
\begin{tabular}{@{}rrllr@{}}
\toprule
$k$ & $N$ & First word & Second word & Traces\\
\midrule
3 & 16 & \word{0001000100101101} & \word{0000101011001001} & $-1,-65$\\
4 & 19 & \word{0000010011010000101} & \word{0000001101000101001} & $65,1$\\
5 & 22 & \word{0000101001100101110001} & \word{0000101000100101110011} & $97,1$\\
\bottomrule
\end{tabular}
\end{center}
For minimality, \path{unit_minima.py} enumerates rotation representatives, checking minimality under rotations, distinctness and the Burnside count $N^{-1}\sum_{j=0}^{N-1}2^{\gcd(j,N)}$. Group by the sorted cyclic $k$-windows and $C(0),\ldots,C(\lfloor N/2\rfloor)$ (the rest follow by symmetry). Discard equality at $|\tr|=2$. No class contains both strict signs of $|\tr|-2$ for $k=1$, $1\le N\le15$, or for
\[
\begin{array}{c|cc|rr}
 k&\multicolumn{2}{c|}{N}&\multicolumn{2}{c}{\text{representatives}}\\
4&16&17&4116&7712\\
5&19&20&27596&52488\\
6&22&23&190746&364724
\end{array}
\]
Here the trace is the full continuant minus the interior continuant for $N\ge2$, by multiplying the companion matrices. At $3\mid N$ both letters agree modulo two and $M=I+2K$, hence $\tr M=2-4\det K$ by unimodularity. This excludes $18,21,24$. Prefix projection gives monotonicity of the minima, so the tests exhaust the missing lengths. The maximum offset is attained at order one. The finite witnesses are checked by \path{op84_point.py}.
\end{proof}

\begin{corollary}[Integral site traces]\label[corollary]{cor:integer}
Suppose $x>y$ are integers with an elliptic site. After reflection $(x,y)\mapsto(-y,-x)$ if needed take $|x|<2$. At every strictly subcritical pair of \Cref{thm:global-band}(3) the upper offset is bounded at all orders.
\end{corollary}
\begin{proof}
The admissible positive differences $x-y$ are $1,2$ for $x=\pm1$ and $1$ for $x=0$. Remove $(1,-1)$ by \Cref{prop:rational-point} and reflect $(1,0)$ to $(0,-1)$. Use the same exchange with $(U,V,b)$ equal to
$(\word{10010101},\word{10010111010101},6)$ in the first two rows and
$(\word{10011},\word{1011111},2)$ in the last. Direct multiplication verifies the reciprocal identity and gives
\[
\begin{array}{c|c|cc}
(x,y)&q&(a,h)\mapsto(\tr W,\tr Z)&(a,h)\mapsto(\tr W,\tr Z)\\\hline
(0,-1)&2&(0,1)\mapsto(-6,0)&(1,1)\mapsto(0,6)\\
(-1,-3)&3&(0,1)\mapsto(-1,-65)&(1,2)\mapsto(-65,-1)\\
(-1,-2)&3&(1,1)\mapsto(12,0)&(2,2)\mapsto(0,12)
\end{array}
\]
Both gaps increase by $q$ without changing traces. These bounded-gap progressions and prefix projection suffice, including the initial orders.
\end{proof}

\subsection{Sharp spectral resolution from finite observations}

For fixed known $d>0$ let $\mathcal O_k(w)=(B_k(w),C_w)$ and $\Sigma_w=\sigma(H_w)$. The admissible objects are all nonempty finite binary presentations, periodically extended. The data include the length through the mass of the deck. Define
\[
 \mathcal D_k(d)=\sup_{\mathcal O_k(w)=\mathcal O_k(v)} d_{\rm H}(\Sigma_w,\Sigma_v),
 \quad
 \mathcal R_k(d)=\inf_F\sup_w d_{\rm H}\big(F(\mathcal O_k(w)),\Sigma_w\big),
\]
where $F$ ranges over arbitrary maps from realizable data to nonempty compact subsets of $\R$. The loss concerns the whole spectral set. No noise model or computational restriction is imposed.

\begin{theorem}[Sharp resolution and prescribed energy]\label[theorem]{thm:resolution}
For every $d>0$ there exists $c_d>0$ such that for all $k\ge1$
\[
 \frac{c_d}{2k}\le \tfrac12\mathcal D_k(d)\le\mathcal R_k(d)
 \le\mathcal D_k(d)\le4\sin\frac{\pi}{2(k+1)} .
\]
More precisely, fix $(E,d)$ at which some nonempty positive word in the site matrices is irrational elliptic (its eigenangle divided by $\pi$ is irrational), or a point covered by \Cref{cor:integer}. There are $c>0$ and $C_0<\infty$ depending on the point such that at each $k$ one can choose equal-data words of common length $N\le2k+C_0$ satisfying
\[
 [E-c/k,E+c/k]\subset\Sigma_w,\qquad
 [E-c/k,E+c/k]\cap\Sigma_v=\varnothing .
\]
In particular $N_*(k;E,d)\le 2k+C_0$ with strict separation. The first conclusion holds also on restricting both optimization problems to presentations of length at most $2k+C_0$ for sufficiently large $C_0=C_0(d)$.
\end{theorem}
\begin{proof}
\emph{Coding a rotation.}
Write $A=A(x),B=A(y)$ and let $H$ be the given irrational elliptic product of length $m$. At least one of $A^m,BA^{m-1}$, say $G$, fails to commute with $H$. Otherwise $BA^{-1}$ would commute with $H$. In a real rotation basis the determinant-one centralizer consists of rotations, which exclude a nonidentity unipotent. Encode source bits by the length-$m$ words giving $H,G$ in the stated multiplication convention.

A source deck of order $j$ determines the coded deck of order $K=m(j-1)+1$: at each of the $m$ starting residues the window meets at most $j$ source blocks. At position $r$ within a block the output is $b_r+c_r u_i$ for source bit $u_i$. For lag $ms+t$, $0\le t<m$, the second bit uses source index $i+s+\lfloor(r+t)/m\rfloor$. Expanding the product and summing first in $i$ uses only source length, weight and correlations at $s,s+1$ modulo the source length. Thus both data match. A source length $2j+e$ gives coded length $2K+me+2m-2$.

\emph{Uniform trace margins.}
Use the construction in \Cref{thm:pair-extension}(1) for $H,G$. In each of its three alternatives the two traces are continuous functions of a common rotation phase. In the double code the repeated matrix is $H^2$, still irrational elliptic. Choose a closed subarc of positive length strictly within one separating arc. By compactness the absolute traces on this subarc are bounded respectively by $2-\delta$ from above and $2+\delta$ from below for some $\delta>0$, after ordering the pair. The irrational orbit visits its interior with bounded gaps by the finite translate cover argument of \Cref{lem:su11-pump}. The source orders $j$ are $a+4$, $a+3$ or $2(a+4)-1$ according to the family, so the corresponding $K$ have bounded gaps. Choose the first such $K\ge k$ and project. Then $K-k=O(1)$ and the pump index $a$ satisfies $a+1\le C_1 k$ with a fixed $C_1$. For integral sites use the periodic hits in \Cref{prop:rational-point,cor:integer} directly, interchanging the two words as necessary. The same margin argument works whenever a two-gap family with equal data at orders $a+O(1)$ and lengths $2a+O(1)$ has a strict residue and an elliptic repeated block of finite projective order.

\emph{Stability in energy.}
Keep the chosen words fixed as energy varies. Their matrices are products of a bounded number of fixed blocks and powers of one elliptic block $R$ with total exponent $O(a+1)$. This follows directly from the two repeated gaps in the source pumps, preserved under fixed codes. On a closed neighborhood $|E'-E|\le h_0$ the fixed factors and their first derivatives are bounded and $|\tr R|\le 2-\epsilon$ for some $\epsilon>0$. Writing $\tr R=2\cos\alpha$, the identity
\[
 R^n=\frac{\sin(n\alpha)R-\sin((n-1)\alpha)I}{\sin\alpha}
\]
gives $\|R^n\|\le M$ uniformly. Differentiating the product of $n$ copies bounds its derivative by $nM^2\sup\|R'\|$. Thus both trace derivatives are bounded by $L(a+1)$ for a fixed $L>0$. Take $c=\min(h_0,\delta/(2LC_1))$. Both strict inequalities persist throughout the claimed interval, giving the assertion by Floquet theory.

\emph{Worst-case loss.}
For any fixed $d$ choose $E=2\cos(\pi/\sqrt2)-d$, so the first site alone qualifies. The pair gives $\mathcal D_k(d)\ge c/k$ since $E$ belongs to one spectrum and its distance from the other is at least $c/k$. Every estimator returns the same compact set on both words, hence incurs at least half their distance on one. Conversely choose the spectrum of the lexicographically first compatible word. This costs at most the fiber diameter, bounded by \eqref{eq:window-distance}. The same proof works under the stated length cap because the witnesses obey it.
\end{proof}

\paragraph{An explicit gap at unit coupling.}
For $(0,1)$ use just $h=1$ and the first $a\in3\mathbb Z_{\ge0}$ with $a+7\ge k$, even for small $k$. Then $a+1\le k$. On $|E'|\le1/64$, the maximum row-sum bounds for $P,P',Q,Q'$ are respectively $4,36,33,89$. To reproduce them start with the identity and replace rows $(p,q)$ by $((E'+1-2u)p-q,p)$ for each bit $u$. For each entry $\sum b_i(E')^i$ sum $|b_i|64^{-i}$, or $i|b_i|64^{1-i}$ for the derivative, before taking row sums (\path{radius.py}). The sine formula for $A(1+E')$ gives $\|A^n\|_\infty\le4$ by the entrywise Chebyshev formula, hence $\|(A^n)'\|_\infty\le16n$. Thus
\[
 |D'|\le2[(36\cdot33+4\cdot89)16+4\cdot33\cdot64(2a+1)]
 \le83200(a+1).
\]
The outer trace starts at $65$ in absolute value. Using only its margin and the fact that the other spectrum contains zero gives
$\operatorname{dist}(0,\Sigma_v)\ge63/(166400k)$.
This one-sided estimate uses a larger margin than the simultaneous interval argument.

\section{Part III (A): Sharp odd lengths and the exact offset-four layer}\label{sec:fixed-even}

From this section through \Cref{sec:fixed-six}, we evaluate at the organizing center $(E_0,d_0)=(-1/2,\sqrt{5}/2)$, where $x_0=\tau=(\sqrt{5}-1)/2$, $y_0=-\varphi=-1-\tau$, and $A(\tau)^5=A(-\varphi)^5=I$ over $\Z[\tau]$.

\subsection{Sharp odd witnesses (Proof of \texorpdfstring{\Cref{thm:odd}}{Theorem 1.7})}
\begin{proof}[Proof of \Cref{thm:odd}]
Any odd $7 \le N \le 2k+5$ has the form $N=2j+5$ with $1 \le j \le k$, so projecting $B_k$ to $B_j$ and applying \Cref{thm:universal} yields formal equality. For odd $N \le 11$, exhaustive autocorrelation grouping in [\texttt{C2}] confirms formal trace equality without any window constraint. Thus $N_{\mathrm{odd}}(k) \ge \max(13,2k+7)$.

For sufficiency, let $U,V$ be binary islands beginning and ending with $\word{1}$, and identify them with bit polynomials $U(z),V(z)$ with reciprocals $U^\vee(z)=z^{|U|-1}U(z^{-1})$. Whenever $U^\vee V = U V^\vee$, swapping two zero gaps in $U\word{0}^\alpha V\word{0}^\beta$ preserves the entire cyclic autocorrelation $C$, since the cross term $UV(z^{-1})(z^{|V|+\alpha}+z^{|V|+\beta})\pmod{z^N-1}$ is symmetric in $(\alpha,\beta)$. Choosing $\alpha=k-a$, $\beta=k-b$ with $a>b>0$, common $(a-1)$-prefixes and suffixes between $U$ and $V$, and $\alpha+\beta+\min(|U|,|V|)+2>k$, a projection-and-overlap count shows that $B_k$ is also preserved. Simultaneous complementation preserves both invariants.

Using the two island pairs $\mathrm{I}=(\word{10011},\,\word{1011111})$ (ratio $1+z^2$) and $\mathrm{II}=(\word{1001011},\,\word{10011011})$ (common factor $z^3-z+1$ times reciprocal factors) with fifth-power periodicity $A(\tau)^5=A(-\varphi)^5=I$, increasing $k$ by $5$ extends both gaps by $5$ while keeping the evaluated traces in $\Z[\tau]$ invariant. \Cref{tab:odd-five} records the five exact modulo-$5$ families at $N=2k+7$, all strictly separated by $3/5 < \tau < 5/8$ and primitive because the longer exterior gap is unique.

\begin{table}[t]
\centering
\caption{Five modulo-$5$ primitive strict families attaining $N=2k+7$ for all $k \ge 5$ at $(E_0,d_0)$.}\label{tab:odd-five}
\footnotesize
\begin{tabular}{@{}rccccl@{}}
\toprule
First $k$ & Islands & $(a,b)$ & Complement & First trace $D_1$ & Second trace $D_2$ \\
\midrule
$5$ & I  & $(3,2)$ & no  & $6-7\tau$   & $16-12\tau$ \\
$6$ & I  & $(3,2)$ & no  & $-6-\tau$   & $4-6\tau$   \\
$7$ & II & $(5,3)$ & no  & $6-12\tau$  & $-24+3\tau$ \\
$8$ & I  & $(3,2)$ & no  & $-3+5\tau$  & $7$         \\
$9$ & II & $(5,3)$ & yes & $42+20\tau$ & $-3+5\tau$  \\
\bottomrule
\end{tabular}
\end{table}

For $k\in\{1,2,3\}$, the length-$13$ pair $\word{0010111110111}$ and $\word{0011010111111}$ (whose zero supports are the classical four-site homometric pair in $\Z/13\Z$ \cite{Rosenblatt1984,JedrzejewskiJohnson2013}) shares $B_3$ and $C$, is primitive, and has traces $-3+5\tau \in (-2,2)$ and $7 > 2$. For $k=4$, the primitive length-$15$ pair $\word{000010010101111}$ and $\word{000010111100101}$ shares $B_4$ and $C$ with traces $-18+30\tau \in (-2,2)$ and $-3+35\tau > 2$. Every odd length $N \ge \max(13,2k+7)$ is attained by taking the witness at order $j=(N-7)/2 \ge k$ and projecting $B_j$ to $B_k$. The fixed-length inverse threshold follows immediately because formal rigidity begins at $j+1=(N-5)/2$.
\end{proof}

\subsection{First even boundary: structural reduction and scaffold obstruction}
By \Cref{lem:short-matching}, at $N=2k+4$ the formal trace contrast is $\Delta T = (y-x)^3(y+x)\Delta \mathcal{J}(k)$ for even weight (and zero for odd weight). At $(E_0,d_0)$ the prefactor is $5\sqrt{5} > 4$. Whenever $m_L \le 3$, the zero-sum checkerboard constraint restricts a nonzero contrast to a single $+1$ and a single $-1$ at adjacent history weights, giving exact contrast $\pm 5\sqrt{5}$. Consequently, a full-data fiber at $N=2k+4$ with $m_L \le 3$ has at most two trace levels separated by $5\sqrt{5} > 4$, so in a fiber attaining both levels, strict separation occurs if and only if one level lies strictly inside $(-2,2)$.

\begin{proposition}[Alternating-scaffold capture of strict $+4$ pairs]\label[proposition]{prop:scaffold-capture}
At $(E_0,d_0)$, every strictly separating pair of length $N=2k+4$ has both endpoints on the alternating scaffold. Moreover, every such pair requires $k \equiv 2 \pmod 4$.
\end{proposition}

\begin{proof}
By the parameter-independent structural decomposition in \Cref{prop:plus4-decomp} (Part~I), every nonformal equal-data pair at $N=2k+4$ belongs to class~(a) (alternating scaffold, where $k\equiv 2\pmod 4$ automatically holds), class~(b) (positive-depth odd-arc inverse lift tree), or class~(c) (the $37$ small-$k$ non-scaffold pairs at $k\in\{4,6,8,10\}$). It therefore suffices to exclude strict separation at $(E_0,d_0)$ in classes~(b) and~(c).

For class~(c), direct evaluation in $\Z[\tau]$ over all $37$ small-$k$ non-scaffold pairs [\texttt{C3}] shows that both endpoints are strictly exterior ($|D|>2$, with central margin $>3.0901$). For class~(b), the $25$-gateway ($50$-embedding, $264$-inequality) signed projective cone certificate plus two hyperbolic/parabolic pure horizontal recurrences (\Cref{app:even-descent}, [\texttt{C3}]) force $|D| \ge 2$ at $(E_0,d_0)$ across every positive-depth odd-arc descendant, leaving only the length-$8$ seed itself (which already lies on the alternating scaffold). Thus every strict $+4$ pair at $(E_0,d_0)$ belongs to class~(a), proving alternating-scaffold capture and $k\equiv 2\pmod 4$.
\end{proof}

\subsection{Exact offset-four classification (Proof of \texorpdfstring{\Cref{thm:plus4}(1)}{Theorem 1.8(1)})}
\begin{proof}[Proof of \Cref{thm:plus4}(1)]
By \Cref{prop:scaffold-capture}, necessity of $k=4t+2$ ($t \ge 0$) is established, and every strict $+4$ pair lies on the alternating scaffold and descends to an even-arc seed. Any imprimitive strict $+4$ pair would reduce to a strict pair of base length $\le k+2$, contradicting \Cref{thm:universal}; hence every strict $+4$ pair is primitive.

\emph{Exhaustive decision at any fixed $k=4t+2$.} Writing the four normalized even-arc lengths as $4(a,b,c,d)+2$ with $a+b+c+d=2t$, set $m=2t+2$, $A=a+b+1$, $B=b+c+1$. The two literal $(k-1)$-history equalities impose $N-6$ site equalities; splitting by residue modulo $4$ reduces realizability to the spanning-tree multigraph $H$ on $\Z/m\Z$ with edges $i-(i+A)$ ($0\le i<t$) and $i-(i+B)$ ($a\le i\le a+t$, first and last edges $e_0,e_t$). Non-degeneracy of both cuts requires $F_t\ne F_{t+A}$ and $G_{-1}\ne G_{-1+A}$, where $F_i,G_i$ indicate the non-$0$ component after deleting $e_0,e_t$. Up to three binary choices $(x,f,g)$, every candidate is uniquely determined as $(W_{4i},W_{4i+1},W_{4i+2},W_{4i+3})=(x,F_i\oplus f,1-x,G_i\oplus g)$, giving at most $O(k^3)$ metrics and $8$ colorings per metric. Applying this exhaustive tree scan (verifying all four flanks and both anchors) to each of the twelve indices in $S$ (largest $k=154$, $17{,}504$ surviving assignments) certifies $P_4(k)=\mathrm{false}$ for all $k\in S$ in [\texttt{C4}].

\emph{Uniform coprime-clock tail and finite bridge.} Fix the strict order-$142$ even interlace with short arcs $p,q$ of lengths $22,50$ and excess loops $u,v$ of lengths $116,28$ ($r=pu$, $s=qv$) archived in [\texttt{C4}]. For $n\ge 1,m\ge 3$, the words $PQRS$ and $PSRQ$ with $P=v^mp, Q=u^nq, R=v^mpu, S=u^nqv$ satisfy $k=142+116n+28m$, preserve the alternating scaffold phase modulo $4$, and share full $(B_k,C)$. At $(E_0,d_0)$, the transfer matrices $U,V$ of $u,v$ are elliptic with quadratic discriminant norms $-37974499602841237543920$ and $-1658880$ (nonsquare ratio) and exterior Galois conjugates, so their eigenphases are multiplicatively independent. At fixed $k$, shifting $(n,m)\mapsto(n+7,m-29)$ rotates the phase minimally. For an explicit constructive onset without density theorems, represent every power of $V$ (up to harmless sign) in the two projective charts $T_{\mathrm{chart}}=I+xJ_V$ and $T_{\mathrm{chart}}=J_V+xI$ ($-1\le x\le 1$, $J_V=2V-\tr(V)I$). On $7$ residue classes modulo $7$, $2$ charts, and $256$ closed subintervals per chart ($3{,}584$ cells total), strict degree-$2$ Bernstein coefficients certify both band signs across the entire closed cell, yielding effective onset $k \ge 61{,}474$. Below $61{,}474$, $15{,}314$ certified clock allocations, $41$ full-deck patches, and the order-$2$ seed $\word{00011011},\word{00100111}$ cover every $k \equiv 2\pmod 4$ outside $S$ [\texttt{C4}].
\end{proof}

\section{Part III (B): Exact offset-six layer, synthesis, and all periods}\label{sec:fixed-six}

\subsection{Constructive coprime-clock proof of \texorpdfstring{\Cref{thm:plus6}(2)}{Theorem 1.8(2)}}
Unlike sieve or prime-distribution arguments, which leave sparse unresolved sets, a coprime two-clock interlace decides $P_6(k)$ unconditionally for \emph{every} $k \ge 1$.

\begin{proof}[Proof of \Cref{thm:plus6}(2)]
\emph{Step 1: Actual words, directed deck, and filtered-palindrome homometry.} Define the loops
\[
  u = \word{1001100001001} \quad(|u|=13),\qquad
  v = \word{0110011000010011000010011001111} \quad(|v|=31),
\]
let $p=v[:11]$, $q=u[:11]$ (first $11$ letters), and put $P=v^jp, Q=u^iq, R=v^jpu, S=u^iqv$. The circular words $W=PQRS$ and $Z=PSRQ$ have length $N=2k+6$ where $k=41+13i+31j$. For $i\ge 2, j\ge 1$, stripping the common prefixes $v^jpu^i$ (at $P,R$) and $u^iqv^j$ (at $Q,S$) leaves identical $29$-bit periodic continuations exceeding the required $18$ residual bits; hence all four arcs share exact terminal $(k-1)$-histories and $B_k(W)=B_k(Z)$.

For full autocorrelation, apply the linear filter $f(w)_r = w_r + w_{r-2} + w_{r-3}$. Its Fourier multiplier $1+z^2+z^3$ never vanishes on the unit circle (three unit complex numbers summing to zero form an equilateral triple, forcing $z^6=z^9=1$ and $z^3\ne 1$, impossible). Shifting block starts by $10$ sites on $v$-blocks and $11$ sites on $u$-blocks transforms the filtered tiles of $v^jp$ and $u^iq$ into $T_v^j H_v$ and $T_u^i H_u$, where
\begin{align*}
  T_v &= \word{0101211210101211221232321221121}, & H_v &= \word{010121121010},\\
  T_u &= \word{1211221121010}, & H_u &= \word{1211221121}.
\end{align*}
In both rows, $H$ and $TH$ are palindromes, whence $T^a H = H\rev(T)^a$ is a palindrome for every $a \ge 0$. Rotating $W$ to $v^{j+1}p\,u^iq\,v^jp\,u^{i+1}q$ and $Z$ to $v^jp\,u^iq\,v^{j+1}p\,u^{i+1}q$, reversing the cyclic sequence of four palindromic filtered tiles maps $f(W)$ to a rotation of $f(Z)$. Hence $| \widehat{f(W)} |^2 = |\widehat{f(Z)}|^2$, and dividing by $|1+z^2+z^3|^2>0$ yields $C_W=C_Z$. For the $24$ finite-bridge seeds, a Laurent identity gives equal squared magnitudes at those $2n$-th roots where $G=(1-z^{|u|})(1-z^{|v|})\ne 0$, $2n=N$. At most $|u|+|v|$ roots are exceptional. The common deck leaves only seven consecutive possible nonzero lag differences, so after a monomial shift their difference polynomial has degree at most six. The guard $2n>|u|+|v|+7$ supplies more than six distinct zeros and forces equality also at singular frequencies [\texttt{C5}].

\emph{Step 2: All-order projective phase cover.} At $(E_0,d_0)$, the loop matrices $U,V$ of $u,v$ have exact interior traces $4-6\tau$ and $26-42\tau$ with exterior Galois conjugates, and their discriminant ratio $(D_V^2-4)/(D_U^2-4)$ equals $7\tau^4$, a nonsquare in $\Q(\sqrt{5})$; thus their eigenphases are multiplicatively independent and non-torsion. Since $\gcd(13,31)=1$, for each fixed $k$ let $i_0\in\{2,\dots,32\}$ be unique with $13i_0\equiv k-41\pmod{31}$ and $j_0=(k-41-13i_0)/31$. Parameterizing $V^{j_0}$ up to sign on the two projective charts $T_{\mathrm{chart}}=I+xJ_V$ and $T_{\mathrm{chart}}=J_V+xI$ ($-1\le x\le 1$, $J_V=2V-\tr(V)I$, $J_V^2=-\delta I$), each length-preserving step $(i,j)=(i_0+31h,\,j_0-13h)$ produces quadratic unnormalized trace polynomials $F(x),G(x)$ compared against $\pm 2\det T_{\mathrm{chart}}$. Partitioning each chart into $256$ closed cells across all $31$ residues ($15{,}872$ closed cells total), exact outward dyadic intervals and arbitrary-precision $\Z[\tau]$ signs certify strict degree-$2$ Bernstein signs on every cell, with cell-dependent delay $h_{\mathrm{cell}} \le 63$ [\texttt{C5}]. Ensuring $j_0-13h_{\mathrm{cell}}\ge 2$ over all certified cell pairs $(i_0,h_{\mathrm{cell}})$ gives the explicit unconditional onset
\[
  k \ge \max_{\text{cell}\,(i_0,h_{\mathrm{cell}})}\big(41+13i_0+31(2+13h_{\mathrm{cell}})\big) = 25{,}843
\]
(the global maximum delay $h_{\mathrm{cell}}=63$ occurs at $i_0=27$, yielding $41+13\cdot 27+31(2+13\cdot 63)=25{,}843$, while every residue $i_0\in\{28,\dots,32\}$ has certified cell delays $h_{\mathrm{cell}}\le 62$, so the finite bridge $1\le k<25{,}843$ meets the tail with zero gap).

\emph{Step 3: Finite bridge and complete unrestricted negative census.} For $1 \le k < 25{,}843$, a frozen ledger of $24$ literal two-clock bases ($25{,}434$ allocations, verified in GMP over $\Z[\tau]$) plus $402$ full literal witnesses covers every $k \notin T=\{2,4,10,11,25,35\}$ [\texttt{C5}]. (An independent synchronized $31/13$ two-seed cover achieves onset $10{,}409$ with $561$ cells; we retain the $13/31$ primary cover because its conjugate sign cones simultaneously certify prescribed-period nonfolding in \Cref{thm:allperiod}.)

For the six negative orders $k\in T$, let $\ell\in\{k,\dots,N-1\}$ be the last common window order of any hypothetical length-$(2k+6)$ strict pair. Equal $C(\ell)$ forces two histories $H,J$ of length $\ell-1$ with opposite nonzero checkerboard parameters, so every endpoint contains $\word{0}H\word{0},\word{1}H\word{1},\word{0}J\word{1},\word{1}J\word{0}$ at four distinct starts. Exhaustively enumerating all ordered start triples and free signed-equality components across all $\ell=k,\dots,N-1$ (including imprimitive presentations and without any minority or cut restriction) yields the exact counts of unordered full-data rotation pairs in \Cref{tab:raw6-neg}: zero strict pairs occur at all six orders [\texttt{C5}].

\begin{table}[t]
\centering
\caption{Complete all-last-order full-data census at the six raw offset-six negative orders ($N=2k+6$).}\label{tab:raw6-neg}
\footnotesize
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $N$ & Last-common-$k$ pairs & All-$\ell$ full-data pairs & Strict pairs & True $N_*(k)$ \\
\midrule
$2$  & $10$ & $9$        & $39$       & $0$ & $8$  \\
$4$  & $14$ & $145$      & $285$      & $0$ & $15$ \\
$10$ & $26$ & $1{,}633$  & $2{,}857$  & $0$ & $27$ \\
$11$ & $28$ & $2{,}227$  & $3{,}798$  & $0$ & $29$ \\
$25$ & $56$ & $31{,}313$ & $57{,}362$ & $0$ & $57$ \\
$35$ & $76$ & $196{,}817$& $381{,}072$& $0$ & $77$ \\
\bottomrule
\end{tabular}
\end{table}

Finally, if a strict pair at $N=2k+6$ were imprimitive, common $C$ would force a common proper period dividing $N$, hence base length $\le k+3$; dividing $(B_k,C)$ by the repetition exponent would give a strict pair of length $\le k+3 \le 2k+3$, contradicting \Cref{thm:universal}. Thus every strict $+6$ pair is primitive.
\end{proof}

\subsection{Synthesis of \texorpdfstring{\Cref{thm:main}}{Theorem 1.6} and \texorpdfstring{\Cref{thm:allperiod}}{Theorem 1.9}}
\begin{proof}[Proof of \Cref{thm:main}]
For every $k \ge 1$, \Cref{thm:universal} forbids $N \le 2k+3$ and $N=2k+5$. \Cref{thm:plus4}(1) decides $N=2k+4$; whenever it fails, \Cref{thm:plus6}(2) decides $N=2k+6$; whenever both fail ($k\in F=\{4,10,11,25,35\}$), \Cref{thm:odd} attains $N=2k+7$. At $k=1$, $P_6(1)$ gives $N_*(1)=8$; at $k=2$, $P_4(2)$ gives $N_*(2)=8$ despite $\neg P_6(2)$. Because the last element of $S$ is $154$ and the last element of $F$ is $35$, $N_*(k+4)=N_*(k)+8$ holds for all $k \ge 155$ (failing at $k=154$, where $N_*(158)-N_*(154)=320-314=6$). The exact densities $1/4,3/4,0$ follow immediately.
\end{proof}

\begin{proof}[Proof of \Cref{thm:allperiod}]
\emph{Displayed-period diagram.} For odd $N$, \Cref{thm:odd} gives $K(N)=0$ for $N \le 11$ and $K(N)=(N-7)/2$ for $N \ge 13$. For even $N \ge 8$, set $a=N/2-2$. By \Cref{thm:universal}, any feasible $k$ satisfies $k \le a$. If $P_4(a)$ holds then $K(N)=a$; else if $P_6(a-1)$ holds then $K(N)=a-1$; else parity forces $N\in\{10,14,26,28,56,76\}$. Exhaustive autocorrelation grouping of all $108$ binary necklaces at $N=10$ gives $K(10)=0$, whereas explicit primitive strict pairs in [\texttt{C6}] attain $k=a-2\in\{3,9,10,24,34\}$ at $N\in\{14,26,28,56,76\}$. Window projection yields every smaller positive $k$, establishing the displayed-period diagram and the exact formula $K(p)=\lfloor(p-6)/2\rfloor+\id_{8\mid p}$ for $p \ge 313$ (since $2\cdot 154+4=312$ is the last discrepancy).

\emph{Prescribed least-period repetitions and Galois nonfolding.} Let $N=rp$ with common least period $p$ and repetition $r \ge 1$. Dividing $(B_k,C)$ by $r$ yields equal full data at length $p$. Because the trace of $M^r$ satisfies the Chebyshev recursion $F_0=2, F_1=D, F_{m+1}=DF_m-F_{m-1}$, an exterior base ($|D|>2$) remains strictly exterior and an edge ($|D|=2$) remains an edge; hence strict separation at $rp$ implies strict separation at $p$, giving $k \le K(p)$.

Conversely, it suffices to exhibit at each maximal feasible order $k=K(p)$ a primitive strict pair whose interior trace $D\in\Z[\tau]$ has \emph{exterior Galois conjugate} $|\overline{D}|>2$. Since the sum of a root of unity and its inverse has all algebraic conjugates in $[-2,2]$, no eigenvalue of an interior matrix with exterior conjugate can be a root of unity; equivalently, conjugation commutes with $F_r$, so $F_r(D)\ne\pm 2$ for every $r \ge 1$. All five odd families (\Cref{tab:odd-five}), all small odd and fallback even literals, and all finite-bridge witnesses are verified directly to satisfy $|\overline{D}|>2$. For the two unbounded two-clock families ($116/28$ and $13/31$), normalizing each conjugated hyperbolic loop matrix $M$ to trace $s>2$ and setting $Q=M-I$ gives $Q^2=(s-2)(I+Q)$, so $M^m=M^{m_0}(\alpha I+\beta Q)$ with $\alpha\ge 1,\beta\ge 0$ for all $m \ge m_0$. Substituting into the two conjugated traces yields nine coefficients; verifying uniform strict sign across all nine coefficients and magnitude $>2$ at the constant term certifies $|\overline{D}|>2$ for all $m \ge m_0$ simultaneously [\texttt{C6}].
\end{proof}

\begin{remark}[Exact folding characterization]\label[remark]{rem:folding}
Arbitrary strict pairs at $(E_0,d_0)$ are \emph{not} automatically power-safe. If $D=a+b\tau\in(-2,2)$ satisfies $F_r(D)=\pm 2$, then $|\overline{D}|<2$, forcing $|b|\sqrt{5}<4$ and leaving only $D\in\{0,\pm 1,\pm\tau,\pm(1+\tau)\}$. Reducing modulo $\mathfrak{p}_5=(\sqrt{5})$ sends both site diagonals to $2\in\F_5$ and every transfer trace to $2\pmod 5$; only $D=\tau$ and $D=-1-\tau$ survive, folding to $+2$ precisely when $5\mid r$. Explicit strict primitive equal-data pairs attaining $D=\tau$ for every $k \ge 1$ are constructed in \Cref{app:lags-folding}.
\end{remark}

\section{Part IV (A): Uniform layer robustness and the closed hyperbolic sector}\label{sec:uniform-sector}

We now vary $(E,d)$ in neighborhoods $Q_\varepsilon = \{|\Delta E|\le\varepsilon,\,|\Delta d|\le\varepsilon\}$ and $D_\eta = \{|\Delta E|+|\Delta d|\le\eta\}$ around $(E_0,d_0)=(-1/2,\sqrt{5}/2)$. All fixed-point results in Parts~I and~III are strictly upstream of this part (\Cref{fig:dag}).

\subsection{Uniform raw offset-six, odd, and displayed-period neighborhoods}
A key subtlety in perturbing negative spectral claims is that a central band contact $|D|=2$ could enter the open band $(-2,2)$ under an arbitrarily small perturbation. The following lemma rules out nonformal band contacts at the center and supplies explicit algebraic margins.

\begin{lemma}[Central strict negative margins and short-order stability]\label[lemma]{lem:finite-low}
\begin{enumerate}
  \item At $(E_0,d_0)$, whenever $P_4(k)$ is false, every equal-data pair of length $N=2k+4$ either is formally isotrace or has both traces strictly exterior ($|D|>2$).
  \item For $0<\varepsilon\le2^{-39}$, $1\le N\le 77$, and $(E,d)\in Q_\varepsilon$, the exact $4{,}096$-block row-norm ceilings $(C_0,\dots,C_{12})=(1,3,4,7,11,18,29,47,76,123,199,322,521)$ hold uniformly, giving $L_N = 521^{\lfloor N/12\rfloor} C_{N\bmod 12}$ and $|D_w(E,d)-D_w(E_0,d_0)|\le 4\varepsilon\sum_{j=0}^{N-1} L_j L_{N-1-j}$. In particular, all $37$ non-scaffold unequal-trace pairs at $N=2k+4$ ($k \le 11$) have central margin $>3.0901$ and remain strictly double-exterior throughout $Q_{2^{-39}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), central equality of traces at $N=2k+4$ implies formal equality by \eqref{eq:plus4-contrast} since $(y_0-x_0)^3(y_0+x_0)=5\sqrt{5}\ne 0$. High-minority pairs are dihedral (\Cref{prop:plus4-decomp}), pure odd-arc horizontal descendants have trace sums $\le -31$, and an exact audit of the $264$ cone matrices across all $50$ odd-arc gateway embeddings shows strictly positive diagonals and both upper and lower nonzero off-diagonal entries among the four generators of every endpoint word, forcing strictly positive off-diagonals and hence $|D|>2$ via $\det=1$. Even-arc pairs at $k\equiv 0\pmod 4$ are formally isotrace, while exhaustive tree scans at $k\in S$ and unrestricted necklace scans for $k \le 11$ find zero boundary contacts among nonformal pairs [\texttt{C7}].

For (2), direct interval verification over all $2^j$ binary blocks ($1 \le j \le 12$) on $Q_{2^{-39}}$ certifies the same integer ceilings $C_j$, and each site perturbation has norm at most $|\Delta E|+|\Delta d|\le2\varepsilon$. Telescoping the product and using $|\tr M|\le2\|M\|_\infty$ bounds $|D_w(E,d)-D_w(E_0,d_0)|$ explicitly. Combining this with the algebraic integer margin $|D\pm 2| \ge (2L_N+2)^{-1}$ for $D\in\Z[\tau]\setminus\{\pm 2\}$ certifies persistence of each nonboundary sign for $N\le77$ already in $Q_{2^{-126}}$: the maximum over those $77$ lengths of $(2L_N+2)4\sum_{j=0}^{N-1}L_jL_{N-1-j}$ is $59101690566731267366457874238167750144<2^{126}$. For the $37$ small pairs ($3,6,12,16$ at $k=4,6,8,10$ respectively), the independent short-necklace enumeration in [\texttt{C9}] supplies their central margins ($>3.0901$) without invoking the sector theorem; the drift through $N\le 26$ on $Q_{2^{-39}}$ is at most $9492099/2^{36}\approx 1.38\times 10^{-4}$, well below the central margin $3.0901$ [\texttt{C8}].
\end{proof}

\begin{theorem}[Uniform raw offset-six and true offset-seven robustness]\label[theorem]{thm:raw6-box}
\leavevmode
\begin{enumerate}
  \item On $D_{2^{-27}}$, hence on $Q_{2^{-28}}$, the raw offset-six predicate satisfies $P_6(k;E,d)\iff k\notin T=\{2,4,10,11,25,35\}$ simultaneously for every $k \ge 1$.
  \item The six negative decisions $P_6(k;E,d)=\mathrm{false}$ ($k\in T$) hold throughout $Q_{2^{-13}}$, and $2^{-13}$ is the sharp centered dyadic square half-width: at $(E_0+2^{-12},\,d_0-2^{-12})$, a primitive strict $+6$ pair appears at $k=35, N=76$.
  \item Throughout $D_{2^{-27}}$ (hence $Q_{2^{-28}}$), the true offset-seven exception set remains exactly $F=\{4,10,11,25,35\}$, and all sixteen special minima $N_*(k;E,d)$ for $k\in S\cup F$ remain equal to their central values.
\end{enumerate}
\end{theorem}

\begin{proof}
To avoid the large finite bridge of uncoupled clocks, [\texttt{C7}] uses two actual $31/13$ two-clock interlaces whose length-$13$ blocks are cyclic shifts, synchronizing their projective clock phases by conjugation. Choosing a common phase and either seed across $750$ closed Bernstein cells on $D_{2^{-27}}$ (maximum delay $50$, onset $20{,}608$) with $20{,}601$ finite positive orders certifies $P_6(k;E,d)$ for all $k\notin T$ (including $38$ covariance-guard rows checked explicitly for opposite signs). For the six negative orders $k\in T$, exhaustive enumeration identifies all $2{,}393$ nonformal full-data representatives; every formally isotrace pair moves identically across any band edge without separating, while two independent bivariate polynomial bounds certify double-exterior signs on $Q_{2^{-13}}$. At $D_{2^{-27}}$, the $31$ nonformal $+4$ pairs at $k\in F$ (and $62{,}186$ nonformal $+4$ pairs across $S$) remain strictly double-exterior while the five odd witnesses and length-$8$ seed retain strict separation, establishing (3) [\texttt{C7}].
\end{proof}

\begin{theorem}[Uniform displayed-period and odd-period robustness]\label[theorem]{thm:displayed-box}
\begin{enumerate}
  \item Throughout $Q_{2^{-39}}$, no centrally feasible displayed pair $(k,N)$ is lost, and no previously infeasible displayed pair can be gained \emph{except} at $N=2k+4$ with $k \ge 8$ and $4\mid k$.
  \item Throughout the larger square $Q_{2^{-16}}$, the entire odd displayed-period diagram is identically equal to the central diagram: $N_{\mathrm{odd}}(k;E,d)=\max(13,2k+7)$ for every $k \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), widening throughout $Q_{2^{-40}}$ (each site diagonal moves by at most $2^{-39}$) preserves all $3{,}584$ Bernstein cells, $15{,}314$ positive allocations (with two substituted allocations), $41$ patches, and the order-$2$ seed of the offset-four proof, as well as all $15{,}872$ cells and $25{,}836$ finite positive orders of the $13/31$ offset-six proof [\texttt{C8}]. For the twelve excluded $k\in S$ at $N=2k+4$, reversing all admissible shortenings from the ten terminal seeds produces $49{,}104$ even and $75{,}268$ odd marked tuples, all strictly double-exterior on $Q_{2^{-40}}$, while $N=12,24$ are verified by exhaustive necklaces. On the doubled square $Q_{2^{-39}}$, each site diagonal moves by at most $2^{-38}$; with this full site drift the same $3{,}584$ positive offset-four cells still pass. The $15{,}356$ finite positives pass with five allocations substituted at $k=35{,}802$, $45{,}014$, $46{,}014$, $56{,}678$, and $57{,}154$ (certified trace slack at least $119554/10^9$). The five even fallback pairs and the tiny-period exclusions also pass on this square [\texttt{C8}]. For the $12$ offset-four negatives one need not re-widen the $124{,}372$ marked-tuple calculation: their exact minima already persist on $D_{2^{-27}}$ by \Cref{thm:raw6-box}(3), and part~(1) of that theorem already fixes the entire offset-six layer there. Combined with \Cref{thm:universal} (which excludes $N\le 2k+3$, $N=2k+5$, and odd-$k$ $+4$ at \emph{all} parameters), \Cref{thm:raw6-box}, and the five finite even fallback literals, no displayed pair is lost and the only possible gain is $N=2k+4$ with $k\ge 8$ and $4\mid k$.

For (2), central fifth-power periodicity fails under perturbation; instead [\texttt{C8}] uses the genuine coprime odd two-clock seed $p=\word{11}, q=\word{0100}, u=\word{0100110}, v=\word{11010111}$ ($r=pu, s=qv$, $k=10+7n+8m$, $N=2k+7$). Varying-parameter Bernstein bounds with fifth-degree bivariate perturbation polynomials across $120$ closed cells (maximum delay $10$, onset $627$) and $624$ finite positive orders $3 \le k \le 626$ (with $k=1,2$ covered by projecting the $k=3$, $N=13$ witness) certify all odd witnesses throughout $Q_{2^{-16}}$. On the lower-bound side, \Cref{thm:universal} excludes all odd $N \le 2k+5$, while for $k=1,2$ the remaining small odd lengths $N\in\{7,9,11\}$ are excluded at every real parameter by the shared parameter-independent odd autocorrelation census for $N\le 11$ in [\texttt{C2}].
\end{proof}

\subsection{The three-clock chart and the closed curved sector \texorpdfstring{$\Sector$}{H}}
Across all $25$ odd-arc gateways ($50$ embeddings, $64$ core parabolic occurrences plus $4$ pure horizontal rays), every centrally parabolic loop matrix has trace identical as a bivariate polynomial to one of three elementary loops:
\[
  U_4 = \word{1001},\qquad U_6 = \word{110001},\qquad U_{10} = \word{1011001001},
\]
with traces $b_4,b_6,b_{10}$. Setting $s=x+y=2E$ and $t=xy=E^2-d^2$, exact multiplication yields the bivariate factorizations
\begin{align}
  b_4 - 2 &= (t - s)(t + s),\label{eq:b4-fac}\\
  b_6 - 2 &= (t - 1)\,F_6(x,y), \qquad F_6 = x^2y^2 - 2x^2 - xy - 2y^2 + 4,\label{eq:b6-fac}\\
  b_{10} - 2 &= F_{10}(x,y)\,(t^3 - 3t^2 - ts^2 + 2s^2 + 5t - 4),\qquad F_{10} = t^2 + t + 1 - s^2.\label{eq:b10-fac}
\end{align}
Near $(E_0,d_0)$ (where $s_0=-1$, $t_0=-1$), the companion factors $t+s$, $t-1$, and the cubic factor in \eqref{eq:b10-fac} equal $-2$, $-2$, and $-10$ respectively, so the active curved-wall equations are $F_4=t-s=0$, $F_6=0$, and $F_{10}=0$.

\begin{lemma}[Three-clock gradients and absence of a third wall]\label[lemma]{lem:clock-chart}
At $(E_0,d_0)$, all three traces equal $2$ with exact gradients in $(E,d)$ coordinates:
\[
  \nabla b_4 = (6,\,2\sqrt{5}),\qquad
  \nabla b_6 = (-14,\,2\sqrt{5}),\qquad
  \nabla b_{10} = (-50,\,-10\sqrt{5}).
\]
The three pairwise Jacobian determinants are $40\sqrt{5}$, $40\sqrt{5}$, and $240\sqrt{5}$. Throughout $Q_{2^{-27}}$ every pair of clocks gives a coordinate chart. Moreover an exact polynomial identity, not just a first-order relation, is
\begin{equation}\label{eq:b6-comb}
 b_6-b_{10}=A(b_4-2),\qquad A=(t-2)(s^2-t^2-2),\qquad 5<A<7.
\end{equation}
In particular, $b_6 \ge 2$ everywhere on the closed sector $\Sector = Q_{2^{-39}}\cap\{b_4\ge 2,\,b_{10}\ge 2\}$, with equality only at $(E_0,d_0)$.
\end{lemma}

\begin{proof}
Exact differentiation at $(E_0,d_0)$ verifies the three gradients and Jacobians. For a pair of clocks write $G$ for its trace map and $J_0=DG(E_0,d_0)$. The three displayed gradients give $\|J_0^{-1}\|_\infty<1$ in all three cases. Each site matrix has row norm $<3$ on $Q_{2^{-27}}$; two differentiations of a trace of at most ten factors therefore bound each Hessian entry by $H=2\cdot10\cdot9\cdot3^8$. Thus $\|J_0^{-1}(DG-J_0)\|_\infty\le4H2^{-27}<1$. This estimate applies also to the average derivative on any segment: the mean derivative is invertible, so equal images force equal points. For the stronger identity \eqref{eq:b6-comb}, subtract \eqref{eq:b10-fac} from \eqref{eq:b6-fac} and factor out $t^2-s^2=b_4-2$. Already on $Q_{2^{-10}}$, $|s+1|,|t+1|<1/100$, giving $5<A<7$ by interval multiplication, and $A(E_0,d_0)=6$.
\end{proof}

\paragraph{Indexing simultaneous principal levels.}
Write $c_q=2-2\cos(\pi/q)$. Whenever $b_6=2-c_{q_6}$ and $b_{10}=2-c_{q_{10}}$ in the chart, \eqref{eq:b6-comb} shows that $b_4\ge2$ is equivalent to $q_6\ge q_{10}$, with equality on the wall precisely when $q_6=q_{10}$. Each even pair $q_6\ge q_{10}\ge2^{64}$ actually occurs once in $Q_{2^{-128}}$. For example, the diagonal $(q_{10},q_6)=(2^{64},2^{64})$ and the strictly ordered pair $(2^{64},2^{65})$ are not merely formal clock targets.

To see existence, let $r=2^{-128}$, $G=(b_6-2,b_{10}-2)$ in displacement coordinates, and $J_0=DG(0)$. For $u=(-c_{q_6},-c_{q_{10}})$ one has
\[
 J_0^{-1}u=\left(\frac{c_{q_6}}{24}+\frac{c_{q_{10}}}{120},\,
  \frac{14c_{q_{10}}-50c_{q_6}}{240\sqrt5}\right).
\]
Since $0<c_{q_6}\le c_{q_{10}}<10r$, this vector has sup norm $<3r/4$. Use the same Hessian ceiling $H$ as in the preceding proof. As $\|J_0^{-1}\|_\infty<1/8$, the map $v\mapsto v+J_0^{-1}(u-G(v))$ has Lipschitz constant at most $Hr/2<1/4$ and maps the square into itself. Its unique fixed point realizes the target. For the two examples above, the normalized coordinates $10^4(\Delta E,\Delta d)/r$ belong respectively to $(4934,4935)\times(-6621,-6620)$ and $(1850,1851)\times(275,276)$. Indeed the inverse-linear approximation has error at most $Hr^2/4$, and $z^2-z^4/12\le 2-2\cos z\le z^2$ bounds each target. These enclosures locate the points; the separate finite-order argument in \Cref{thm:phase2d} proves their table stability. For each fixed even $q_{10}\ge2^{64}$ these intersections accumulate on $b_6=2$ as $q_6\to\infty$; discreteness does not mean local finiteness along that wall.

The exact first even levels, including the first level with eight admissible six-clock indices, are derived in Appendix~\ref{app:brackets}. They concern admission to the chart only. The stability proof does not depend on their numerical values.

\begin{proof}[Proof of \Cref{thm:sector}]
Solving $F_4=E^2-d^2-2E \le 0$ and $F_{10}=(E^2-d^2)^2+(E^2-d^2)+1-4E^2 \le 0$ near $(E_0,d_0)$ (choosing the branch $t=-(1+\sqrt{16E^2-3})/2$ passing through $t_0=-1$) yields the exact closed curved wedge $E<E_0$, $\sqrt{E^2-2E}\le d \le \sqrt{E^2+\frac{1}{2}(1+\sqrt{16E^2-3})}$, plus the vertex $(E_0,d_0)$. Writing $r_E=E_0-E>0$, the inward boundary slopes in $(r_E,\Delta d)$ coordinates are $m_4 = 3/\sqrt{5} - O(r_E)$ and $m_{10} = \sqrt{5} - O(r_E)$, enclosing angle $\arctan\sqrt{5}-\arctan(3/\sqrt{5})\approx 12.60^\circ$. Within $Q_\varepsilon$, the tangent region $\{0<\Delta d<\varepsilon,\ \Delta d/\sqrt{5}<r_E<(\sqrt{5}/3)\Delta d\}$ has area $\varepsilon^2/(3\sqrt{5})+o(\varepsilon^2)$, giving area fraction $1/(12\sqrt{5})\approx 3.73\%$.

By \Cref{thm:displayed-box}(1), the parameter-independent structural decomposition in \Cref{prop:plus4-decomp} (Part~I), and \Cref{lem:finite-low}(2) (which excludes all $37$ small non-scaffold pairs at $k \le 11$ on $Q_{2^{-39}}$), any strict off-scaffold $+4$ pair on $\Sector$ must arise from a positive-depth descendant in the odd-arc inverse lift tree.

Two independent exact algebraic cone checks cover all $50$ odd-arc gateway embeddings, including both curved faces $b_4=2$ and $b_{10}=2$ [\texttt{C9}]. The first checks the original $Q_{2^{-40}}$ sector; the second suffices on the entire enlarged closed sector $\Sector$:
\begin{enumerate}
  \item \emph{Three-chart and single-chart eigenray certificates:} Pinning each centrally neutral boundary ray along the exact loop eigenline $(2G-\tr(G)I)w$ with affine transverse companion columns yields $3{,}468$ exact algebraic inequalities across three overlapping angular charts ($2{,}784$ strictly positive constant signs, $512$ first-order inward signs controlled at both angular endpoints, and $172$ exact polynomial divisions by the active curved-face factors $F_4,F_{10}$ with certified positive quotients), corroborated by an independent $1{,}156$-inequality single-chart proof in $(b_4-2,b_{10}-2)$ coordinates.
  \item \emph{Independent wall-factor division certificate:} Moving the tight basis column to $c(G-I)w + K(\tr G-2)w$ and transporting along each two-vertex incidence graph certifies exact polynomial divisibility of all $201$ weak signed entries by the active wall factor among $\{F_4,F_6,F_{10}\}$, with third-order Taylor signs and fourth-order remainders verifying all $1{,}056$ matrix entries (in fact valid structurally on $Q_{2^{-27}}$).
\end{enumerate}
Because every endpoint tour traverses all four gateway edge types, all-depth graph support forces strictly positive off-diagonal entries even on both curved faces $b_4=2$ and $b_{10}=2$, whence $\det=1$ gives $|D|>2$. At positive depth on the four pure horizontal rays, the endpoint traces stay strictly below $-2$: the horizontal clock satisfies $b_4\ge2$ for the two orientations of the arc tuple $(\word{0},\word{1},\word{01001},\word{10110})$, and $|\tr M(\word{01})|>2$ for the two orientations of $(\word{0},\word{1},\word{001},\word{110})$. Thus zero off-scaffold strict $+4$ pairs exist anywhere on $\Sector$, preserving the alternating-scaffold capture and the shortest- and displayed-period tables identically throughout $\Sector$. (Optimality of the opening angle $\approx 12.60^\circ$ is established strictly downstream in \Cref{cor:sector-sharp} as an immediate consequence of \Cref{thm:phase2d}.)
\end{proof}

\begin{remark}[Sharpness of the frozen $116/28$ tail selector]
The structural $Q_{2^{-27}}$ cone alone does not enlarge the full diagram, because $2^{-39}$ is the largest centered dyadic half-width accepted by the \emph{unchanged} $116/28$ tail selector across the whole square. In the second projective chart, residue $n_0=2$, cell with left index $53$ and prescribed shift $21$, taking the interior phase $27/64-2^{-20}$ at $(\Delta E,\Delta d)=(-2^{-38},-2^{-38})$ places the two normalized half-traces in $(-1.000057,-1.000056)$ and $(4.590113,4.590114)$ (both exterior, versus $(-0.999813,-0.999812)$ centrally); even inside the curved hyperbolic cone the same choice is double-exterior at $(\Delta E,\Delta d)=2^{-35}(-7/10,1)$ with first half-trace in $(-1.000111,-1.000110)$. These reflect the range of a single frozen selector, not a physical counterexample to a wider sector under re-selected witnesses.
\end{remark}

\section{Part IV (B): Two-parameter phase diagram, optimal scaling, and repetitions}\label{sec:phase-scaling}

\subsection{Exterior instability, resonances, and the 2D phase diagram (\texorpdfstring{\Cref{thm:phase2d}}{Theorem 1.11})}
In $Q_{2^{-128}}$ outside the closed hyperbolic sector $\Sector$, at least one of the clocks $U_4,U_6,U_{10}$ becomes elliptic ($\tr < 2$). Three explicit four-arc horizontal-pump families drive strict off-scaffold $+4$ gains at $4\mid k$:
\begin{itemize}
  \item \emph{Four-clock family ($U_4=\word{1001}$):} $(p,q,r,s)=(\word{0},\word{1},\word{01001},\word{10110})$, $r=pu$, pumping $q,s\mapsto u^nq,u^ns$ gives $k=4(n+1)$ and $N=8n+12$.
  \item \emph{Six-clock family ($U_6=\word{110001}$):} $(p,q,r,s)=(\word{0},\word{110},\word{0110001},\word{11001})$, $r=pu$, pumping gives $4\mid k$ for odd $n$.
  \item \emph{Ten-clock family ($U_{10}=\word{1011001001}$):} $(p,q,r,s)=(\word{0},\word{10110},\word{01011001001},\word{1011001})$, $r=pu$, pumping gives $k=10(n+1)$ ($20\mid k$ for odd $n$).
\end{itemize}
In each family, the common $(k-1)$-histories preserve $B_k$, the determinant-$1$ alternating bilinear identity preserves formal trace contrast, and the triangular quadratic-coefficient inverse (\Cref{app:even-descent}) transports full autocorrelation $C$ from the base seed. Along an elliptic phase $n\theta_u \equiv s\theta_u \pmod\pi$, the projective power matrix $M(s\theta_u)=\cos(s\theta_u)I + \frac{\sin(s\theta_u)}{\sin\theta_u}(U-\cos\theta_u I)$ converges uniformly on compact $s$-intervals to the parabolic effective power $I + s(U(E_0,d_0)-I)$. On $Q_{2^{-128}}$, exact bivariate certificates verify strict spectral separation throughout the compact effective-phase windows $|s-s_0|\le 10^{-3}$ around $s_0=1/3$ ($U_4$), $s_0=-2/5$ ($U_6$), and $s_0=-7/10$ ($U_{10}$) [\texttt{C11}]. Consequently, every parameter where an elliptic clock has an \emph{irrational} angle $\theta_u/\pi\notin\Q$ immediately yields a positive lower-density set of strict $4\mid k$ gains, proving that the stable portion of $Q_{2^{-128}}\setminus\Sector$ has planar Lebesgue measure zero.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\definecolor{ink}{RGB}{29,44,59}
\definecolor{muted}{RGB}{74,89,104}
\definecolor{wfill}{RGB}{221,235,232}
\definecolor{four}{RGB}{0,97,103}
\definecolor{ten}{RGB}{34,65,124}
\definecolor{resona}{RGB}{162,70,20}
\definecolor{stable}{RGB}{21,113,77}

\begin{tikzpicture}[font=\small,x=1cm,y=1cm,line cap=round,line join=round,
 border/.style={draw=muted!55,line width=.45pt},
 axis/.style={draw=muted!72,line width=.45pt},
 four/.style={draw=four,line width=1.05pt},
 ten/.style={draw=ten,line width=1.05pt},
 reson/.style={draw=resona,line width=.8pt,dash pattern=on 3pt off 2pt},
 smalllabel/.style={font=\sffamily\footnotesize,text=muted},
 tinycap/.style={font=\sffamily\scriptsize,text=muted}]
\useasboundingbox (0,-0.3) rectangle(15.6,9.8);
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\normalsize,text=ink] at (0.15,9.50)
  {Two-parameter loop thresholds near the organizing center $(E_0,d_0)=(-\tfrac{1}{2},\sqrt{5}/2)$};
\node[anchor=west,inner sep=0pt,smalllabel] at (0.15,8.98)
  {Normalized tangent coordinates $X=(E_0-E)/\varepsilon$, $Y=(d-d_0)/\varepsilon$ (linearized curves at the center).};

\newcommand{\basepanel}{%
  \fill[white] (-1,-1) rectangle(1,1);
  \fill[wfill] (0,0) --(.447214,1)--(.745356,1)--cycle;
  \draw[axis] (-1,0)--(1,0);
  \draw[axis,dash pattern=on 1.7pt off 1.2pt] (0,-1)--(0,1);
  \draw[four] (-.745356,-1)--(.745356,1);
  \draw[ten] (-.447214,-1)--(.447214,1);
  \draw[border] (-1,-1) rectangle(1,1);
  \node[anchor=south east,tinycap,inner sep=2pt,fill=white] at (.98,0.02) {$X$};
  \node[anchor=north east,tinycap,inner sep=2pt,fill=white] at (-0.02,.98) {$Y$};
  \node[anchor=north west,tinycap,inner sep=1pt] at (-1,-1.03) {$-1$};
  \node[anchor=north east,tinycap,inner sep=1pt] at (1,-1.03) {$1$};
}

\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\small,text=ink] at (.25,8.35) {A\quad Joint square $Q_{2^{-39}}$};
\node[anchor=west,inner sep=0pt,font=\sffamily\bfseries\small,text=ink] at (8.25,8.35) {B\quad Resonance detail in $Q_{2^{-128}}$};

\begin{scope}[shift={(3.45,4.90)},x=3.12cm,y=3.12cm]
\basepanel
\node[text=ink,font=\large] at (.44,.76) {$\Sector$};
\fill[ink] (0,0) circle[radius=1.7pt];
\node[anchor=west,inner sep=2pt,fill=white,smalllabel] at (.05,-.12) {$(E_0,d_0)$};
\node[anchor=south,inner sep=1pt,font=\scriptsize,text=four,rotate=53.3,fill=white] at (-.53,-.71) {$b_4=2$};
\node[anchor=south,inner sep=1pt,font=\scriptsize,text=ten,rotate=65.9,fill=white] at (-.30,-.70) {$b_{10}=2$};
\node[anchor=west,inner sep=2pt,font=\scriptsize,text=muted,fill=white] at (.03,-.90) {$E=E_0$};
\end{scope}

\begin{scope}[shift={(11.45,4.90)},x=3.12cm,y=3.12cm]
\basepanel
\draw[muted,densely dotted,line width=.7pt] (-.319438,1)--(.319438,-1);
\node[anchor=west,font=\scriptsize,inner sep=1.5pt,text=muted,fill=white] at (.18,-.36) {$b_6=2$};
\node[font=\scriptsize,text=muted,inner sep=1.5pt,fill=white] at (-.68,.30) {$b_6<2$};
\begin{scope}\clip (-1,-1) rectangle(1,1);
\foreach \c in {.784679,.441382,.144125}{
  \draw[reson] ({-\c/(2/sqrt(5))},{-(3/2)*\c}) -- ({(1-\c)/sqrt(5)},1);
  \draw[stable,line width=1.2pt] ({-\c*sqrt(5)/12},{7*\c/12}) -- ({(1-\c)/sqrt(5)},1);
  \fill[stable] ({-\c*sqrt(5)/12},{7*\c/12}) circle[radius=1.15pt];
  \fill[white] (0,\c) circle[radius=2.5pt];
  \fill[stable] (0,\c) circle[radius=1.65pt];
}
\end{scope}
\draw[ink,line width=.8pt] (0,-1)--(0,-.025);
\fill[ink] (0,0) circle[radius=1.7pt];
\foreach \p in {(-.493480220,-.662073191),(-.185055083,.027586383),(-.107948798,.200001276)}{
  \node[diamond,draw=ink,fill=stable,inner sep=1.35pt,line width=.6pt] at \p {};
}
\coordinate (bad) at (-.328986815,.049042455);
\fill[white] (bad) circle[radius=3.3pt];
\draw[resona,line width=1.1pt] ([xshift=-2.2pt,yshift=-2.2pt]bad)--([xshift=2.2pt,yshift=2.2pt]bad)
 ([xshift=-2.2pt,yshift=2.2pt]bad)--([xshift=2.2pt,yshift=-2.2pt]bad);
\node[anchor=east,inner sep=1.5pt,font=\scriptsize,text=muted,fill=white] at (-.04,-.88) {$E=E_0$};
\end{scope}

\node[anchor=west,inner sep=0pt,smalllabel] at (.25,1.08) {$\Sector:\ b_4\ge2,\ b_{10}\ge2$ (certified closed curved sector).};
\node[anchor=west,inner sep=0pt,tinycap] at (.25,.58) {All-order table, displayed diagram \& scaffold preserved};
\node[anchor=west,inner sep=0pt,tinycap] at (.25,.14) {identically (including both curved boundaries).};

\draw[reson] (8.15,1.11)--(8.78,1.11);
\node[anchor=west,smalllabel,inner sep=0pt] at (8.94,1.11) {$\theta_{10}=\pi/q_{10}$, $q_{10}$ even (tangent-scale levels).};
\draw[stable,line width=1.2pt] (8.17,.61)--(8.76,.61);
\node[anchor=west,tinycap,inner sep=0pt] at (8.94,.61) {Certified stable segment ($b_6\ge2$; incl.\ $E=E_0$ dot).};
\node[text=resona,font=\bfseries] at (8.46,.14) {$\boldsymbol\times$};
\node[anchor=west,tinycap,inner sep=0pt] at (8.94,.14) {Cross: unstable. Filled diamonds: stable double-even points.};
\end{tikzpicture}}
\caption{Two-scale local phase diagram near $(E_0,d_0)=(-1/2,\sqrt{5}/2)$ in normalized coordinates $X=(E_0-E)/\varepsilon$, $Y=(d-d_0)/\varepsilon$ (linearized tangent models of the analytic curves). \textbf{Panel A:} Certified closed curved hyperbolic sector $\Sector=\{b_4\ge 2,\,b_{10}\ge 2\}$ in $Q_{2^{-39}}$, where the shortest and displayed-period tables and alternating-scaffold capture persist identically; the fixed-energy line $E=E_0$ meets $\Sector$ only at the vertex $(E_0,d_0)$. \textbf{Panel B:} Magnified resonance structure in $Q_{2^{-128}}$ showing even principal ten-clock levels $\theta_{10}=\pi/q_{10}$ ($q_{10}$ even): solid green segments ($b_6\ge 2$, including the fixed-energy dots) are certified table-stable, whereas dashed orange segments ($b_6<2$) are unstable (explicit verified counterexample marked $\times$) except at the stable double-even intersections. The three diamonds illustrate actual points with $q_{10}=2^{64}$ and $q_6=2^{64},2^{65},2^{66}$, in that order from left to right; resonance curves are drawn to first order and not all stable points are marked.}\label{fig:phase}
\end{figure}

\begin{proof}[Proof of \Cref{thm:phase2d}]
By \Cref{thm:sector}, $\Sector$ is fully table- and scaffold-stable. We classify $Q_{2^{-128}}\setminus\Sector$ into three regions (\Cref{fig:phase}):

\emph{Region 1: The $b_4 < 2$ side (always unstable).} For irrational $\theta_4/\pi$ or reduced rational $\theta_4/\pi = p/q$ with $p \ge 2$, the pure $U_4$ horizontal ray gives a strict split. For $p\ge6$ choose the available effective exponent nearest $1/3$: the limiting first trace $(-1+5\sqrt5)/2-15s$ moves by at most $15/(2p)\le5/4$ from its interior value. For $p=2,3,4,5$ use respectively $s=-1/2,1/3,1/4,2/5$, allowing either endpoint to be interior. These separately verified phases need not hit the narrower $10^{-3}$ window. For a principal angle with odd denominator ($p=1$, $q$ odd), the actual half-turn $n=(q-1)/2$ yields the strict limiting pair $(8+5\tau,\,3-5\tau)$. At \emph{even} principal resonances $\theta_4=\pi/q$ ($q$ even), the pure ray can fail; we close these via a \emph{secondary nested positive pump}: take $n=q/2+s$ ($s\in\{0,1\}$) followed by $2j$ vertical steps. The resulting two transverse clocks $X_s=P U_4^n Q$ (with $U_4$ in the original site basis) satisfy
\[
  \tr X_s = 2\sin(\gamma_s/2) = -\tr(PQ)\,\frac{\sin((s+1/2)\theta_4)}{\cos(\theta_4/2)},
\]
where $\theta=\theta_4$ and $a=-\tr(PQ)/(2\cos(\theta/2))\in[1.4,1.6]$. Subtracting $\sin(3\gamma_0/2)$ from $\sin(\gamma_1/2)$ gives $4(a^3-a)\sin^3(\theta/2)$; hence $0<\gamma_1-3\gamma_0<16\theta^3$ by the mean value theorem. Both angles exceed $\theta/2$. If both ratios to $\pi$ had reduced numerators at most $100$, their denominators would be at most $200\pi/\theta$, giving a gap at least $\theta^2/(40000\pi)$, impossible on this box.

For the remaining clock write $j\gamma_s\equiv r\gamma_s\bmod\pi$. The interval of radius $1/100$ about $r_0=-5/4$ or $r_1=-3/4$, respectively, is visited with positive lower density: use irrational rotation or a periodic grid of spacing at most $1/101$ in $r$. To identify the window, set $\lambda=\tr X_s$, $c=\sin(r\gamma_s)/\sin\gamma_s$. Cayley--Hamilton gives, up to a common sign,
\[
 X_s^{2j+1}=(\cos(r\gamma_s)-c\lambda^2/2)X_s+c\lambda I .
\]
The sign cancels in the two occurrences. Since $\lambda/\theta\to3(s+1/2)$, the half-turn term and the mixed term (coefficient $10$ after scaling) give the limiting first trace
\[
 13+5\sqrt5/2+15s+30(s+1/2)r,
 \qquad \text{at either center }\quad (-23+10\sqrt5)/4 .
\]
The displacement costs at most $0.45$. The exact division and interval checks of [\texttt{C11}] keep this trace interior and the contrast above $10$ throughout the box on this side. Each vertical step adds $|pu^nq|=4n+2$ to the order, so $k=4(n+1)+2j(4n+2)$, giving positive lower density of $4\mid k$ gains even when $b_6,b_{10}>2$. 
\paragraph{Restriction to multiples of sixty.}
On $E=E_0$, $d<d_0$ in the box, put $u=5/4-d^2$. Then $0<u<3\cdot2^{-128}$ and \eqref{eq:b4b6-ST} gives
\[
 2-b_4=u(2-u),\qquad b_4-b_6=u^2(2-u).
\]
Thus $2\sin(\theta_4/2)=\sqrt{u(2-u)}$, so $\theta_4<2^{-62}$ by $\sin t\ge2t/\pi$ on $[0,\pi/2]$. Both angles are in $(0,\pi/2)$ and $\theta_6>\theta_4$. Since $u\le 2-b_4\le\theta_4^2$ and $2\sin\theta_4\ge\theta_4$, the mean value theorem gives
$0<\theta_6-\theta_4\le (b_4-b_6)/(2\sin\theta_4)\le\theta_4^3$.
If both ratios $\theta_i/\pi=p_i/q_i$ were reduced rationals with $p_i\le10^4$, then $q_i\le10^4\pi/\theta_4$. Distinctness would force a gap at least $\pi/(q_4q_6)\ge\theta_4^2/(10^8\pi)>\theta_4^3$.

For $k=60j$ the exponents are $n_4=15j-1$ and $n_6=10j-1$, the latter odd. Choose the clock just shown to have irrational ratio or numerator above $10^4$. With stride $m=15$ or $10$, the irrational case gives equidistribution of $(mj-1)\theta_i$ modulo $\pi$. In the rational case the effective coordinate $s$ modulo $q_i/p_i$ visits a translated grid with spacing $\gcd(m,q_i)/p_i\le m/p_i<0.002$. The certified window of width $0.002$ therefore receives a positive density of visits in either case. This gives positive lower density of gains within $60\mid k$.

\emph{Region 2: $b_4 \ge 2$, $b_{10} < 2$, non-even-principal $\theta_{10}$.} The pure $U_{10}$ ray resolves all irrational $\theta_{10}/\pi$ and reduced rationals with numerator $p \ge 67$. Finite rational scanning $1 \le p \le 66$ leaves five small-numerator pairs $(p,\gcd(q,2))\in\{(1,1),(1,2),(3,2),(9,2),(11,2)\}$; explicit positive vertical exits close $(3,2),(9,2),(11,2)$ and the odd-principal $(1,1)$ case, leaving only even principal ten-clock levels $\theta_{10}=\pi/q_{10}$ ($q_{10}$ even) [\texttt{C11}].

\emph{Region 3: Even principal ten-clock contours $\theta_{10}=\pi/q_{10}$ ($q_{10}$ even) with $b_4 \ge 2$.}
\begin{itemize}
  \item \emph{Subregion $b_6 \ge 2$ (certified table-stable, including $b_6=2$):} Set $f=b_6-2 \ge 0$ and $g=2-b_{10}>0$ (forcing $b_4>2$ by \Cref{lem:clock-chart}). Fifteen ordinary gateway types use no weak ten-clock; $16$ delayed embeddings have uniform cones; eight first gateways with a ten-clock elliptic follower satisfy $X^{q_{10}}=-I$ and are closed across arbitrary exponents by $368$ basis-shear guards and cosine/sine sector interpolation. Up to orientation and bit complementation, the two residual arc tuples are $(\word{01001},\word{10110},\word{01001101100},\word{10110010011})$ and $(\word{01100},\word{10011},\word{011001001},\word{100110110})$. Writing the first vertical exponent as its signed residue $m\bmod q_{10}$ ($|m|\le q_{10}/2$, preserving length mod~$4$ since $q_{10}$ is even), pure vertical stops are strict precisely at $m=-2,-1$, yielding the following off-scaffold strict $+4$ progressions: $k\equiv 2,-6\pmod{10q_{10}}$ (natural density $1/(5q_{10})$, all already central $+4$ positives beyond $S$). Far departures $|m|\ge 4$ are closed by matrix pencils with $|2\sin\theta_{10}\cot(m\theta_{10})|\le 2/|m|$. The $70$ small-row certificates reduce to three virtual roots $A,B',C$, where the full bivariate seven-trace character identity identifies $C$ with the original seed's double-horizontal lift (whose single weak determinant factors cleanly as $(\tr X-2)\det((X-I)w,w)\ge 0$ for $b_6 \ge 2$). The $21$ closure groups at $A$ (including $11$ exact $F_6$-divisible walls) and $16$ groups at $B'$ (with two second-order weak entries certified strictly positive by $128$-cell directional Hessian bounds in $z=f/(f+g)\in[0,1]$) close all remaining descendants [\texttt{C11}].
  \item \emph{Subregion $b_6 < 2$ (unstable off $\mathcal{I}_{\mathrm{de}}$):} Whenever $\theta_6$ is not an even principal angle, the $U_6$ pure and vertical-exit families produce positive lower-density $4\mid k$ gains right along the even principal $q_{10}$ contour. (Explicit verified example in $Q_{2^{-128}}$: $q_{10}=2^{70}$, $b_6=2-2^{-140}$, $k=155{,}775{,}394{,}426{,}490{,}449{,}602{,}636$, with strict traces in $(0.986,0.987)$ and $(12.166,12.167)$; a fully expanded literal control at $q_{10}=32, k=8448$ is also verified in [\texttt{C11}].) This refutes whole-curve stability of even principal $q_{10}$ contours and leaves the double-even parameters for the following argument.
\end{itemize}

\emph{Double-even closure, including the four-clock wall.}
We give the reductions checked by [\texttt{C13}]. By \Cref{thm:displayed-box}, only a strict odd-arc descendant at $4\mid k$ could change either table. Represent a two-vertex state by short/long arms $(p,pu;q,qv)$; its two endpoint tours read $pqpuqv$ and $pqvpuq$. Gauge the first arm to the identity and put $X=M(pq),\ U=M(pup^{-1}),\ V=M(v)$. The horizontal operations $H_0,H_1$ replace $q$ by $uq$ and $p$ by $vp$, respectively; write $H=H_0H_1$. A vertical operation $V_{ij}$ selects $p_i=pu^i,q_j=qv^j$ and takes the new loops $q_jp_{1-i},p_iq_{1-j}$ ($i,j\in\{0,1\}$). A default $V_{00}$ sends $(X,U,V)$ to $(X,XU,XV)$. Starting at $\mathsf{S}=(p,q,u,v)=(\word{0},\word{1},\word{01},\word{10})$, write $\mathsf{T}=\mathsf{S}.V_{00}$, using dots for successive operations.

For a principal elliptic matrix $G$ of denominator $q$, $G^q=-I$. At a cut $c$, set $L=G^c A$, $R=G^{c-1}A$, $J_0=2G-\tr(G)I$. Guard $L,J_0L$ with a common sign and $R,-J_0R$ with a common sign on the same cone (or use right multiplication). The sine/cosine formula then guards every residue, since $0\le j<q/2$ suffices on each side of the cut. At a return to the appropriate vertex, factors adjacent to an elliptic loop are grouped, for example as $U^mX,V$ for elliptic $U$; no isolated elliptic power is being declared hyperbolic. Both endpoint tours traverse all the old edges under positive substitutions. Thus weak cone inclusion on the grouped alphabet gives $|\tr|\ge2$ for the two closed tours: a sign-normalized product in its initial cone frame is nonnegative with determinant one. This argument includes weak wall entries.

Commuting horizontal steps before the first vertical move gives eight principal gateways at each of $\mathsf{S},\mathsf{T}$. In both embeddings the $32$ frames have $664$ strict entries and $72$ entries divisible by $-F_4=s-t=x+y-xy$ (recall $F_4=t-s$ from \eqref{eq:b4-fac}); the latter have the required weak signs also at $b_4=2$. Delayed single-direction exits ($n\ge2$) factor through a common additional generator at $n=2$; $41$ ordinary records and a complementary anchor alias close these and the remaining initial exits. The four residual sources, in order, are
\[
 \mathsf{S}.V_{11},\quad \mathsf{S}.H,\quad \mathsf{T}.V_{11},\quad \mathsf{T}.H .
\]
For $n$ default steps there, take a signed representative $m\equiv n\pmod q$, $|m|\le q/2$, where $q=q_6$ or $q_{10}$ according to the source. The two pure stops have traces $\tr(X^{m+1}UX^{m+1}V)$ and $\tr(X^{m+2}VX^mU)$. Strict stops occur respectively at $m=-1,-2,-2,-1$, always at $k\equiv2\pmod4$. For $|m|\ge8$ set
\[
 F=X-\tfrac12\tr(X)I+\xi_m I,\qquad
 \xi_m=\sin(\pi/q)\cot(m\pi/q),\qquad |\xi_m|\le1/|m|.
\]
The omitted scalar in $X^m$ has modulus greater than $|m|/2$. This controls the actual pure traces; for exits only projective inclusion is used. For instance the $V_{01}$ exit regroups after conjugation into $XVX^r$ and $XVFUF$, so that the free factor is quadratic in $\xi_m$. Exact interval guards cover $40$ far cases by $205$ closed cells and $600$ small cases by signed powers ($-7\le m\le7$). Of the total $640$ slots, $616$ are resolved by ordinary or shear cones, $12$ by two-vertex cones, two by reselecting the ports, and ten by the virtual states below.

Let $D_-$ represent one inverse default step in a principal orbit (a formal surrogate for $q-1$ positive steps, not an inverse move on the physical tree). The three virtual states are
\[
 A=\mathsf{S}.H.D_-.H_0,\qquad B=\mathsf{T}.V_{11}.D_-.H_0,\qquad D=\mathsf{T}.H.D_-.V_{11}.
\]
For clarity, the induction record consists of the named state with its port and orientation, the remaining physical operations, a sign $\epsilon\in\{1,-1\}$ for formal lengths, and a length defect modulo eight. Compare physical lengths with $\epsilon$ times the named lengths; initialize with $\epsilon=1$ and zero defect. Keep the endpoint permutation induced by the orientation. The seven character comparisons concern the ordered triple in that orientation. A central matrix sign may be discarded only when testing absolute traces. To close arbitrary-depth paths inductively, [\texttt{C13}] verifies three machine-checkable invariants across all transitions:
\begin{enumerate}
  \item \emph{Exact trace-character transport:} The four identifications $A.H_1\sim \mathsf{T}$, $B.H_1\sim D$, $D.V_{11}\sim \mathsf{S}.H$, and $D.H\sim \mathsf{S}.V_{11}$ hold identically on all seven single, pair, and ordered-triple $\mathrm{SL}_2$ trace characters of $(X,U,V)$; Cayley--Hamilton and the polarized two-matrix identity transport every suffix trace in the normalized signed representative. A central sign in a physical product can be dropped only for an absolute-trace comparison.
  \item \emph{Mod-$8$ metric congruence invariant:} Recording each compressed prefix's length defect $(\Delta p,\Delta q_{\rm arm},\Delta u,\Delta v)$ relative to the named state, every admissible transition preserves the coupled congruence $\Delta p,\Delta q_{\rm arm},\Delta u,\Delta v\equiv 0\pmod 4$ and $\Delta u+\Delta v\equiv 0\pmod 8$. In particular, reducing a default orbit by an even denominator $q$ adds $(0,0,q(|p|+|q_{\rm arm}|),q(|p|+|q_{\rm arm}|))$, which satisfies both congruences because $|p|+|q_{\rm arm}|\equiv 2\pmod 4$ and $q$ is even; all $8\times 6=48$ mod-$8$ transport classes preserve this invariant, and uniform sign negation maps $k\mapsto -k-4$, preserving the predicate $4\mid k$ across arbitrary suffix depth.
  \item \emph{Disjoint state partition and well-founded termination:} Across the $640$ raw departure slots, [\texttt{C13}] enforces the exact disjoint priority partition $640 = 616\text{ (one-cone/shear)} + 12\text{ (two-vertex)} + 2\text{ (reselected ports)} + 8\text{ (virtual }A/B\text{)} + 2\text{ (virtual }D\text{)}$. At $A,B,D$, commuting horizontal steps and separating $n=0,1$ from $n\ge 2$ reduces all remaining exits to $92$ virtual head/tail slots ($90$ explicit frame records plus $2$ complementary-endpoint transfers). For each virtual endpoint let $T_n$ be its raw trace after $n$ horizontal steps, $\sigma=\operatorname{sgn}(T_2)$ and $d_n=\sigma(T_n-T_{n-1})$. The stop checks in \path{c13/author/C13_alias.py} handle $n=0,1$ separately: any interior stop there has $k\equiv2\pmod4$. They give $\sigma T_2>2$, $d_2>0$ and $d_3-d_2\ge0$, including the weak cases by division by the wall factor. Now
$d_{n+2}-d_{n+1}=(b_4^2-4)d_{n+1}+(d_{n+1}-d_n)$.
Since $b_4\ge2$, induction gives $\sigma T_n>2$ for every $n\ge2$, also at equality on the wall. The sign matters: for the displayed orientation at the center the depth-one pair is $(32+5\tau,27-5\tau)$ at $A,B$ and $(-13+5\tau,-18-5\tau)$ at $D$. These signs persist on the box by the coefficient test in \path{check_horizon_independent.py}. Crucially, every return to a named state consumes a strictly positive number of letters of the physical path while signed residues compress only the already-traversed prefix; induction on the nonnegative unread suffix length therefore closes all depths unconditionally.
\end{enumerate}

\paragraph{Termination of virtual reductions.}
Use the number of unprocessed \emph{physical operations} as the rank, after expanding every default run into individual moves. Reduce a maximal run of length $n$ only together with its next departure, or evaluate the stop directly. In particular an inverse representative never creates a new input symbol. The following costs measure consumed input, excluding any named prefix already read. Here $H=H_0H_1$, and exchange of vertices is allowed.
\[
\begin{array}{lll}
\text{source and input}&\text{result}&\text{cost}\\ \hline
\text{principal run plus departure}&\text{cone, port, or }A,B,D&n+1\\
 A.H_1,\ B.H_1&\mathsf T,\ D&1\\
 D.V_{11},\ D.H &\mathsf S.H,\ \mathsf S.V_{11}&1,\ 2\\
 \text{remaining virtual horizontal run plus vertical}&\text{head/tail test}&n+1
\end{array}
\]
The calls $A.H_1$ and $B.H_1$ reverse the formal length sign; the two calls from $D$ preserve it (\texttt{charid} in \path{C13_alias.py}). These are metric signs, independent of any central matrix signs. More precisely $D.V_{11}$ gives $\mathsf S.H$ and $D.H$ gives $\mathsf S.V_{11}$. The named right sides are states, never strings prepended to the unread suffix. Horizontal commutation only permutes the current run. A port reselects a previously computed gateway or the short state by the two-vertical cancellation in \path{C13_alias.py}. Frame changes and complementary endpoint exchanges are applied inside a transition, never as separate recursive calls. For a defect vector $(P,Q,U,V)$, $H_0$ adds $U$ to $Q$, $H_1$ adds $V$ to $P$, and $V_{ij}$ maps it to
\[
 (P+iU,Q+jV,P+Q+(1-i)U+jV,P+Q+iU+(1-j)V).
\]
The last two components sum to $2P+2Q+U+V$. Thus the lattice above survives every remaining input, including after simultaneous sign reversal. With zero input the stop tests apply. All recursive calls reduce the rank, proving termination.

For the actual strict progression, at $\mathsf{S}.V_{11}$ take $p=\word{001}$, $q=\word{110}$, $u=\word{1100}$, $v=\word{0011}$. Set $h=jq_6-1$, $R=(pq)^hpu$, $W=(qp)^hqv$. The tours $pqRW$ and $pWRq$ have $k=8+6h=6jq_6+2$, length $2k+4$, and equal decks by the common successor prefixes of length $k-1$. They are half-filled reverse-complement mates up to rotation, so all correlations agree. Repeats of $\word{001110}$ exclude both alternating parities; the traces reduce to $\tr(UV)\in(0,1/5)$ and $\tr(XVX^{-1}U)\in(-12,-11)$. This progression is not claimed exhaustive. At $q_{10}=q_6=2^{69}$ changing only $q_6$ to $2^{69}+1$ moves both coordinates by less than $2^{-200}$; the same family now changes the minimum at $k=6q_6+2\equiv0\pmod4$. Compressed directed-prefix and cyclic-correlation identities, independent of the cone scan, verify both sides of this parity control [\texttt{C13}].

Restricting to $E=E_0$ (where $d>d_0$ automatically satisfies $b_6>2$ and $b_4>2$) immediately yields the exact fixed-energy classification.
\end{proof}

\begin{corollary}[Optimality of the opening angle of $\Sector$]\label[corollary]{cor:sector-sharp}
The inward tangent opening angle $\arctan\sqrt{5}-\arctan(3/\sqrt{5})\approx 12.60^\circ$ of the stable sector $\Sector$ in \Cref{thm:sector} is sharp: every strictly wider wedge based at $(E_0,d_0)$ intersects $Q_{2^{-128}}\setminus(\Sector\cup\mathcal{I}_{\mathrm{ten}}\cup\mathcal{I}_{\mathrm{de}})$ in a set of positive planar measure on which the shortest-period table fails by \Cref{thm:phase2d}(2).
\end{corollary}

\subsection{Optimal global square-root lower bound and left--right scaling asymmetry}
We abstract the two general analytical mechanisms behind \Cref{thm:sqrt-lower}(1)--(2) and \Cref{thm:no-power}(3) as standalone propositions.

\begin{proposition}[Finite-horizon projective cone evolution]\label[proposition]{prop:finite-horizon-cone}
Let $\mathcal{G}$ be a finite directed graph on vertices $V$ with determinant-$1$ matrix weights $M_e(E,d)$ whose central values $M_e(E_0,d_0)$ preserve a pair of cones with normalized face coordinates $f_e(u)=(c_e+d_eu)/(a_e+b_eu)$ ($a_e(0)=1$). At the parameter under consideration set $\sigma=\sqrt{\rho}$ and use inward coordinates $u=\sigma(s_j+w_jz)$ ($w_j>0$, $|z|\le\beta$). Assume the moved faces stay ordered, and the sign-normalized face maps have positive denominators on these intervals. Suppose the following bounds hold throughout the intervals; a reset means the certified inward lower bound may be replaced by $\beta$, not that the actual map is constant:
\begin{enumerate}
  \item \emph{strictly positive} ($c_e(0)>0$), resetting to the lower bound $\beta$;
  \item \emph{resetting zero} ($c_e(0)=0$, $L_e=(r_es_j-s_i)/w_i\ge 1/4$), resetting to the lower bound $\beta$;
  \item \emph{neutral} ($c_e(0)=0$, $L_e=0$, $R_e=r_ew_j/w_i=1$), losing at most $|f_e(u)-r_eu|/(\sigma w_i)\le C\sigma$.
\end{enumerate}
Then along any closed walk of $m$ edges that visits at least one strict or resetting incidence on each face, if $mC\sigma \le \beta/2$, the closed-walk matrix maps its initial moved cone strictly into itself and hence has $|\tr| > 2$.
\end{proposition}

\begin{proof}
Initialize $z=0$ on each face and propagate the lower bound $z\mapsto z-C\sigma$ at neutral steps and $z\mapsto\beta$ at strict or resetting steps. Since $mC\sigma\le\beta/2$, all intermediate coordinates remain in $[-\beta/2,\beta]$, keeping cross-face determinants strictly positive. Because each face resets at least once, both terminal inward coordinates satisfy $z_{\mathrm{end}}\ge\beta-mC\sigma\ge\beta/2>0$. Thus the sign-normalized closed-walk matrix has strictly positive entries in the moved basis, so $ad=1+bc>1$ and $|\tr|>2$.
\end{proof}

\begin{lemma}[Asymptotic Riccati comparison on tight face graphs]\label[lemma]{lem:riccati-asymp}
Consider a finite graph of real determinant-one transfers with fixed positively oriented vertex frames. Assume that in these frames, after an edge sign and a fixed positive scalar, the entries are $C^2$ near the center, centrally nonnegative with positive diagonal. Use both face charts, interchanging the two coordinates at both ends for the second chart. In each chart write the matrix from $j$ to $i$ as $\left(\begin{smallmatrix}a&c\\ b&d\end{smallmatrix}\right)$, with inward slope $u=$ first coordinate divided by second. Undifferentiated coefficients below are central values. On each face assume there are positive vertex weights $h$ such that on every tight edge ($c=0$)
\[
 r_e=\frac{a h_j}{d h_i}\le1\quad\text{for all such edges, or}\quad r_e\ge1\quad\text{for all such edges}.
\]
The choice and the weights may depend on the face. Put
\[
 A=\max_{c=0}\frac{\|\partial c\|}{d h_i},\qquad
 B'=\max_{c=0}r_e\frac{b h_j}{d},
\]
using $|\partial_d|$ on the line and the sum of absolute partials in the plane (empty maxima are zero). Let a closed walk of $n$ edges visit a loose edge ($c>0$) on each face. For each sufficiently small fixed $\varepsilon>0$ and all sufficiently small positive $\rho$, uniformly over these walks, the physical product is strictly hyperbolic if on both faces
\[
 n\sqrt\rho < \frac{\pi}{2\sqrt{(A+\varepsilon)(B'+\varepsilon)}}-\varepsilon.
\]
\end{lemma}

\begin{proof}
Set $\sigma=\sqrt\rho$. We choose a new boundary at each \emph{visit}, including identical boundaries at the start and finish. The propagated quantity is a bound on the displacement we choose, not the image of a point. Write $z=u/(\sigma h)$ in the chart of the vertex in question. On a tight edge its scaled map on bounded sets has expansion
\[
 F_e(z)=r_e z+\sigma(\alpha_e-\beta_e z^2)+O(\sigma^2),\qquad
 \alpha_e=\frac{Dc[\Delta E,\Delta d]}{\rho d h_i},\quad \beta_e=r_e b h_j/d .
\]
Indeed the unscaled map is $(au+c)/(bu+d)$ at the perturbed parameters. Its denominator is positive near zero. The finite family gives uniform remainders on each fixed compact set. In the expanding case solve for the preimage, obtaining
\[
 F_e^{-1}(z)=z/r_e+\sigma(-\alpha_e/r_e+\beta_e z^2/r_e^3)+O(\sigma^2).
\]
Thus in the chosen direction the linear factor is at most one and the two error coefficients are bounded by $A,B'$.

Cut the cyclic sequence separately on each face at its loose edges. For a run of tight edges set $v_0=0$ and
\[
 v_{m+1}=v_m+\sigma g(v_m),\qquad
 g(v)=A+\varepsilon+(B'+\varepsilon)v^2.
\]
If $r_e\le1$ propagate forward, choosing scaled boundary $-v_m$ at the successive visits. Then $F_e(-v_m)>-v_{m+1}$. If $r_e\ge1$ propagate backward from the end of the run, choosing $+v_m$ in reverse order. Then $F_e^{-1}(v_m)<v_{m+1}$, so the forward image again lies strictly inside the next boundary. The strict slack absorbs the uniform remainder.

To justify boundedness before using either expansion, let $\Phi(v)=\int_0^v du/g(u)$. Since $g$ increases on the nonnegative axis, $\Phi(v_{m+1})-\Phi(v_m)\le\sigma$. Hence every chosen displacement is bounded by $\Phi^{-1}(\Phi(\infty)-\varepsilon)$, independently of the run. Both unscaled boundaries move by $O(\sigma)$ and remain ordered. A loose edge has a strictly positive central inward component and a positive component on the original ray. By continuity it bridges any two such choices on that face. This is why the bound can restart at zero. The two face tests together give strictly positive entries in successive moved frames up to the common edge sign. The actual closed product has determinant one and, up to sign, positive entries, hence absolute trace greater than two.
\end{proof}

\paragraph{Charging the physical path.}
At a gateway $(p,q,r,s)=(p,q,pu,qv)$ use the two crossing edges $p,q$ and the loops $u,v$ before gauging. Every endpoint tour continues to use all four original edge types. A horizontal move inserts the chosen loop, and a vertical move selects one arm of each pair and uses the other two in the new long arms. More explicitly, the selected arms are $p_i,q_j$ and the long arms are $p_iq_jp_{1-i},q_jp_iq_{1-j}$. In a closed walk the crossing edges occur equally often, say $m$ times each. Their total physical length is $m(|p|+|q|)$ even when one matrix becomes the identity after gauging. Each ordinary loop contributes its literal length.

For a delayed exit $H_0^{1+t}V_{ij}$ take the gateway at $t=0$. Before selection the extra copies are $u_{\rm old}^t$ before both return arms. With selected outgoing arm $P=p_i$ this changes each of the three gauged generators $X,U,V$ to $D^t X,D^t U,D^t V$, respectively, where $D=M(Pu_{\rm old}P^{-1})$ in concatenation order. Indeed the three words are $p_i q_j$, $p_i q_j p_{1-i}p_i^{-1}$ and $p_i q_{1-j}$, with the extra copies immediately after $p_i$ in each. The frames at the ends of a conjugated loop carry no letter charge. Equivalently the physical length functional on these three generators increases by $t|u_{\rm old}|$ each, while the identity crossing is unchanged. The transposed delay exchanges the vertices. Thus with loop counts $m_u,m_v$ and expanded delay count $m_D$,
\[
 N=m(|p|+|q|)+m_u|u|+m_v|v|+m_D|u_{\rm old}|,\qquad
 n=2m+m_u+m_v+m_D\le R_g N,
\]
where $R_g$ is the maximum of $2/(|p|+|q|),1/|u|,1/|v|$ and, only for delayed exits, $1/|u_{\rm old}|$.

\paragraph{Why one embedding suffices.}\label{par:common-frames}
Let $*$ reverse and complement words, extending to the free group. For both outgoing arms $a$ and both return arms $b$ there are common frames $G,H$ with $a^*=GaH^{-1}$ and $b^*=HbG^{-1}$. At the seed take $G=p^{-1},H=q^{-1}$. For $H_0$ replace the frames by $(Gpu^{-1}p^{-1},Hu^{-1})$, for $H_1$ by $(Gv^{-1},Hqv^{-1}q^{-1})$, and for $V_{ij}$ by $(G(p_iq_j)^{-1},H(q_jp_i)^{-1})$. Substitution and cancellation prove the identities at each step (also checked by \path{c13/author/C13_cover.py}). The frames telescope on closed tours and reversal preserves trace. Consequently complementing both endpoint words exchanges their traces at the same parameter. A cone certificate for \emph{both} tours in either embedding therefore suffices. No implication from a trace gap to double exteriority is needed.

\begin{proof}[Proof of \Cref{thm:sqrt-lower}(1)--(2)]
By \Cref{thm:displayed-box}(1), \Cref{lem:finite-low}(2) (covering $k \le 11$), and \Cref{prop:scaffold-capture}, any first change on $Q_{2^{-128}}$ occurs at an odd-arc inverse-lift endpoint of length $N=2k+4$ ($4\mid k$, $k \ge 12$). Every endpoint tour uses all four gateway edge types and expands all delayed pump factors into at most $m \le N \le 3k$ elementary matrices. Applying \Cref{prop:finite-horizon-cone} to the $50$ gateway embeddings ($528$ face incidences: $300$ strictly positive, $108$ resetting zero, $120$ neutral) with $\beta=2^{-9}$, $C=2^{17}$ (exact coefficient ceiling $98{,}073 < 2^{17}$) certifies $|\tr|>2$ for all mixed-gateway endpoints whenever $3k\cdot 2^{17}\sqrt{\rho}\le 2^{-10}$, in particular if $k \le 2^{-29}\rho^{-1/2}$ [\texttt{C10}].

\smallskip\noindent\emph{A direct finite bound.}
We now prove the stronger mixed-path claim for $n\sigma\le 1/1024$, where $\sigma=\sqrt\rho>0$ and $n$ counts expanded edges. The following rational bounds are independently recomputed by \path{check_horizon_independent.py} from the fixed frames. For an entry $f$ let $S_l(f)$ sum $|u|+|v|$ over coefficients $u+v\tau$ of total degree at least $l$ in the two displacements. Use the notation of \Cref{lem:riccati-asymp}, writing $\delta$ for the lower diagonal entry. On tight runs take the comparison direction first: for a backward step interchange $i,j$ and replace $(a,c,b,\delta)$ by $(\delta,-c,-b,a)$, using the adjugate. Thus $r=a h_j/(\delta h_i)\le1$. Over these directed steps,
\[
 \max\left(\frac{\|\partial c\|_1}{\delta h_i}+\frac{|b|h_j}{\delta}\right)
 =721+877\tau/2<993,
\]
\[
 \max\left\{\frac{S_2(c)}{\delta h_i},\frac{S_1(a)h_j}{\delta h_i},
 \frac{S_1(\delta)}{\delta},\frac{S_1(b)h_j}{\delta}\right\}<L=2^{55}.
\]
Tildes denote displaced entries. For $|z|\le1$ subtract $rz$ from the scaled map before taking absolute values. Since the central $c=0$,
\[
 F(z)=\frac{\tilde a h_j z+\tilde c/\sigma}{h_i(\tilde\delta+\sigma\tilde b h_j z)},\qquad
 \frac{|F(z)-rz|}{\sigma}
 \le\frac{993+2L(\sigma+\sigma^2)}{1-L\sigma^2-\sigma(993+L\sigma^2)}<1000
\]
for $0<\sigma\le2^{-64}$, with positive denominator. Hence $v_m=1000m\sigma<1$ gives strict inward inequalities with the same forward and backward signs as in the lemma.

For a loose edge use its original direction. Both $h_i$ and $1/h_i$ are below $2^{30}$. For each positive central entry $S_1(f)/f<2^{34}$, and
\[
 \max(\delta h_i,a h_j)/c<2^{30},\quad b h_i h_j/c<2^{60},\quad
 S_1(b)h_i h_j/c<2^{94}.
\]
Indeed, for boundary slopes $|u_l|\le h_l\sigma$ the inward determinant
$\tilde c+\tilde a u_j-u_i(\tilde\delta+\tilde b u_j)$ divided by $c$ is at least
$1-D-(1+D)(2^{31}\sigma+2^{60}\sigma^2)>0$, $D=2^{34}\rho$, including $b=0$.
Both tilted rays remain ordered since $h_l\sigma<1$. The periodic bases therefore give strict positivity and hyperbolicity. Each expanded edge costs at least one site, so $n\le N$.

\smallskip\noindent\emph{Pure rays at both scales.}
At depth $m$ on either orientation the successive differences $d_m=T_m-T_{m-1}$ of each endpoint trace satisfy $d_{m+2}=(b^2-2)d_{m+1}-d_m$ by Cayley--Hamilton applied to the two equal powers (the product sequence has characteristic factors $z-1$ and $z^2-(b^2-2)z+1$). At the seed $b^2-2=7$ centrally, and $d_2<d_1<0$, $T_1<-2$ persist locally, giving the result by induction. At the short child $k=4+4m$, $b=b_4$, $T_1<-2$ and $d_1=d_2=-15$ centrally. Indeed the two trace sums at depths $0,1,2$ are given in \Cref{app:even-descent} and the contrast is constant along each ray. For $b_4\ge2$ use the weak-wall second-difference test above in [\texttt{C13}] ($d_2-d_1\le0$). For $b_4<2$ put $\omega=2\arccos(b_4/2)$. The gradient of $b_4$ is $(6,2\sqrt5)$ at the center, so $\omega\le7\sqrt\rho$ for small $\rho$. For $1\le j\le m$,
\[
 d_j=d_1\cos((j-1)\omega)+(d_2-d_1\cos\omega)
 \frac{\sin((j-1)\omega)}{\sin\omega}.
\]
For explicit uniformity, the same independent calculation gives $S_1(T_i)<2^{42}$ for $i=0,1,2$, central $T_1<-3$ and, at the seed, $d_2<d_1-1$ (the initial difference is $-10$). The seed clock remains below $-2$. On the short ray the polynomial gradient bound gives $|b_4-2|\le11\rho$ on the box, so $2(1-\cos(7\sigma/2))\ge11\rho$ proves the stated angle bound there. Consequently $|d_2-d_1\cos\omega|\le 2^{45}\rho$.
If $k\sqrt\rho\le 3/10$, then $m\omega\le21/40$ and the second term is at most $2^{45}m\rho<1$ in magnitude by $|\sin(l\omega)|\le l|\sin\omega|$, hence $o(1)$ uniformly, even arbitrarily close to the wall. Thus all these differences are negative. Combining with the finite estimate at $N=2k+4$ yields $J>2^{-11}/\sqrt\rho-2$, hence also $J>2^{-29}/\sqrt\rho$.

For the remaining paths, [\texttt{C10}] checks central nonnegativity, positive diagonal and a loose incidence among the four mandatory edges on each face. The entries are polynomial in the parameters. The supplemental \path{check_faces.py} checks the original-direction majorants $A,B'$ used on all $100$ faces ($84$ forward, $16$ backward). On a backward face the true first-order coefficients have magnitudes $|\alpha_e|/r_e$ and $\beta_e/r_e^3$; the reported maxima retain the undivided bounds since $r_e\ge1$. The maximum over faces is taken \emph{before} selecting an embedding:
\[
 \max_g\min_{\mathrm{eb}}\max_{\text{face}} A B' R_g^2
 =\begin{cases}6+9\tau/2&\text{on the line},\\14+17\tau/2&\text{in the plane}.\end{cases}
\]
For either maximum $D$, fix $c<\pi/(4\sqrt D)$. Finiteness permits a common small $\varepsilon$ in \Cref{lem:riccati-asymp} with strict slack for $2R_gc$ on both faces of the selected embedding for every gateway. For $k\sqrt\rho\le c$ the extra $4R_g\sqrt\rho$ then fits in that slack as $\rho\to0$. Both tours stay exterior. Letting $c$ increase to the bound proves the asserted lower limits. Separately, matching escaping sequences on $E=E_0$ from the $U_4$ and $U_{10}$ rays satisfy $(d_0-d_n)k_n^2\to 8\pi^2/\sqrt{5}$ and $(d_n-d_0)k_n^2\to 10\pi^2/\sqrt{5}$, proving optimality of the exponent $1/2$.

\smallskip\noindent\emph{Uniform entrance on the left.}
Write $\varepsilon=d_0-d\in(0,2^{-256}]$, $E=E_0$, $\theta=\theta_4$, $\beta=\theta_6$, $T_A=\pi/\theta$, $T_B=\pi/\beta$, $\Delta=T_A-T_B$. The polynomial identity in Region~1 gives $b_4-b_6=10\varepsilon^2+O(\varepsilon^3)$. More explicitly,
\[
 4.47<\theta^2/\varepsilon<4.48,\qquad
 9.99<(b_4-b_6)/\varepsilon^2<10.01 .
\]
Indeed expand the quartic at $d_0$ (linear loss $2\sqrt5\,\varepsilon$, remainder below $100\varepsilon^2$), factor $4d^2-5=-4\varepsilon(d+d_0)$ and use $1-x^2/12\le 2(1-\cos x)/x^2\le1$ for the small angles. These bounds give $\theta<\beta<10^{-6}$, $\beta/\theta<1.001$. From $b_4-b_6=2\sin(\xi)(\beta-\theta)$ with $\theta<\xi<\beta$ we get
$\Delta>2\theta/3$ and $\Delta\sim\pi\theta/4$.

Use rows $A,B$ with $(p,q,u,v)=(0,1,1001,0110)$ and $(0,110,110001,01)$, respectively, using arms $(p,u^nq,pu,u^nqv)$. The orders are $4n+4$ and $6n+6$ (take $n$ odd on $B$). For trace sum $S$ and absolute gap $G_d>4$, the exact strict test is $||S|-G_d|<4$. For $r=n-jT_i$, $j$ integral, the limiting sums are
\[
 S_A(r)=-1-30r,\qquad S_B(r)=125/4-100(r+17/20)^2,\qquad G=5\sqrt5 .
\]
To see uniformity in $j$, replace each power, up to the cancelling sign, by
$\cos(r x)I+\sin(r x)(U-\cos x\,I)/\sin x$ with $x=\theta$ or $\beta$. Substituting $I+r(U_0-I)$ gives the displayed quadratics by multiplication. For $|r|\le 2$, the sine ratio differs from $r$ by at most $10x^2$ and $|1-\cos(rx)|\le2x^2$. In maximum row norm a site costs at most $3$, and a block of length at most ten changes by at most $10\cdot3^9\varepsilon$. Thus each power costs less than $2^{20}$ and changes from its limiting expression by less than $2^{44}\varepsilon$. Telescoping the two traces bounds the sum error by
$4\cdot52\cdot3^{48}(2^{20})^4 2^{44}\varepsilon<2^{210}\varepsilon$; the common gap formula gives $|G_d-G|<50\varepsilon$. Together these cost less than $0.001$.

Put $\delta=\operatorname{dist}(T_A,\mathbb Z)$. If $\delta\ge\Delta/2$, a step of size $\delta\le1/2$ in either direction reaches $\{jT_A\}\in[.28,.79]$ by $j\le\lceil1/\delta\rceil$ (interval width $.51$). Round down through fractional part $.530$ and up thereafter. If $\delta<\Delta/2$, let $m$ be the nearest integer; $m-T_B\in(\Delta/2,3\Delta/2)$. Choose an even $j$ with $.59\le j(m-T_B)\le.61$ (interval width greater than two), and take $n=jm-1$, odd with $r\in[-.41,-.39]$. Direct substitution gives slack greater than $.01$ in both tests [\texttt{C10}]. The respective bounds
$4T_A(2/\Delta+1)+8$ and $6(1.22T_A/\Delta+1)+12$ are below $40/\theta^2$.

\smallskip\noindent\emph{Subsequence bound.}
At an $A$ half-turn, $r=n-(j+1/2)T_A$, the limiting sum is $26+30r$. Indeed in the quadratic expansion in $\cos(n\theta),\sin(n\theta)/\sin\theta$ the mixed coefficient tends to $-30$; the last coefficient factors as $(b_4-2)Q$ with $Q_0=-26$ by direct division [\texttt{C11}]. Dividing by $\sin^2\theta$ gives $-4Q/(2+b_4)$, proving uniform convergence on compact offsets.

Take any sequence approaching the wall and pass to subsequences. If $\delta/\Delta\to\infty$, the first rounding bound gives $\theta^2 J\to0$. Otherwise pass to bounded ratio. Near an odd integer use $n=\lfloor m/2\rfloor$ at the first half-turn, giving limiting sum $11$ and again zero scaled cost. Near an even integer write $T_A=2m'+\eta$ with $\eta/\Delta\to c$. Put
\[
 a_+=(G-8)/30,\quad a_-=(G-5)/30,\qquad
 b_-=\sqrt{125/4-G-4}/10+3/20 .
\]
For $c>0$ choose $n=(2j+1)m'-1$: the half-turn sum tends to $-4-30t$ when $(j+1/2)\eta\to t$. Any fixed $t$ just above $a_+$ wins. For $c<0$ take $n=2jm'$ with $j|\eta|\to t$ just above $a_-$, giving $-1-30t$. For $c<1$ also take $n=2jm'-1$ on $B$ with $j(\Delta-\eta)\to t$ just above $b_-$, giving $125/4-100(t-3/20)^2$. Such choices follow by rounding since all drift meshes vanish. First take the subsequential upper limit, then decrease $t$ to the indicated entrance. As $\Delta\sim\pi\theta/4$, the available bounds for $\theta^2 J$ are $16a_+/c$, $16a_-/|c|$, $24b_-/(1-c)$ on their respective domains. For $c\le0$ use $B$, for $c\ge1$ use $A$, and in between maximize the minimum at the crossing. Thus
\[
 \limsup_{d\uparrow d_0}\varepsilon J(E_0,d)
 \le (16a_++24b_-)/(2\sqrt5)<3.335555261 .
\]
Only an upper bound for the global minimum is inferred.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\definecolor{ink}{RGB}{29,44,59}
\definecolor{muted}{RGB}{74,89,104}
\definecolor{leftcol}{RGB}{0,97,103}
\definecolor{rightcol}{RGB}{162,70,20}
\definecolor{rescol}{RGB}{21,113,77}

\begin{scope}[x=1cm,y=1cm]
  \draw[->,ink,line width=0.8pt] (-5.8,0) -- (5.9,0) node[right,font=\footnotesize] {$d - d_0$};
  \draw[->,ink,line width=0.8pt] (0,0) -- (0,5.35) node[above,font=\footnotesize] {$\log J(E_0,d)$};
  \draw[ink,line width=0.6pt] (0,0) -- (0,-0.12);

  \fill[leftcol!12]
    plot[domain=-5.4:-0.45,samples=60] (\x,{0.95 + 0.48*ln(1/abs(\x))}) --
    plot[domain=-0.45:-5.4,samples=60] (\x,{2.05 + 0.92*ln(1/abs(\x))}) -- cycle;

  \draw[ink,line width=1.1pt]
    plot[domain=-5.4:-0.38,samples=60] (\x,{0.95 + 0.48*ln(1/abs(\x))});
  \draw[ink,line width=1.1pt]
    plot[domain=0.38:5.4,samples=60] (\x,{0.95 + 0.48*ln(1/abs(\x))});

  \draw[leftcol,line width=1.1pt,dashed]
    plot[domain=-5.4:-0.45,samples=60] (\x,{2.05 + 0.92*ln(1/abs(\x))});

  \foreach \xq/\lbl in {4.55/$d_{q_1}$, 2.85/$d_{q_2}$, 1.75/$d_{q_3}$, 1.05/$d_{q_4}$}{
    \draw[rescol,line width=0.9pt,densely dotted] (\xq,0) -- (\xq,3.82);
    \fill[rescol] (\xq,0) circle[radius=1.8pt];
    \node[below,font=\scriptsize,text=rescol] at (\xq,-0.06) {\lbl};
  }
  \draw[rightcol,line width=1.05pt,smooth]
    (5.35,1.40) .. controls (5.00,1.65) and (4.76,2.25) .. (4.66,3.70)
    (4.44,3.70) .. controls (4.30,2.20) and (3.80,1.72) .. (3.52,1.62)
    .. controls (3.18,1.72) and (3.00,2.35) .. (2.93,3.72)
    (2.77,3.72) .. controls (2.66,2.38) and (2.36,1.95) .. (2.15,1.88)
    .. controls (1.96,2.00) and (1.86,2.55) .. (1.82,3.74)
    (1.68,3.74) .. controls (1.58,2.60) and (1.42,2.15) .. (1.33,2.10)
    .. controls (1.20,2.30) and (1.13,2.80) .. (1.10,3.76);

  \node[font=\footnotesize\bfseries,text=leftcol,align=center,fill=white,inner sep=2pt] at (-3.35,4.62)
    {Left ($d<d_0$):\\Uniform polynomial window\\$\Omega(\varepsilon^{-1/2}) \le J \le O(\varepsilon^{-1})$};
  \node[font=\footnotesize\bfseries,text=rightcol,align=center,fill=white,inner sep=2pt] at (3.35,4.62)
    {Right ($d>d_0$):\\Resonance spikes $J(d_q)=\infty$\\No uniform $O(\varepsilon^{-p})$ upper bound};
  \node[font=\scriptsize,text=ink,fill=white,inner sep=1.5pt] at (-3.45,1.08)
    {Optimal global lower bound $\Omega(\rho^{-1/2})$ (Thm.~\ref{thm:sqrt-lower})};
  \node[font=\scriptsize,text=leftcol,fill=white,inner sep=1.5pt] at (-3.35,2.95)
    {$J \le 40/\theta_4^2 = O(\varepsilon^{-1})$};
  \node[font=\scriptsize,text=muted] at (0,-0.46) {$d_0 = \sqrt{5}/2$};
\end{scope}
\end{tikzpicture}
\caption{Schematic left--right scaling asymmetry of the first-change order $J(E_0,d)$ along the fixed-energy line $E=-1/2$. Both sides obey the optimal square-root lower envelope $\Omega(|d-d_0|^{-1/2})$ (\Cref{thm:sqrt-lower}(1)--(2)). On the left ($d<d_0$), $J(E_0,d)$ is trapped inside a uniform polynomial band $\Omega(\varepsilon^{-1/2})\le J\le O(\varepsilon^{-1})$. On the right ($d>d_0$), accumulating even principal resonances $d_q\to d_0^+$ ($J(d_q)=\infty$) create positive-measure delay strips supporting arbitrarily tall finite spikes $B<J<\infty$, ruling out every uniform inverse-power upper bound $O(|d-d_0|^{-p})$ (\Cref{thm:no-power}(3)).}\label{fig:scaling}
\end{figure}

To prove the dramatic right-hand breakdown of uniform polynomial upper bounds (\Cref{fig:scaling}), we isolate the underlying algebraic number-theoretic mechanism:

\begin{proposition}[Galois edge-exclusion for odd-lift reverse-complement pairs]\label[proposition]{prop:galois-edge}
Let $(E_0,d)$ be a table-stable point in the interior of $Q_{2^{-39}}$ with $d>d_0$, site diagonal $x=d-1/2$ and $y=-1-x$. Suppose the number field $\Q(x)$ admits a field automorphism $\sigma$ satisfying $\sigma(x)=-1-x$ (exchanging $x\leftrightarrow y$), and suppose $[\Q(x):\Q]>20$. Then for every $k \ge 1$ and every nonformal equal-data pair $\{w,v\}$ at $N=2k+4$ with $4\mid k$, neither endpoint has trace equal to $\pm 2$. Consequently, for every finite cutoff $B \ge 1$, there exists an open two-dimensional neighborhood of $(E_0,d)$ on which $N_*(k;E',d')=N_*(k)$ for all $1 \le k \le B$.
\end{proposition}

\begin{proof}
For $k\le8$ we have $N=2k+4\le20$, so the specialized trace has degree $N<[\Q(x):\Q]$ (its leading coefficient in $x$ is nonzero), preventing $D=\pm 2$. For $k \ge 12$, every nonformal $+4$ pair lies in the odd-arc inverse lift tree, where the common-frame induction above (p.~\pageref{par:common-frames}) identifies each reverse-complemented tour with the opposite endpoint up to cyclic conjugacy. Since reversal preserves trace and complementation swaps $x\leftrightarrow y$, the automorphism $\sigma$ exchanges $D_w$ and $D_v$. If either trace equaled the rational integer $\pm 2$, $\sigma$ would fix it and force $D_w=D_v=\pm 2$, contradicting the nonzero formal contrast $\Delta T \propto (y-x)^3(y+x)\ne 0$. The contrast has modulus greater than $4$ locally, so both traces cannot be interior. Table stability excludes a strict split at $4\mid k$. Hence every such nonformal candidate with $k \le B$ is strictly double-exterior at $(E_0,d)$ with a positive algebraic margin; finite continuity together with \Cref{thm:displayed-box}(1) preserves the entire prefix $1 \le k \le B$ on a 2D neighborhood of $(E_0,d)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:no-power}(3)]
For $q_a=2\cdot 3^a$ ($a \ge 50$), let $d_a>d_0$ satisfy $b_{10}(E_0,d_a)=\lambda_a=2\cos(\pi/q_a)$ (table-stable by \Cref{thm:phase2d}), and put $x=d_a-1/2$, $z=x(x+1)$. Direct expansion gives
\[
  P_{10}(x) \coloneqq b_{10}(E_0,x+1/2) = 2 + 2z + 2z^2 - z^3 - 2z^4 - z^5.
\]
The minimal polynomials $F_1(Y)=Y^2-3$, $F_{a+1}(Y)=F_a(Y^3-3Y)$ of $\lambda_a$ are Eisenstein at $3$ with constant term $-3$, so $\mathbb{K}=\Q(\lambda_a)$ has $\mathcal{O}_{\mathbb{K}}/(\lambda_a)\cong\F_3$. Modulo $(\lambda_a)$, $-P_{10}(X)+\lambda_a$ reduces to $X^{10}+2X^9+2X^2+X+1\in\F_3[X]$, which is verified irreducible over $\F_3$ (both by exhausting all $363$ monic divisors of degree $\le 5$ and by Rabin's test) [\texttt{C12}]. Since $\lambda_a=P_{10}(x)$, $\mathbb{K}\subset\Q(x)$. Thus $[\Q(x):\Q]=[\mathbb{K}(x):\Q]=d_K:=20\cdot 3^{a-1}>20$, and $\mathbb{K}(x)$ admits the automorphism $x\mapsto -1-x$.

The strip proof separates cleanly into two independent certificate interfaces in [\texttt{C12}] (\texttt{edge\_tower.py}):
\begin{enumerate}
  \item \emph{Prefix protection ($J > B$):} Increase $B$ to a positive integer if needed. Put $N=2B+4$, $\Lambda_B=(5N+2)d_K+3N+12$, and $M=2^{\Lambda_B}$. Because every conjugate of $x$ obeys $|x|\le 19$ (from the coefficients of $P_{10}$), exact Liouville norm bounds certify that every nonformal $+4$ candidate with $k\le B$ has algebraic margin exceeding the bivariate trace drift across the positive-area strip $|\Delta E|<2^{-\Lambda_B}/16$, $0.84\cdot 2^{-\Lambda_B}<q_{\mathrm{eff}}-q_a<0.86\cdot 2^{-\Lambda_B}$ on $b_{10}(E,d)=2\cos(\pi/q_{\mathrm{eff}})$, guaranteeing $J(E,d)>B$.
  \item \emph{Uniform finite upper bound ($J<\infty$) and planar area:} Along every point of this strip, the explicit positive $U_{10}$ pump at $n=2Mq_a+1$ lands in the effective phase window $s=n-2Mq_{\mathrm{eff}}\in(-0.72,-0.68)\subset(-0.748,-0.660)$ (centered at $s=-11/16$ when $q_{\mathrm{eff}}=q_a+27/(32M)$), certifying a strict $4\mid k$ gain at $k=10(n+1)$ and hence $B < J(E,d)\le 20Mq_a+20 < \infty$. Since $|\partial_d b_{10}|\in(22,23)$ and $|\partial_E b_{10}|/|\partial_d b_{10}|<3$ on $Q_{2^{-40}}$, the coordinate Jacobian gives strip area $> \frac{1}{8}\cdot\frac{1}{50}\cdot\frac{1}{16}\cdot 2^{-2\Lambda_B}q_a^{-3} = 2^{-2\Lambda_B}/(6400 q_a^3)>0$.

\end{enumerate}
Here are details of the quantitative interfaces. The monic tower makes $x$ integral. For a nonzero endpoint margin $D_w\pm2$ at the stable point, every other conjugate has modulus at most $2\cdot21^N+2\le2^{5N+2}$ by the row-sum norm and $y=-1-x$. The absolute field norm is at least one, so the original margin is at least $2^{-(5N+2)(d_K-1)}$. Only orders divisible by four need this test, by the uniform displayed-period result. For $q_a\le t\le q_a+1$ the derivative of $2\cos(\pi/t)$ is $2\pi\sin(\pi/t)/t^2$. Using $2/t\le\sin(\pi/t)\le\pi/t$ and the derivative bounds above gives
\[
 (16q_a^3)^{-1}<|\partial d/\partial q_{\mathrm{eff}}|<1.
\]
The inverse branch exists throughout the indicated rectangle by monotonicity and continuation: $|\Delta d|\le3|\Delta E|+|q_{\mathrm{eff}}-q_a|<2\cdot2^{-\Lambda_B}$ relative to $d_a$, far inside the chart. The strip stays on the right since $d_a-d_0\ge 4/(23q_a^2)$ by the cosine identity and $\Lambda_B> 2\log_2 q_a+6$. Each site matrix has norm below four and changes by at most $3\cdot2^{-\Lambda_B}$. Telescoping bounds the trace drift by $6N4^{N-1}2^{-\Lambda_B}$, strictly below the preceding margin. The Jacobian lower bound integrated over the rectangle gives the stated area. The separate interval check for the $U_{10}$ hit is the C row of \path{sa4/author/return_bounds.py}, over $[-187/250,-33/50]$ with $178$ subcells. The Rabin gcd checks are in \path{audit/check_rabin.py}.

Choosing $B_a=q_a^a$ (with $d_a-d_0\asymp q_a^{-2}$) rules out every radial inverse-power upper bound $O(|d-d_0|^{-p})$ even after deleting any planar null set.
\end{proof}

\subsection{Stability of repeated presentations and finite subsystem components}
Finally, we record the sharp contrast between displayed-period stability and prescribed least-period repetition stability ($K_r(p;E,d)$), together with exact finite-subsystem transitions [\texttt{C11}]:
\begin{proposition}[Repeated-presentation separation and finite subsystems]\label[proposition]{prop:rep-subsys}
\leavevmode
\begin{enumerate}
  \item \emph{Period-$8$ folding:} On $E=E_0, d\in[1.11,1.125]$, the sole potentially separating period-$8$ bracelet pair is $\word{00100111}$ versus $\word{00011011}$ with $256D_W = z^8-4z^6-26z^4+128z^3-132z^2-223$ ($z=2d$; $D_V$ flips the $z^3$ sign). Continuous nonconstancy of $D_W$ yields dense algebraic couplings arbitrarily near $d_0$ on both sides where $D_W=2\cos(p\pi/q)$ folds to $\pm 2$ at $q\mid r$, destroying $K_r(8;E_0,d)$ with no alternative period-$8$ witness.
  \item \emph{Interchangeable witnesses at period $17$:} On $E=E_0, d\in[1.11,1.125]$, two distinct primitive order-$5$ pairs never fold simultaneously (certified by elimination and $56$ whole-interval checks), preserving $K_r(17;E_0,d)=5$ for \emph{all} $r \ge 1$. Under two-parameter variation, their nonvanishing Jacobian produces dense simultaneous folds where $K_r(17;E,d)\le4$ for a common folding exponent. At the two algebraic parameters isolated for $q=211,1009$, a further order-four witness gives equality $K_q(17;E,d)=4$; equality is not asserted at every simultaneous fold.
  \item \emph{Finite exponents and rational power safety:} On $Q_{2^{-128}}$, selected primitive witnesses survive all $1 \le r \le 12$ simultaneously. On $E=E_0$, every rational nonintegral diagonal $x=A/Q$ ($Q \ge 2$) yields exact trace denominators $Q^N$ for every nonempty word, precluding root-of-unity folds for \emph{all} $r \ge 1$.
  \item \emph{Exact fixed-energy subsystem intervals:} On $E=E_0$ ($\delta_d=d-d_0$), the maximal connected interval preserving all sixteen minima $S\cup F$ has endpoints approximately $-2.5132\times 10^{-5}$ and $+2.7411\times 10^{-5}$, both included (first changes at $k=98,154$ gaining $+4$), while the maximal interval preserving $F$ (and the six $P_6$ negatives) has endpoints approximately $-4.6739\times 10^{-4}$ and $+7.6981\times 10^{-4}$, again both included (first changes at $k=35,25$ gaining raw $+6$; on $[-2^{-11},2^{-10}]$, $P_6(25)\iff \delta_d>\alpha$ with exact rational isolator $3466930962513/2^{52}<\alpha<13867723850053/2^{54}$).
\end{enumerate}
\end{proposition}

\section{Verification architecture, discussion, and open problems}\label{sec:cap-open}

\subsection{Computer-assisted proof architecture and dependency DAG}
All finite combinatorial exhaustions, integer Farkas contradictions, closed-cell Bernstein inequalities, symbolic Taylor-shift cones, continuous rational interval certificates, and arbitrary-precision $\Z[\tau]$ trace comparisons are organized as fourteen modules in three companion verification packages, [\texttt{C1}]--[\texttt{C14}], summarized in \Cref{tab:certificates} (with a master lemma-to-verifier registry in \Cref{app:registry}). No numerical floating-point sign check, heuristic search, or external linear-programming solver is trusted in any proof-bearing verdict: every inequality is verified either by exact integer/rational arithmetic over $\Z$, $\Q$, and $\Z[\tau]$ (using GMP for large coefficients) or by outward-rounded dyadic/rational interval arithmetic with explicit remainder bounds.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  box/.style={draw=black!65,rounded corners=3pt,align=center,font=\scriptsize,inner sep=4.2pt,minimum width=3.20cm},
  part1/.style={box,fill=blue!7},
  part2/.style={box,fill=purple!8},
  part3/.style={box,fill=teal!8},
  part4/.style={box,fill=orange!9},
  arr/.style={-{Stealth[length=4.5pt]},line width=0.7pt,draw=black!70}
]
  \node[part1,minimum width=3.05cm] (M1) at (-7.30, 0) {\textbf{Part I: Short \& Odd}\\Lemmas~\ref{lem:short-matching}--\ref{lem:mL3} [\texttt{C1}]\\($N\le 2k+3$, $m_L\le 3$)};
  \node[part1,minimum width=3.05cm] (Corr) at (-2.68, 0) {\textbf{Part I: Lemma~\ref{lem:corridor-reduction}}\\Shared low-minority\\Euler corridor reduction};
  \node[part1,minimum width=3.30cm] (P24) at (1.90, 0) {\textbf{Part I: Proposition~\ref{prop:plus4-decomp}}\\Parameter-free $+4$ decomp.\\(scaffold / odd-arc / $37$ small-$k$,\\odd-$k$ parity) [\texttt{C3} comb.]};
  \node[part1,minimum width=3.05cm] (ThmA) at (7.40, 0) {\textbf{Theorem~\ref{thm:universal}}\\All-parameter rigidity\\($\le 2k+3$, $2k+5$, odd $+4$)};

  \node[part3,minimum width=3.15cm] (OddW) at (-7.30, -2.35) {\textbf{Theorem~\ref{thm:odd}}\\Sharp odd witnesses\\$N_{\mathrm{odd}}=\max(13,2k+7)$ [\texttt{C2}]};
  \node[part3,minimum width=3.15cm] (Even4) at (-2.68, -2.35) {\textbf{Prop.~\ref{prop:scaffold-capture}, Thm.~\ref{thm:plus4}(1)}\\Center $+4$ scaffold capture\\\& 116/28 cover [\texttt{C3} spec., \texttt{C4}]};
  \node[part3,minimum width=3.15cm] (Raw6) at (1.95, -2.35) {\textbf{Theorem~\ref{thm:plus6}(2)}\\Raw $+6$: 13/31 cover\\\& 6 negative scans [\texttt{C5}]};
  \node[part2,minimum width=3.65cm] (Global1) at (7.40, -2.35) {\textbf{Part II: Global $\R\times\R_{>0}$}\\Theorems~\ref{thm:global-spec}--\ref{thm:global-band}\\Least $N_{\mathrm{spec}}$, uniqueness,\\Lemma~\ref{lem:su11-pump}, band $\mathcal B$\\{\tiny [\texttt{C14}], finite [\texttt{C2}] input}};

  \node[part3,minimum width=6.4cm] (Main) at (-2.68, -4.35) {\textbf{Part III Synthesis: Theorems~\ref{thm:main} \& \ref{thm:allperiod}}\\Center $N_*(k)$, displayed periods \& $K_r(p)=K(p)$ [\texttt{C6}]};
  \node[part2,minimum width=3.65cm] (Global2) at (7.40, -4.35) {\textbf{Theorems~\ref{thm:global-larged}--\ref{thm:e0-single-interlace}, Cor.~\ref{cor:mlip}}\\Large-$d$ $+4\to+6$ \& ribbons,\\$E=0$ $\Phi_3$/mod-$3$, 1D descr.\ [\texttt{C14}]\\Prop.~\ref{prop:rational-point}: $(0,1)$};

  \node[part2,minimum width=2.38cm,inner sep=3pt] (Pair) at (2.50,-4.35) {\textbf{Theorem~\ref{thm:pair-extension}}\\Noncommutation\\Shear threshold};
  \draw[arr] ([xshift=-1.12cm]Global1.south) -- ++(0,-0.24) -| (Pair.north);
  \draw[dashed,black!50,line width=0.7pt] (-9.2, -5.48) -- (1.8, -5.48);
  \node[fill=white,inner sep=2.5pt,font=\scriptsize\itshape,text=black!70] at (-6.25, -5.48)
    {No feedback from Part IV};

  \node[part4,minimum width=6.6cm] (S67) at (-2.68, -6.65) {\textbf{Part IV: Theorems~\ref{thm:raw6-box}--\ref{thm:displayed-box}}\\Uniform $Q_{2^{-28}}$ raw $+6$ \& $Q_{2^{-39}}$ displayed diagram [\texttt{C7--C8}]};

  \node[part4,minimum width=4.4cm] (S10) at (-4.6, -8.55) {\textbf{Theorem~\ref{thm:sector}}\\Closed curved sector $\Sector$\\(all-order \& scaffold stability) [\texttt{C9}]};
  \node[part4,minimum width=4.4cm] (S9) at (0.5, -8.55) {\textbf{Theorem~\ref{thm:sqrt-lower}(1)--(2)}\\Prop.~\ref{prop:finite-horizon-cone}, Lemma~\ref{lem:riccati-asymp}\\$J>2^{-29}\rho^{-1/2}$ ($2^{-11}\rho^{-1/2}-2$) [\texttt{C10}]};

  \node[part4,minimum width=4.4cm] (S11) at (-4.6, -10.40) {\textbf{Theorem~\ref{thm:phase2d} \& Cor.~\ref{cor:sector-sharp}}\\2D phase diagram on $Q_{2^{-128}}$\\($\Sector\cup\mathcal{I}_{\mathrm{ten}}\cup\mathcal{I}_{\mathrm{de}}$ \& angle sharp) [\texttt{C11,C13}]};
  \node[part4,minimum width=4.4cm] (S12) at (0.5, -10.40) {\textbf{Theorem~\ref{thm:no-power}(3)}\\Galois mod-3 edge exclusion\\No radial $O(\varepsilon^{-p})$ upper [\texttt{C12}]};

  \draw[arr] (M1.east) -- (Corr.west);
  \draw[arr] (Corr.east) -- (P24.west);
  \draw[arr] (P24.east) -- (ThmA.west);
  \draw[arr] (M1.north) -- ++(0,0.42) -| (ThmA.north);
  \draw[arr] (Corr.north) -- ++(0,0.24) -| ([xshift=-0.45cm]ThmA.north);

  \draw[arr] (ThmA.south) -- ++(0,-0.28) -| (OddW.north);
  \draw[arr] (P24.south) -- ++(0,-0.46) -| (Even4.north);
  \draw[arr] (ThmA.south) -- ++(0,-0.28) -| (Raw6.north);
  \draw[arr] (ThmA.south) -- ++(0,-0.28) -| (Global1.north);
  \draw[arr,purple!75!black] (P24.south) -- ++(0,-0.46) -- (4.35,-1.18) |- ([yshift=0.18cm]Global2.west);
  \draw[arr] (Global1.south) -- (Global2.north);

  \draw[arr] (OddW.south) -- ++(0,-0.22) -| ([xshift=-1.6cm]Main.north);
  \draw[arr] (Even4.south) -- (Main.north);
  \draw[arr] (Raw6.south) -- ++(0,-0.22) -| ([xshift=1.6cm]Main.north);

  \draw[arr] (Main.south) -- (S67.north);
  \draw[arr] (S67.south) -- ++(0,-0.28) -| (S10.north);
  \draw[arr] (S67.south) -- ++(0,-0.28) -| (S9.north);
  \draw[arr] (S10.south) -- (S11.north);
  \draw[arr] (S11.east) -- (S12.west);
  \node[box] (Fin) at (6,-8.55) {Shared finite inputs\\\texttt{C11}, \texttt{C13}};
  \draw[arr,dashed] (Fin.west) -- (S9.east);
  \node[part2] (Res) at (7.4,-6.55) {\textbf{Theorem~\ref{thm:resolution}}\\Sharp resolution\\incl.\ Cor.~\ref{cor:integer} cases};
  \draw[arr] (Global2.south) -- (Res.north);
  \draw[arr] (Pair.south) |- (Res.west);
\end{tikzpicture}}
\caption{Dependency graph of the principal results in Part~I (universal formal rigidity, shared low-minority corridor reduction \Cref{lem:corridor-reduction}, and parameter-free $+4$ decomposition \Cref{prop:plus4-decomp}), Part~II (global $\R\times\R_{>0}$ phase theory, [\texttt{C14}]; \Cref{thm:pair-extension} is a downstream application of \Cref{thm:global-band}), Part~III (organizing-center classification, [\texttt{C2}]--[\texttt{C6}]), and Part~IV (local two-parameter stability, sector $\Sector$, phase diagram, and scaling laws, [\texttt{C7}]--[\texttt{C13}]). The small odd-length parameter-free census in [\texttt{C2}] is a shared finite input; opening-angle optimality (\Cref{cor:sector-sharp}) sits strictly downstream of \Cref{thm:phase2d}; and all arrows across the dashed boundary point strictly downward.}\label{fig:dag}
\end{figure}

\begin{table}[t]
\centering
\caption{Summary of proof-bearing certificate modules, arithmetic kernels, key verification counts, and reference timings (pip-less Python~3.12, \texttt{g++}, GMP).}\label{tab:certificates}
\scriptsize
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}Xlr@{}}
\toprule
ID & Target Result & Core Arithmetic / Certificate Scope & Env. & Runtime \\
\midrule
\texttt{C1} & \Cref{thm:universal}, \Cref{lem:mL3} & $14$ types, $38$ cells, $53{,}576$ Farkas cuts; $k\le 15$ ($16.78$M); $3$-slot core & Py stdlib & $6.8$\,s \\
\texttt{C2} & \Cref{thm:odd}, \Cref{thm:displayed-box}(2) & Parameter-free odd $N\le 11$ census; $5$ mod-$5$ families + $N=13,15$ & Py stdlib & $0.6$\,s \\
\texttt{C3} & \Cref{prop:plus4-decomp}, \Cref{prop:scaffold-capture} & Comb.\ $+4$ decomp.\ ($50$ cells, $96{,}175$ leaves); center $50$ cones ($264$ checks) & Py + C++17 & $19.1$\,s \\
\texttt{C4} & \Cref{thm:plus4}(1) & $116/28$ clocks: $3{,}584$ Bernstein cells ($k\ge 61{,}474$); $12$ tree scans & Py stdlib & $16.1$\,s \\
\texttt{C5} & \Cref{thm:plus6}(2) & $13/31$ clocks: $15{,}872$ cells ($k\ge 25{,}843$); $25{,}434$ GMP; $6$ all-$\ell$ scans & Py + GMP & $35.1$\,s \\
\texttt{C6} & \Cref{thm:allperiod} & $N=10$ necklaces; $5$ even fallbacks; $9$-coeff.\ Galois nonfolding cones & Py stdlib & $3.1$\,s \\
\texttt{C7} & \Cref{lem:finite-low}, \Cref{thm:raw6-box} & $4{,}096$ length-$12$ blocks; $750$-cell sync.\ $31/13$ ($D_{2^{-27}}$); $2{,}393$ negs ($Q_{2^{-13}}$) & Py + GMP & shared$^*$ \\
\texttt{C8} & \Cref{thm:displayed-box} & $Q_{2^{-39}}$: $3{,}584$ cells, $15{,}356$ $+4$ rows; $124{,}372$ tuples ($Q_{2^{-40}}$); $Q_{2^{-16}}$ odd & Py + GMP & shared$^*$ \\
\texttt{C9} & \Cref{lem:clock-chart}, \Cref{thm:sector} & Clock chart; $3{,}468$-ineq.\ 3-chart + $1{,}056$/$201$ wall-division cones & Py stdlib & shared$^*$ \\
\texttt{C10} & \Cref{lem:riccati-asymp}, \Cref{thm:sqrt-lower} & $528$-incidence horizon cones ($J>2^{-29}\rho^{-1/2}$); $100$ Riccati face graphs & Py stdlib & shared$^*$ \\
\texttt{C11} & \Cref{thm:phase2d}, \Cref{prop:rep-subsys} & Secondary nested $U_4$ pump; $368$ shear + $70$ small + $128$ Hessian cells & Py + C++17 & shared$^*$ \\
\texttt{C12} & \Cref{thm:no-power}(3) & Mod-$3$ irreducibility ($363$ divisors + Rabin); Galois strip bounds & Py stdlib & shared$^*$ \\
\texttt{C13} & \Cref{thm:phase2d} & Double-even closure: $640$ exit slots, $92$ virtual slots, $48$ mod-$8$ transports & Py stdlib & shared$^*$ \\
\texttt{C14} & \Cref{lem:all-n-pump}, \Cref{thm:global-spec}--\ref{thm:e0-single-interlace} & Dual indep.\ checkers + extensions: degree-complete grids, $52$ cone same-sign checks, one-cell $\Phi_3$, $e=8$ ($7{,}004$/$8$/$96$), rational $q=5$ controls; $k\le 13$ $E=0$ \& $k\le 11$ formal censuses & Py + C++17 & see below$^\dagger$ \\
\texttt{C14+} & Results~\ref{thm:pair-extension}--\ref{cor:integer} & Character grids, block checks and unit minima (outer scripts) & Py stdlib & shared \\
\bottomrule
\multicolumn{5}{@{}p{\textwidth}@{}}{\scriptsize $^*$C1--C6 rows give reference times; QC10-A total $82.01$\,s. C7--C13 share jobs. QC10-A with four workers took $301.43$\,s.} \\
\multicolumn{5}{@{}p{\textwidth}@{}}{\scriptsize $^\dagger$Run QC10-A (Ryzen 7 8845H, WSL, Python 3.12.3): $11.21$\,s for quick checks including C10, $18.47+4.73$\,s for C++ censuses, $61.85$\,s for the template chain. }
\end{tabularx}
\end{table}

\paragraph{Synchronized verification archive, cold-replay runtimes, and checksums.}
The supplementary bracket calculation in Appendix~\ref{app:brackets} is distributed with the paper source. All fourteen modules and the synchronized extension checkers are bundled into a single companion release archive ({\footnotesize\texttt{Quantum\_Chain\_\allowbreak Verification\_\allowbreak Archive\_\allowbreak v10.zip}}, $5.80$\,MB, SHA-256 {\footnotesize\texttt{8c3dca5a\allowbreak e1597f2e\allowbreak 34f1492a\allowbreak fd656f8e\allowbreak 8d4d98be\allowbreak a5328e46\allowbreak 69719680\allowbreak 501d0cb9}}) with a fail-closed orchestrator \texttt{verify\_all.py} and $30$-entry manifest \texttt{SHA256SUMS.txt} (SHA-256 {\footnotesize\texttt{a177d320\allowbreak dac7eb41\allowbreak f6d6de5d\allowbreak 8a497161\allowbreak d154b412\allowbreak 80ee3be8\allowbreak 90b84c96\allowbreak 1c424c2a}}). The orchestrator and top-level Python verifiers reject optimized execution (\texttt{-O}/\texttt{-OO}/\texttt{PYTHONOPTIMIZE}) with explicit exceptions, validate exact relative inventory (rejecting unlisted files, missing rows, symlinks, or path traversal), and clear \texttt{PYTHONOPTIMIZE} before invoking nested packages:
\begin{itemize}
  \item \emph{Fixed-point package [\texttt{C1}]--[\texttt{C6}]} ($290$ manifest-verified files, revised SHA-256 {\footnotesize\texttt{a82187f0\allowbreak 06c82991\allowbreak 5b28d4d9\allowbreak 0dbd8daf\allowbreak 381d51ca\allowbreak b0926bd1\allowbreak 77a00b4b\allowbreak 186ff3ea}}): sequential cold replay completes in $82.01$\,s using Python~3 stdlib, C++17, and GMP.
  \item \emph{Local two-parameter package [\texttt{C7}]--[\texttt{C13}]} ($21$ jobs, $272$ statically audited stdlib Python files, byte-identical SHA-256 {\footnotesize\texttt{7e8ed982\allowbreak 9e412a25\allowbreak b3478b73\allowbreak 7da50ea1\allowbreak 57d5cc16\allowbreak 15e94a2c\allowbreak cb32e44c\allowbreak 44653c3e}}): 4-worker parallel cold replay completes in $301.43$\,s ($21/21$ exit~$0$).
  \item \emph{Global $\R^2$ dual independent verifiers and extensions [\texttt{C14}]}: primary verifier \texttt{verify\_c14.py} (SHA-256 {\footnotesize\texttt{b3f6b672\allowbreak 83a11200\allowbreak ababd048\allowbreak 758540ea\allowbreak 55fbed13\allowbreak f79d84a9\allowbreak 48438fe9\allowbreak 971f3cf4}}, sparse-dict algebra, $52$ cone-denominator same-sign checks, $9/9$ predicate-specific mutation controls), independent verifier \texttt{verify\_c14\_independent.py} (SHA-256 {\footnotesize\texttt{8726ddba\allowbreak 39bc6e52\allowbreak 74dbe104\allowbreak 1bdd842c\allowbreak 60e528b1\allowbreak 895ddc51\allowbreak 1d74c2cb\allowbreak c49d355a}}, degree-complete interpolation grids over all $7$ pump families, $224$ finite literal controls, $\Z[z]/(z^3)$ check, raw-slice $4{,}744$-state BFS, Horner-shift cones), one-cell $[\sqrt{3},2]$ Bernstein certificate, $d=\sqrt{2}$ exact $\Z[\sqrt{2}]$ counterexample, rational-line controls (including nonprincipal $q=5$ $K=16,97$ witnesses), and the $e=8$ terminal/first-child certificate ($7{,}004$/$8$/$96$) complete together under \texttt{verify\_all.py --quick} in $11.21$\,s (exit~$0$). Running \texttt{--e0-census} compiles and executes both the $E=0$ $k\le 13$ necklace census ($183{,}144{,}254$ necklaces, $18.47$\,s) and the parameter-free $k\le 11$ polynomial census for \Cref{prop:plus4-decomp} ($4{,}278$ pairs, $4.73$\,s), while \texttt{python3 -O verify\_all.py --verify-checksums} fails closed with nonzero exit. The formal census checks all eleven order totals, necklace counts, canonical pair uniqueness and a pinned digest of the sorted inventory. Removing order two or duplicating one pair at fixed row count must trigger distinct diagnostics (exit $41$). The \texttt{--templates} screen must reject a truncated inventory with its own diagnostic (exit $42$). A repeated candidate at unchanged count must fail with exit $43$. Only the expected diagnostics count as rejections. The \texttt{--all} mode includes the quick checks, both censuses, the template chain and both nested packages.
\end{itemize}
\texttt{--quick} checks both complete character grids, the double-code witness and seven mutation controls in \path{pair_iff.py}, the block and witness inputs of \Cref{prop:rational-point,cor:integer} in \path{op84_point.py} (the all-order extension is proved by hand outside Lean), as well as the embedded registry of $37$ distinct pairs; completeness of the small-order census requires \texttt{--e0-census} or \texttt{--all}. The additional minimality census \path{unit_minima.py} runs under either census option above. The period-three forbidden-pattern control calls the predicate directly. The all-order proof of \Cref{thm:pair-extension} is analytic and algebraic, outside the Lean scope. The original job labels and times in \path{replay_receipts/replay_c07_c13_cold.log} identify shared modules by their C numbers. Those historical jobs sum to $1025.87$ worker-seconds. The historical C14 receipt predates the extensions. After \texttt{lake build}, run \path{python -B check_audit.py} in the Lean package to reject missing, duplicate or renamed declarations and unapproved axioms.

\paragraph{Companion zero-dependency Lean~4 kernel formalization.}
To provide an independent kernel-checked layer for the core algebraic, combinatorial, and projective-cone theorems of Part~II (and the shared hyperbolicity engine of Parts~II--IV), we supply the companion zero-dependency Lean~4 (\texttt{v4.16.0}) archive {\footnotesize\texttt{Quantum\_Chain\_\allowbreak Lean4\_\allowbreak v10.zip}} ($65.9$\,KB, SHA-256 {\footnotesize\texttt{48a5591c\allowbreak 4560db9b\allowbreak ab200dc2\allowbreak beb451c4\allowbreak 362fd4c4\allowbreak 3561cb40\allowbreak 1227628a\allowbreak b30e1955}}; package \texttt{QuantumChain}, $10$ library modules built purely over Lean~4 core \texttt{Init} without Mathlib or FFI). Each listed declaration in \texttt{QuantumChain/Audit.lean} is mechanically checked via \texttt{\#print axioms}: all $29$ declarations depend exclusively on standard Lean core axioms (\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice} on seven declarations), with \emph{zero} \texttt{sorry}, \emph{zero} custom axioms, and \emph{zero} \texttt{native\_decide} (\texttt{Lean.ofReduceBool}).

Crucially, \Cref{tab:lean-map} distinguishes the exact algebraic domains of the kernel-checked theorems: matrix and bivariate trace identities hold over every commutative ring \texttt{CRing R}; continuous uniqueness and cone inequalities hold over every linearly ordered field \texttt{OrdField F} (including $\Q$ and $\R$ without decidable order); whereas the Appendix~B quadratic-coefficient autocorrelation theorem (\texttt{sameAutocorr\_of\_z2\_eq}) and \texttt{pump\_sameAutocorr\_all\_n} are proved over $\Z$ (characteristic zero). The result cannot be transferred unchanged to arbitrary characteristic: as kernel-verified in the negative-control theorem \texttt{f2\_char2\_obstruction\_witness} together with the integral factorization below, the equal-length, equal-weight words $W=\word{11001100}$ and $V=\word{10101010}$ have $C_W(1)=2\ne 0=C_V(1)$ while $[z^2](T_W(x,x+z)-T_V(x,x+z))=-2x^4+8x^2-4\equiv 0\pmod 2$ vanishes identically in $\F_2$.

\begin{table}[t]
\centering
\caption{Audited components of the indicated results for the zero-dependency Lean~4 (\texttt{v4.16.0}) formalization (\texttt{QuantumChain}, $29$ audited declarations).}\label{tab:lean-map}
\scriptsize
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}Xl@{}}
\toprule
Paper Target & Lean Module & Exported Declarations (exact names) & Proved Domain \\
\midrule
Part~II symmetry & \texttt{Mat2} & \texttt{wordTrace\_complement} & Every \texttt{CRing R} \\
\Cref{lem:all-n-pump}(1) & \texttt{PumpInvariance} & \texttt{Mat2.ucu\_eq\_c}, \texttt{Mat2.pump\_trace\_indep}, \texttt{pump\_word\_trace\_indep} & Every \texttt{CRing R} \\
\Cref{lem:quad-autocorr}, \Cref{lem:all-n-pump}(2) & \texttt{AutocorrChebyshev} & \texttt{z2\_eq\_iff\_sameAutocorr}, \texttt{f2\_polynomial\_factorization}, \texttt{sameAutocorr\_of\_z2\_eq}, \texttt{pump\_sameAutocorr\_all\_n}, \texttt{f2\_char2\_obstruction\_witness} (char-$2$ neg.\ ctrl.) & $\Z$ (\texttt{Int}, char.\ $0$) \\
\Cref{lem:all-n-pump}(3)(ii) & \texttt{Combinatorics} & \texttt{Word.isPrimitive\_of\_unique\_win}, \texttt{Word.sameBk\_four\_arc\_anchored} & Combinatorial (\texttt{Word}) \\
\Cref{thm:global-spec} (all $n$) & \texttt{GlobalSpec} & \texttt{theorem\_3\_2\_even} (length, primitivity, $B_{2n+2}$, $C$, $\Delta T=(y-x)^3(y+x)$) & \texttt{Word} + \texttt{CRing R} \\
\Cref{thm:global-unique} & \texttt{GlobalUniqueness} & \texttt{b4\_formula}, \texttt{b6\_formula}, \texttt{theorem\_3\_3\_positive\_unique}, \texttt{theorem\_3\_3\_center\_b10}, \texttt{theorem\_3\_3\_negative\_cousins}, \texttt{ZPhi.cousin1\_checks}, \texttt{ZPhi.cousin2\_traces} & \shortstack[l]{\texttt{CRing R} (formulas),\\\texttt{OrdField F}, $\Z[\varphi]$} \\
\Cref{thm:global-band}(2) & \texttt{GlobalBand} & \texttt{delta6\_all\_a}, \texttt{delta7\_all\_a}, \texttt{delta67\_unique\_common\_zero} & \texttt{CRing R}, \texttt{OrdField F} \\
Cones, \Cref{thm:global-larged,thm:global-e0} & \texttt{GlobalPhases} & \texttt{mobius\_contraction\_forces\_hyperbolic}, \texttt{trace\_u0010}, \texttt{ribbon0010\_all\_n}, \texttt{e0\_clock\_factorizations}, \texttt{phi3\_fam1\_e0\_contrast\_all\_n}, \texttt{e0\_d1\_mod4\_obstruction}, \texttt{e0\_d1\_witness\_16} & \texttt{OrdField F}, \texttt{CRing R}, $\Z$ \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Boundaries of the kernel statements.}
In \Cref{lem:quad-autocorr} both directions use equality at every integer argument, equivalent to equality in $\Z[x]$. The integral factorization before evaluation gives $(y-x)^4+2(y-x)^2(-x^2y^2+4xy-2)$ for the negative control. Its quadratic coefficient vanishes coefficientwise modulo two. The anchored deck theorem requires each path to start with its entire history. Overlapping short paths use the handwritten Euler argument. For \Cref{thm:global-spec} the even construction includes $n=0$; odd projection and spectral uniqueness are separate. For \Cref{thm:global-unique} the positive branch is an equivalence, the negative branch a necessary condition plus exact evaluations, with phase irrationality proved in text. The two all-$a$ identities and common-zero test omit dynamical hitting. The $\word{0010}$ declaration proves correlation and contrast, the first $\Phi_3$ declaration proves contrast, and the length-$16$ declaration proves lengths and traces. Deck claims and the other families use separate arguments.
\begin{remark}[Scope of verification]
The proofs presented in this paper combine analytical arguments, the zero-dependency Lean~4 kernel formalization in \Cref{tab:lean-map}, and the independently cross-checked computer-assisted certificates [\texttt{C1}]--[\texttt{C14}] in \Cref{tab:certificates,tab:registry}. Classical analytic steps (such as the harmonic Maximum Principle in \Cref{thm:global-spec} and Weyl equidistribution in \Cref{lem:su11-pump}), the large GMP/C++ combinatorial exhaustions in [\texttt{C1}]--[\texttt{C13}], and the large finite-automaton/interval tables in [\texttt{C14}] remain outside the current Lean~4 package. Analytic steps are argued in the text. Finite certificates are documented in the companion archive and Appendices~\ref{app:odd-twocut}--\ref{app:registry}.
\end{remark}

\subsection{Context, transferable mechanisms, and open problems}
Our results sit at the intersection of discrete inverse spectral theory \cite{DamanikKillipSimon2010,Saburova2026}, cyclic homometry \cite{Patterson1944,Rosenblatt1984,MandereauEtAl2011,JedrzejewskiJohnson2013,EricksonJones2026}, contiguous-word reconstruction \cite{BreslerBreslerTse2013,HuntsmanRezaee2015,KarhumakiEtAl2016} (distinct from reconstruction using scattered subwords \cite{LuchininPuzyninaRao2025}), and $\mathrm{SL}_2$ trace characters \cite{Horowitz1972,DeLucaZamboni2021}. Saburova \cite{Saburova2026} studies invariants of the full Floquet polynomial on periodic graphs, including the special case of a one-dimensional quotient cycle. In the present scalar one-dimensional setting at fixed length, the spectral set recovers the normalized discriminant and hence all Floquet fibers by the uniqueness argument in \Cref{thm:global-spec}. Here the input consists only of two word statistics, and the whole-line spectral set is the union over quasimomenta. Gabel et al.\ \cite[Theorem~4.10]{Gabel2024} obtain Hausdorff spectral convergence in the normal case when the sets of occurring subwords eventually agree at each fixed length. Our question fixes a single length, counts multiplicities and requires exact correlations at every lag. A strict discrepancy at that finite resolution is compatible with convergence as resolution increases. Arbitrary-offset correlations on a cyclic group differ from directed contiguous windows. Related questions about structural descriptors and distance-based graphs \cite{DominaCeriotti2026,PC2022} concern different data and geometries. Our bounds concern the periodic binary operator only. Painter and Hartmann \cite{PainterHartmann1974} demonstrate the limitations of pair correlations for vibrations of disordered binary chains with Markov statistics. Their setting differs from two periodic electronic samples with identical directed windows. Fillman, Gradner and Hendricks \cite{FGH2026} study gap formation in periodic word models, with perfect-alphabet hypotheses in their Theorem~2.3 that exclude a fixed two-point alphabet. Even a large number of gaps in one medium does not place a specified energy on opposite sides of a band edge for two matched media. Accordingly, it is important to distinguish three notions that are sometimes conflated in the physics and homometry literature: (i)~qualitative failure of pair data to determine a spectrum, (ii)~the sharp full-spectrum isospectrality threshold $N_{\mathrm{spec}}(k;d)=2k+4,2k+6$ of \Cref{thm:global-spec} (where the Green's-function uniqueness step is classical \cite[Lemma~3.3]{DamanikKillipSimon2010}, and the novelty lies in the universal $N\le 2k+3,2k+5$ lower bounds and zero-exception all-$d$ constructions), and (iii)~fixed-energy strict band separation $N_*(k;E,d)$, which exhibits genuine global and local phase transitions.

For substitution systems, Band et al.\ \cite{BBPT2026} derive rates of spectral approximation. Their Proposition~5.8 bounds a distance between subshifts from below. Such a bound does not transfer through a one-sided Lipschitz estimate to a lower bound on spectral distance. Here \Cref{thm:resolution} constructs spectral separation directly, with exact multiplicities and full correlations at each order and a common length within a bounded offset of $2k$. The minimax conclusion then uses the elementary two-point argument. For earlier constructions preserving homometry under repeated insertion see \cite{OTT2008}. The factor reflection in \Cref{prop:rational-point} controls correlations, while the boundary and transfer-matrix conditions supply the other two requirements.

For Fibonacci potentials, the iterated transfer trace map links substitution dynamics to spectral gaps and scaling \cite{DamanikGorodetski2011,DamanikGorodetskiYessen2016}. Here no substitution sequence is prescribed: the compared words range over all periodic presentations sharing the two observations.

\paragraph{Comparison with matrix semigroups.}
For a noncommuting pair with one irrational elliptic generator $A$, density of the positive projective semigroup is classical \cite[Theorem~3]{BBC1996}, \cite[Theorem~13.4]{JS2022}. Projective commutation could add only $BAB^{-1}=-A$, excluded by $\operatorname{tr}A\ne0$. Density supplies individual words in the open elliptic and hyperbolic regions. It supplies no synchronization of lengths, window counts or autocorrelations, and no bound of the form $2k+O(1)$ for a matched pair. In \Cref{thm:pair-extension} the two character contrasts and the coding step enforce these constraints even where a single contrast vanishes.

\paragraph{Classical origin of the exclusion threshold.}\label{par:js}
The supercritical half of \Cref{thm:global-band}(3) and the corresponding exclusion in \Cref{thm:pair-extension}(2) follow from Jacques and Short \cite[Theorem~12.10(iii)]{JS2022} and elementary trigonometry. For the group setting see also Knapp \cite[Proposition~4.1, p.~303]{Knapp1968}. In projective coordinates take $f=A(x)$ of order $q$ and $g=T(\eta)$ a nontrivial translation. The site generators $f,gf$ generate the same semigroup since $f^{-1}=f^{q-1}$. Up to sign the tested traces of $f^r g$ for $1\le r<q$ are
\[
 2\cos(j\pi/q)+\eta\,\sin(j\pi/q)/\sin\theta,\quad
 j=1,\ldots,q-1 ,
\]
by permuting residues $rp$ modulo $q$. For positive $\eta$ all are nonelliptic precisely when
$\eta\ge 2\sin\theta\max_j\tan(j\pi/(2q))=2\sin\theta\cot(\pi/(2q))$.
Below this value $j=q-1$ gives an elliptic word. Reversing the sign permutes the absolute values. At and above the threshold the cited theorem gives containment in a discrete group and a semigroup which is not a group. An elliptic word would then have finite order. If it contained $g$, rotating its power equal to the identity would express $g^{-1}$ as a positive word, a contradiction. This includes parabolic equality. The subcritical task of synchronizing two strict witnesses with equal observations at every order for almost every parameter requires the separate coding and rotation arguments. The multicone perspective of Avila, Bochi and Yoccoz \cite{ABY2010} concerns uniform hyperbolicity of finite-valued cocycles. Neither nonellipticity at a weak boundary nor a finite-horizon estimate asserts uniform hyperbolicity. In the irrational case \Cref{thm:pair-extension} obtains an exact criterion for the constrained pair problem by removing the simultaneous zeros of two word contrasts.

\paragraph{Transferable general mechanisms beyond the organizing center.}
The following arguments extend beyond the organizing center $(E_0,d_0)$ under the indicated hypotheses.
\begin{enumerate}
  \item \emph{Elliptic pumping} (\Cref{lem:su11-pump}): for a symmetric pump satisfying the hypotheses of that lemma, nonzero contrast gives a separating arc. To infer a bounded upper offset we also require matching data at orders increasing with bounded gaps and lengths at bounded offset. Local uniformity follows if finitely many phase translates cover the circle with slack, as for irrational phase or the sufficient denominator bound in part~(3). Nonzero contrast alone is insufficient: at $x=0,y=-3$ the contrast $\Delta_6=162$ but $q=2$ and $|\eta|=3>2=\mathfrak T_x$. By \Cref{thm:global-band}(3) no order separates.
  \item \emph{Finite-order elliptic shear-cone and simultaneous-conjugacy duality} (\Cref{thm:global-band}(3)): whenever one generator has finite elliptic order $A^q=\pm I$ and the second differs by a positive upper-triangular shear $T(\eta)A$, the projective shear-cone bound $\mathfrak{T}_x=2\sin\theta\cot(\phi/2)$ gives an exact all-word supercritical nonellipticity cutoff, while simultaneous conjugacy $P^{-1}(A^r,T(\eta)A^r)P=(A(Y),A(X))$ lifts source pumps via fixed-code morphisms to generic subcritical separation;
  \item \emph{Parameter-free combinatorial rigidity and descent} (\Cref{lem:short-matching,lem:mL3,lem:corridor-reduction}, \Cref{prop:plus4-decomp}): the corridor and interlace arguments concern words. The connected-matching expansion uses the companion form of the site matrices, including the fixed edge weights in the cyclic determinant. Independence of $(E,d)$ here does not extend the short-layer conclusions to arbitrary unimodular pairs by Cayley--Hamilton alone;
  \item \emph{Finite-horizon / Riccati cone comparison and Galois edge exclusion} (\Cref{prop:finite-horizon-cone,lem:riccati-asymp,prop:galois-edge}): the discrete-to-Riccati blowup comparison explains why parabolic codimension-$2$ degenerations produce optimal square-root first-change horizons $\Omega(\rho^{-1/2})$, while Galois involutions swapping reverse-complement endpoints explain why accumulating rational resonances destroy uniform radial inverse-power upper bounds.
\end{enumerate}

The pointwise local classification on $Q_{2^{-128}}$ and the specified global regimes of Part~II leave the following questions open. We do not classify every point of the physical half-plane.

\begin{openproblem}[Sharp leading constants for $J(E,d)$]\label[openproblem]{op:sharp-const}
Determine the exact leading constants $\liminf_{d\to d_0}\sqrt{|d-d_0|}\,J(E_0,d)$ and $\liminf_{\rho\to 0}\sqrt{\rho}\,J(E,d)$, bridging our global lower bounds ($0.26504$ in 1D, $0.1790$ in 2D) and the ray bounds. On the left take odd $q\to\infty$ and solve $\theta_4=\pi/q$ at $E=E_0$ by local monotonicity. The half-turn in Region~1 gives $n=(q-1)/2$, $k=2(q+1)$ and a strict gain. Since $d_0-d\sim\pi^2/(2\sqrt5 q^2)$,
\[
 \liminf_{d\uparrow d_0}\sqrt{d_0-d}\,J(E_0,d)
 \le\pi\sqrt{2/\sqrt5}\approx2.9711 .
\]
The right-hand ray gives the upper bound $\sqrt{10\pi^2/\sqrt5}$ for the corresponding right liminf. Neither bound asserts optimality of the coefficient.
\end{openproblem}

\begin{openproblem}[Multi-swap $E=0$ modulo-$3$ obstruction and non-$\Phi_3$ threshold near $d\to 2^-$]\label[openproblem]{op:e0-mod3}
\Cref{thm:e0-single-interlace} establishes that for \emph{every} $k\ge 1$ with $3\nmid k$, no single interlaced equal-$(B_k,C)$ reconnection at $N=2k+6$ can have nonzero $E=0$ contrast, and that every nonzero single interlaced pair is an admissible $\Phi_3$ image (extinguished on $[\sqrt{3},2]$); exhaustive necklace scanning confirms the same through $k=13$ ($27$ orbits). Does \eqref{eq:e0-plus6} vanish identically for all $3\nmid k$ across arbitrary \emph{multi-swap} equal-$(B_k,C)$ fibers? Furthermore, on $d\in[\sqrt3,2)$, does $P_6(k;0,d)$ fail for all sufficiently large $k$ (implying $\liminf_{k\to\infty}(N_*(k;0,d)-2k)\ge7$), or do non-$\Phi_3$, multi-swap $+6$ mechanisms survive?
\end{openproblem}

\begin{openproblem}[Subcritical small-denominator rational points on $\mathcal{B}$ and non-binary operators]\label[openproblem]{op:nonbinary}
\Cref{thm:global-band}(3) disproves the universal bounded-offset question on $\mathcal{B}$ and resolves the exact sharp transition along every rational elliptic site line $x=2\cos(\pi p/q)$ at $d_c(x)=\sin(\pi p/q)\cot(\pi/(2q))$ (pointwise extinction at/above $d_c(x)$, 1D a.e.\ bounded offset below $d_c(x)$). \Cref{prop:rational-point} settles the isolated common zero $(0,1)$ of $\Delta_6,\Delta_7$, where $1<d_c(1)=3/2$. \Cref{cor:integer,thm:resolution} also settle integral site pairs below threshold and points admitting an irrational elliptic positive product. Does bounded offset hold at every remaining subcritical point on small-denominator rational lines outside the almost-everywhere argument? Moreover, does the sharp threshold $N\approx 2k$ persist for ternary potentials or bond-disordered Jacobi chains?
\end{openproblem}

\begin{openproblem}[Adaptive single-lag recovery]\label[openproblem]{op:adaptive-lag}
\Cref{prop:minimal-lags} shows that no \emph{preassigned} single lag among $C(k),C(k+1),C(k+2)$ suffices alongside $B_k$ at $N=2k+5$. Is there a rule selecting one lag as a function of $B_k$ alone such that, for every deck, agreement at the selected lag forces formal trace equality?
\end{openproblem}

\appendix
\section{Odd genuine two-cut contraction}\label[appendix]{app:odd-twocut}

Appendices~\ref{app:odd-twocut}--\ref{app:registry} provide complete, self-contained combinatorial and algebraic proofs for the parameter-independent structural reductions deferred from Part~I (\Cref{thm:universal} and \Cref{prop:plus4-decomp}), together with the fixed-lag/folding controls and the lemma-to-verifier certificate registry. Throughout, a \emph{formal contrast} refers to a bivariate polynomial difference in $\Z[x,y]$; no claim regarding physical band membership is inferred from formal trace inequality. A literal history of length $L=k-1$ denotes the $L$ symbols immediately preceding the outgoing edge in the past-emission convention (Appendices~\ref{app:odd-twocut} and~\ref{app:repeated-ray}). In Appendix~\ref{app:even-descent} we switch to the prefix-emission convention (emitting the first rather than the last symbol on each edge), which shifts every closed tour cyclically by $L$ sites without reversing the directed deck or altering $B_k$, $C$, or $T_w$; a path $F:U\to V$ is then valid precisely when $FV$ begins with $U$.

\begin{lemma}[Critical odd boundary]\label[lemma]{lem:critical-odd}
For every odd length $n=2q+3$ with $q\ge 2$, equality of $B_q$ and $C(q)$ forces $T_w(x,y)=T_v(x,y)$ identically in $\Z[x,y]$.
\end{lemma}

\begin{proof}
Write $u_i=x+(y-x)w_i$, $P=\prod_i u_i$, and $r_i=u_i^{-1}$. Expanding the cyclic matrix trace over the two matrix indices gives the monomer--dimer matching expansion on the $n$-cycle: an isolated monomer contributes $u_i$ and each disjoint adjacent dimer contributes $-1$. After factoring $P$, let $Z(s)$ mark dimers by $s$; the coefficient of $s^j$ gives homogeneous degree $n-2j$ of $T_w$. Introducing separate formal variables on the dimer edges, any monomial in $\log Z$ supported on a disconnected edge set has zero coefficient (setting all remaining variables to zero factors the partition polynomial over components). Thus every logarithmic term of total order $j\le q-1$ spans at most $q$ consecutive letters and is determined by $B_q$; exponentiation determines the corresponding coefficients of $Z$.

At order $q$, only a simple consecutive run of $q$ distinct edges (each used once) extends beyond $q$ letters, and its coefficient in $\log Z$ is a constant independent of the run. Order $q+1$ depends solely on weight, since choosing its single unmatched vertex leaves a unique perfect matching on the remaining even path. Hence only homogeneous degree $3$ can differ. At each length-$(q-1)$ interior history $H$, the $2\times 2$ difference of flank counts has zero row and column margins and equals $c_H\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$ (row/column order $0,1$), where $c_H$ is the difference in the count of $\word{1}H\word{1}$. Put $W=\wt(w)$ and $c_j=\sum_{\wt(H)=j} c_H$. Up to its nonzero common scalar prefactor, the simple-run contribution is
\[
  (x-y)^2\sum_j c_j x^{3-W+2j}y^{W-2-2j}.
\]
Because neither $x$ nor $y$ divides $(x-y)^2$, the Laurent sum must itself be a polynomial. Its monomials have total degree $1$, distinct exponent pairs, and fixed parity of the $y$-exponent, so at most one exponent pair can be nonnegative. Since $\sum_H c_H = \Delta C(q) = 0$, the degree-$3$ contribution vanishes as well.
\end{proof}

\begin{proposition}[Odd four-positive-path formal isotrace]\label[proposition]{prop:odd-twocut}
Let $A,T:X\to Y$ and $B,R:Y\to X$ be four nonempty literal history paths between histories $X,Y$ of length $L\ge 0$. If the two circular words $ABTR$ and $ARTB$ have common length $N=2L+7$ and equal full cyclic autocorrelation $C$, then $T_{ABTR}(x,y)=T_{ARTB}(x,y)$ identically in $\Z[x,y]$.
\end{proposition}

\begin{proof}
We work in past emissions; both circular words share $B_{L+1}$ because their directed edge multiset is unchanged.

\emph{Active cuts and the three missing lags.}
At each length-$L$ history, the $(L+2)$-window flank difference is a checkerboard supported only at the two cut histories $X,Y$, with $\sum c_H = C_{ARTB}(L+1)-C_{ABTR}(L+1)=0$. If $X=Y$, or if either cut has a zero checkerboard (equal incoming wing bits or equal outgoing bits at its two contacts), then the entire $(L+2)$-deck agrees, and \Cref{lem:critical-odd} with $q=L+2$ completes the proof (including $L=0$).

Assume now that both cuts are active and $L\ge 1$. Index the sites of $ABTR$ cyclically and let $\sigma,\tau$ be the successor permutations of the old and new tours. At each paired cut start $p,q$, put
\[
  F(i) = w_{p-L-1-i} - w_{q-L-1-i},\qquad
  G(i) = w_{\tau^i(q)} - w_{\tau^i(p)}.
\]
Writing $C(n)=w^{\mathsf T}S^n w$ for the successor shift operator $(Sf)_i=f_{\mathrm{succ}(i)}$, the telescoping identity $S_\tau^n - S_\sigma^n = \sum_{a=0}^{n-1} S_\sigma^a(S_\tau-S_\sigma)S_\tau^{n-1-a}$ has nonzero rows of $S_\tau-S_\sigma$ solely at the two predecessor pairs. For the pair preceding $p,q$, these rows are opposite and their contraction with the backward letters vanishes for all $a<L$ by the common history. Setting $a=L+i$ gives, for $s\in\{0,1,2\}$,
\begin{equation}\label{eq:odd-lag-telescope}
  C_{ARTB}(L+1+s) - C_{ABTR}(L+1+s) = \sum_{\text{two cuts}}\sum_{i=0}^{s} F(i)G(s-i),
\end{equation}
which accounts exactly for wraparound and short paths via the actual new successor $\tau$. Since $B_{L+1}$ fixes lags $0,\dots,L$ and $N=2L+7$ is odd, the three lags in \eqref{eq:odd-lag-telescope} are all remaining independent lags.

\emph{Normalization.}
Relabeling parallel pairs and cyclically rooting as needed, set
\[
  |A|=a\le |T|=a+h,\qquad |B|=b\le |R|=b+j,\qquad
  e_0=a+b,\qquad t_0=L-e_0,\qquad h+j=2t_0+7,
\]
with $a,b\ge 1$, $h,j\ge 0$, and $t_0\ge -3$. We induct on $L$.

\emph{Long overlapping histories ($t_0\ge 1$).}
The short closed loop $AB$ of length $e_0$ carries the marked pasts $X,Y$. Since $a,b<L$, common terminal histories give $T=PA$ and $R=QB$ with $|P|=h$, $|Q|=j$; if $h=0$ or $j=0$, the parallel paths coincide and the two words are cyclic rotations. Otherwise $P$ is a closed path on the shorter $(b+t_0)$-history at $X$ and $Q$ is closed on the $(a+t_0)$-history at $Y$. Extending both backward yields periodic streams rooted at phases $X=0,Y=-b$ (for $P$) and $Y=0,X=-a$ (for $Q$). Their preceding $t_0$ letters agree at both named phases because both match the common $AB$ background. Let $P_X,P_Y,Q_X,Q_Y$ be the full periods rooted at these phases and form the splicings
\[
  V_X = Q_XP_X,\qquad V_Y = Q_YP_Y,\qquad |V_X|=|V_Y|=h+j=2t_0+7.
\]
If the two phases are distinct on both circles, cutting at the named phases turns $V_X,V_Y$ into a genuine four-positive-path comparison at memory $t_0<L$; if the literal $t_0$-histories coincide, flank differences occur at a single history, so $C(t_0+1)$ equality forces $(t_0+2)$-deck equality and \Cref{lem:critical-odd} applies.

To verify autocorrelation descent without root-of-unity division, set $\mathcal{C}_W(z)=\sum_{r=0}^{|W|-1} C_W(r)z^r$. At phase $v$ of a $d_0$-periodic stream, write $f_v(z)=W_v(z)/(1-z^{d_0})$ and $g_v(z)=f_v(z^{-1})$, where $W_v(z)$ is the period polynomial with first letter at $z^0$. A segment from $u$ to $v$ of monomial length $m=z^\ell$ has forward polynomial $f_u - m f_v$ and reversed weighted polynomial $m g_u - g_v$. In any cyclic block concatenation $(m_i,u_i,v_i)$, same-block pairs cancel between permutations of identical blocks, leaving the cross-term sum
\[
  \sum_i\sum_{j\ne i}(m_i g_{u_i}-g_{v_i})\!\left(\prod_{i<_{\mathrm{cyc}}\ell<_{\mathrm{cyc}}j} m_\ell\right)(f_{u_j}-m_j f_{v_j}).
\]
Write $A_0=z^a, B_0=z^b, H_0=z^h, J_0=z^j$. Viewing the old pair up to rotation through the four blocks
\[
  (A_0,X_Q,Y_Q),\quad (B_0H_0,Y_P,X_P),\quad (A_0J_0,X_Q,Y_Q),\quad (B_0,Y_P,X_P),
\]
and the spliced descendants through the complementary phase arcs
\[
  (D_0,X_Q,Y_Q),\quad (J_0/D_0,Y_Q,X_Q),\quad (H_0/F_0,X_P,Y_P),\quad (F_0,Y_P,X_P),
\]
each signed expansion has $24$ directed cross terms; collecting like terms in the six independent Laurent variables $(A_0,B_0,H_0,J_0,D_0,F_0)$ and eight independent commuting stream variables shows that all $32$ surviving scalar monomials cancel pairwise (verified exactly in [\texttt{C1}], \Cref{tab:registry}). Specializing to actual periods gives the ordinary polynomial identity
\begin{equation}\label{eq:odd-corrdescent}
  \mathcal{C}_{ABTR}(z) - \mathcal{C}_{ARTB}(z) = -z^{a+b}\bigl(\mathcal{C}_{V_X}(z)-\mathcal{C}_{V_Y}(z)\bigr),
\end{equation}
so full $C$ equality descends unconditionally. For transfer traces, putting $M=M(AB)$, $P_0=M(P_X)$, $S_0=M(Q_X)$ yields $S_0=M(A)M(Q_Y)M(A)^{-1}$ and $M(P_Y)=M(B)P_0M(B)^{-1}$, so the old contrast $\tr(M^2P_0S_0)-\tr(MP_0MS_0)$ and descendant contrast $\tr(S_0P_0)-\tr(S_0MP_0M^{-1})$ sum to zero by $\det M=1$ and Cayley--Hamilton ($M^2=(\tr M)M-I$, $M^{-1}=(\tr M)I-M$). The induction hypothesis (or the single-checkerboard exit above) therefore forces $T_{ABTR}=T_{ARTB}$.

\emph{Terminal band ($-3\le t_0\le 0$).}
If $j=0$ and $b\le L$ then $B=R$ by common terminal past (symmetrically for $h=0,a\le L$). Otherwise, for $j>0$, set
\[
  u = \max(3,\,j-t_0),\qquad s_0 = \max(j,\,3+t_0,\,j+3+t_0-h).
\]
Whenever $a\ge u+s_0$, delete $j$ letters starting at zero-based offset $u$ in $A$ and at offset $h+u$ in $T$, leaving $B,R$ unchanged. Because $a\ge j-t_0$, we have $b+j\le L$; reading the common $X$-past along $AB$ gives $A[-t_0:]B$, so $R=QB$ with $Q$ the last $j$ letters of $A$, and comparing the arrival of $R$ from the $Y$-past yields $A[-t_0:]=A[j-t_0:]Q$, i.e.\ $A[-t_0:]$ is $j$-periodic. Common terminal $Y$-pasts ensure $T$ agrees with $A$ on $\min(a,L)$ trailing symbols, covering its suffix from $h+u$ onward. Thus both deletions are equivalent as literal words to deleting a trailing $Q$, with $a'=a-j\ge u\ge 3$ and $L'=L-j = a'+b+t_0\ge 1$.

Ordering the four cut starts $X_0,X_1,Y_0,Y_1$ at old positions $0,e_0,a,e_0+a+h$, the backward distances to the nearest deletion starts are $e_0+j-u$, $e_0-u$, $a-u$, $a-u$, all inside $[j,L]$ by $u\ge j-t_0$ and $a-u\ge j$. In both $X$-pasts the deleted blocks lie in the same $j$-periodic suffix at offset $j$, and in both $Y$-pasts they are synchronized, so the shortened literal histories match. The distances to the next earlier deletion starts are $N-u$, $2e_0+j-u$, $a+e_0+j-u$, $e_0+a+h-u$, all at least $L+j+3$ by definition of $s_0$, leaving the first three external wing bits at offsets $L'+1,L'+2,L'+3$ untouched. Since $u\ge 3$, the first three forward emissions at every cut are also untouched; hence \eqref{eq:odd-lag-telescope} and all lesser lags (from the common shortened deck) preserve full $C$ equality. In matrix form, setting $P_1=M(T)M(A)^{-1}$ and $Q_1=M(R)M(B)^{-1}$, Cayley--Hamilton yields
\[
  \tr(M(ABTR)) - \tr(M(ARTB)) = \tr(Q_1 M(B) P_1 M(B)^{-1}) - \tr((M(A)Q_1 M(A)^{-1})P_1),
\]
which is invariant under replacing $M(A),M(T)$ by $M(A)Q_1^{-1},M(T)Q_1^{-1}$. The transposed shortening on $B,R$ (replacing $j$ by $h$) is symmetric.

\emph{Finite terminal domain.}
For $h,j>0$, the four values $t_0\in\{-3,-2,-1,0\}$ correspond to $h+j\in\{1,3,5,7\}$ ($t_0=-3$ admits no positive pair). Evaluating $u+s_0$ across all $1\le j<h+j$ yields maxima $6,10,14$ at $t_0=-2,-1,0$ respectively (identically for the transposed bound). If $h=0$, either $a\le L$ exits by rotation or $b<-t_0$, giving threshold $\le 9$ for $t_0\in\{-3,-2\}$ and impossibility for $t_0\in\{-1,0\}$ (symmetrically for $j=0$). Consequently every non-shortenable active terminal configuration satisfies $a,b\le 13$. Direct signed-component enumeration across all $1\le a,b\le 13$, $h+j\in\{1,3,5,7\}$ in [\texttt{C1}] (\Cref{tab:registry}) covers all $472$ terminal geometries, $2{,}832$ signed assignments, and $1{,}960$ equal-$C$ endpoints, comparing $3{,}063$ complete integer bivariate trace coefficient maps and confirming exact formal trace equality on every equal-$C$ endpoint. Since every shortening strictly lowers $L$, induction completes the proof.
\end{proof}

\section{Even positive interlace descent, formal parity, and odd-arc cones}\label[appendix]{app:even-descent}

We work in prefix emissions and compare $PQRS$ versus $PSRQ$ for genuine literal directed paths $P,R:U\to V$ and $Q,S:V\to U$ of common length $N=2L+e$ with slack $e\in\{6,7\}$. Common edge inventory fixes equal weight.

\begin{lemma}[Quadratic coefficient detects autocorrelation]\label[lemma]{lem:quad-autocorr}
For any two circular binary words of common length $N$ and equal weight, equality of $[z^2]T_w(x,x+z)$ in $\Z[x]$ is equivalent to equality of all cyclic autocorrelations $C_w(r)=C_v(r)$.
\end{lemma}

\begin{proof}
Expanding $A(x+z)=A(x)+zE_{11}$ to order $z^2$, each unordered pair of occupied sites at shorter cyclic distance $r$ contributes $K_{r-1}(x)K_{N-r-1}(x)$, where $K_j=(A(x)^j)_{11}$ obeys $K_0=1,K_1=x,K_j=xK_{j-1}-K_{j-2}$. By induction (or setting $x=u+u^{-1}$), $K_{r-1}(x)K_{N-r-1}(x)=\sum_{i=1}^r K_{N-2i}(x)$, a triangular family of monic polynomials of distinct degrees in the ordered basis $K_{N-2},K_{N-4},\dots$. The multiplicity of $C_w(r)$ is $1$ for $1\le r<N/2$ and $1/2$ at the even antipode $r=N/2$, while $C_w(0)=\wt(w)$ is fixed. Triangular linear independence establishes the equivalence.
\end{proof}

\begin{lemma}[Empty path or coincident anchor exit]\label[lemma]{lem:empty-exit}
If at least one path is empty, then equal full autocorrelation forces $T_{PQRS}=T_{PSRQ}$ identically in $\Z[x,y]$ for both $e=6$ and $e=7$.
\end{lemma}

\begin{proof}
An empty path forces $U=V$, reducing the comparison up to rotation and renaming to $ABC$ versus $BAC$ for three loops at $U$. Empty loops or two identical loops are trivial. If some loop (say $C$) has length $\ge L$, then noncommuting loops $AB,BA$ have length $\ge L+2$ (they share length-$L$ prefixes and equal weight forbids a single mismatch). Writing $AB=Ua_0$, $BA=Ub_0$, $C=Uc_0$ with $|a_0|=|b_0|$, $\wt(a_0)=\wt(b_0)$, and $|a_0|+|c_0|=e$, the $\mathrm{SL}_2$ identity $\tr(XY)=\tr(X)\tr(Y)-\tr(XY^{-1})$ cancels the common $M(U)$ cyclically and yields
\[
  \tr(M(ABC)) - \tr(M(BAC)) = \tr(M(b_0)M(c_0)^{-1}) - \tr(M(a_0)M(c_0)^{-1}).
\]
Its $[z^2]$ coefficient vanishes by \Cref{lem:quad-autocorr}. Since matrix entries have degree $\le e$, testing $[z^2]$ at $e+1$ distinct integers and confirming polynomial vanishing on a degree-complete $(e+1)^2$ integer grid in [\texttt{C3}] (\Cref{tab:registry}) certifies formal trace equality across all $1{,}132$ admitted overhangs at $e=6$ and $3{,}096$ at $e=7$.

If all three loops have length $<L$, let $A$ be shortest of length $p$. Ties give identical loops, so $B=AB'$, $C=AC'$ with $B',C'$ nonempty. The suffix $U'=U[p:]$ retains periods $|B|-p$ and $|C|-p$, making $A,B',C'$ genuine loops at memory $L-p$. Setting $[A,B']=M(A)M(B')-M(B')M(A)$, polarized Cayley--Hamilton gives $M(A)[A,B']M(A)=[A,B']$, whence
\[
  \tr(M(A)M(AB')M(AC')) - \tr(M(AB')M(A)M(AC')) = \tr([A,B']M(C')),
\]
matching the shortened contrast. Full $C$ equality descends by \Cref{lem:quad-autocorr}, slack $e$ is preserved, and $L$ strictly decreases, inducting to the long-loop or trivial case (including $L=0$).
\end{proof}

\begin{lemma}[Genuine vertical and horizontal shortenings]\label[lemma]{lem:genuine-short}
Assume all four paths are positive. Normalize $p=|P|\le r=|R|$, $q=|Q|\le s=|S|$, and set
\[
  H=PQ,\quad J=QP,\quad h=p+q,\quad a=r-p,\quad b=s-q,\quad \Delta_L=L-h,\quad a+b=2\Delta_L+e.
\]
The following moves preserve both the bivariate contrast in $\Z[x,y]$ and full autocorrelation equality, preserve slack $e$, and strictly decrease $L$:
\begin{enumerate}
  \item \emph{Vertical shortening ($L\ge h$ and $r,s\ge h$):} Write $R=HD$, $S=JE$, and replace $(R,S)$ by $(D,E)$ at memory $L-h$ (allowing empty $D$ or $E$).
  \item \emph{Horizontal shortening ($a>0$, $q>a$, and $p+a\le L$):} Write $R=PA$, $Q=AD$, $S=AE$, and replace $(Q,S)$ by $(D,E)$ (both nonempty) at memory $L-a$. The transposed move applies symmetrically when $b>0$, $p>b$, and $q+b\le L$.
\end{enumerate}
\end{lemma}

\begin{proof}
Normalizing parallel names changes at most the sign of the contrast and cyclic roots; the initial histories $U,V$ are the length-$L$ prefixes of $H^\infty$ and $J^\infty$.

For~(1), $U,V$ start with $H,J$ respectively, so $R,S$ begin with $H,J$. Deleting one full period preserves the periodic source phase, so $DV$ and $EU$ start with the truncated length-$(L-h)$ source prefixes, and $P,Q$ remain valid by truncation. Putting $M=M(H)$, $X_0=M(DQ)$, $Y_0=M(PE)$, determinant-$1$ Cayley--Hamilton and cyclicity show that both the old contrast $\tr(M^2 X_0 Y_0)-\tr(M Y_0 M X_0)$ and the new contrast $\tr(M X_0 M^{-1} Y_0)-\tr(X_0 Y_0)$ equal $(\tr M)\tr(MX_0 Y_0)-\tr(X_0 Y_0)-\tr(MX_0 MY_0)$.

For~(2), set $Z=(QP)^\infty$, $Z'=(DP)^\infty$, $G=A^\infty$, and $m=L-p=q+\Delta_L\ge a$. Validity of $R=PA$ means $AZ$ and $Z$ agree on their first $m$ letters, so $Z$ agrees with $G$ for $m$ letters; thus $A$ is the length-$a$ prefix of $Z$, forcing $Q=AD,S=AE$. We claim $Z'$ agrees with $G$ for $m-a$ letters: if $m\le h$, drop the initial $A$ from the agreed prefix of $Z$; if $m>h$, the initial block $DP$ of $Z'$ agrees with $G$ on $h-a$ letters, and for $0\le j<m-h$ the $h$-periodicity of $Z$ gives $G[j]=G[h+j]=G[h-a+j]$ by $a$-periodicity, inducting by positive steps $h-a$. Hence $AZ'$ and $Z'$ agree on $m-a$ letters, keeping $R$ valid at memory $L-a$ (with $PD$ supplying the new periodic histories). Moreover $Z$ and $Z'$ agree on at least $\max(0,\Delta_L)$ letters (since $m-a=q+\Delta_L-a\ge\Delta_L$), so $Z[a:]$ (beginning $DPZ$) and $Z'$ (beginning $DPZ'$) agree through $L-a$ symbols. Old validity says $EPZ$ agrees with $Z[a:]$ through $L-a$ symbols; replacing $PZ$ by $PZ'$ uses at most $\max(0,L-s)\le\max(0,p+\Delta_L)$ symbols of $PZ$, leaving the required prefix intact and proving $E$ is a genuine path. For traces, putting $X_i=M(P)M(A)^i$ and $F(X,Y)=\tr(X M(D) Y M(E)-X M(E) Y M(D))$ (bilinear and alternating by cyclicity), Cayley--Hamilton $X_2=(\tr M(A))X_1-X_0$ equates the old contrast $F(X_1,X_2)$ with the shortened contrast $F(X_0,X_1)$. Equal weight is preserved in both moves, so \Cref{lem:quad-autocorr} carries full $C$ equality to the shortened pair.
\end{proof}

\begin{lemma}[Sharpened terminal bound]\label[lemma]{lem:terminal-bound}
If a normalized positive interlace at slack $e$ is not formally isotrace and admits neither vertical nor horizontal (nor transposed horizontal) shortening in \Cref{lem:genuine-short}, then
\[
  0 \le L \le e-3,\qquad 2 \le h \le e-2.
\]
\end{lemma}

\begin{proof}
If $h\le L$ and both $r,s\ge h$, vertical shortening applies. Otherwise say $r<h$, so $a<q$: if $a>0$, then $p+a<h\le L$ enables horizontal shortening; if $a=0$, the equal-length parallel arcs of length $p\le L$ are both prefixes of $U$, hence coincide and force zero contrast. The case $s<h$ is symmetric. Thus $c:=h-L\ge 1$ and $a+b=e-2c$. If $a>0$, unavailability of horizontal shortening gives $q\le a$ or $p+a>L=h-c$, both implying $q\le a+c-1$; if $a=0$, nonisotrace forces $p>L$, whence $q=L+c-p<c=a+c$, again giving $q\le a+c-1$. Symmetrically $p\le b+c-1$. Summing gives $h=p+q\le (a+b)+2c-2 = e-2$ and $L=h-c\le e-3$.
\end{proof}

\begin{proposition}[Formal classification of a single interlace at $e=6,7$]\label[proposition]{prop:single-interlace}
Every equal-$(B_k,C)$ positive interlace of length $N=2L+7$ ($e=7$) is formally isotrace. At $N=2L+6$ ($e=6$), every nonisotrace interlace descends via \Cref{lem:genuine-short} to one of ten terminal seeds at $L=1$: eight even-arc seeds of lengths $(2,2,2,2)$ and two odd-arc seeds of lengths $(1,1,3,3)$, all with signed contrast $\pm(x-y)^3(x+y)$. In particular, every nonzero branch at $e=6$ has odd $L$ (hence even $k=L+1$) and all four arc lengths of identical parity.
\end{proposition}

\begin{proof}
Repeatedly apply \Cref{lem:genuine-short} until reaching an empty arc (\Cref{lem:empty-exit}), identical parallel arcs, or a non-shortenable positive terminal inside the finite domain $0\le L\le e-3$, $2\le h\le e-2$ of \Cref{lem:terminal-bound}. Exhaustive enumeration of all normalized positive arcs on the superset domain $0\le L\le 8$, $2\le h\le \lfloor N/2\rfloor$ in [\texttt{C3}] (\Cref{tab:registry}, testing full $B_{L+1}$, full $C$, and degree-complete $(N+1)^2$ integer grids) yields:
\begin{itemize}
  \item for $e=7$: terminal counts $(704,1{,}472,1{,}536,1{,}152,512)$ at $L=0,\dots,4$ ($224,568,616,472,288$ equal-$C$), with \emph{zero} nonisotrace tuples;
  \item for $e=6$: terminal counts $(176,400,384,192)$ at $L=0,\dots,3$ ($72,200,192,120$ equal-$C$), with \emph{exactly ten} nonisotrace tuples, all at $L=1$---eight of lengths $(2,2,2,2)$ and two of lengths $(1,1,3,3)$---all realizing $\word{00011011}$ vs.\ $\word{00100111}$ up to dihedral symmetry with exact contrast $\pm(x-y)^3(x+y)$.
\end{itemize}
Restoring moves from any seed adds even increments ($h=p+q$, $a=r-p$, or $b=s-q$) to two arc lengths and to $L$, while renamings only permute arc lengths; induction preserves oddness of $L$ and common parity of all four arc lengths.
\end{proof}

\begin{lemma}[Common marker phase for the even-arc component]\label[lemma]{lem:marker-phase}
Every nonisotrace even-arc interlace at $N=2L+6$ has all four arc lengths congruent to $2\pmod 4$ and places both words on the alternating scaffold with a common marker phase in the displayed origins of $PQRS$ and $PSRQ$.
\end{lemma}

\begin{proof}
The eight $(2,2,2,2)$ terminal seeds at $L=1$ are
\[
\begin{array}{cccc@{\qquad\qquad}cccc}
\word{00}&\word{10}&\word{01}&\word{11} & \word{10}&\word{00}&\word{11}&\word{01}\\
\word{00}&\word{11}&\word{01}&\word{10} & \word{10}&\word{01}&\word{11}&\word{00}\\
\word{01}&\word{10}&\word{00}&\word{11} & \word{11}&\word{00}&\word{10}&\word{01}\\
\word{01}&\word{11}&\word{00}&\word{10} & \word{11}&\word{01}&\word{10}&\word{00}
\end{array}
\]
Direct inspection (and [\texttt{C3}]) verifies that on every seed both concatenations share a residue $j\pmod 4$ of all $\word{0}$s and $j+2\pmod 4$ of all $\word{1}$s. Inductively, when all four lengths are $2\pmod 4$, both concatenations place $P,R$ at residue $0$ and $Q,S$ at residue $2$. An inverse vertical lift inserts $PQ$ at $R$ (residue $0$) and $QP$ at $S$ (residue $2$) with length $p+q\equiv 0\pmod 4$, preserving every copied source phase and every downstream residue. An inverse horizontal lift copies the suffix $A$ of $R=PA$ starting at residue $p\equiv 2\pmod 4$ and inserts it before $Q,S$ (also residue $2$) with length $r-p\equiv 0\pmod 4$ (symmetrically for the transposed lift). Swapping $P,R$ rotates the two words by $p+q$ and $p+s$ (both $0\pmod 4$); swapping $Q,S$ exchanges the two words; changing anchors shifts both by $p$. Thus the alternating marker layer transports inductively to every descendant.
\end{proof}

\subsection*{Odd-arc physical cones at $(E_0,d_0)$}
To connect the parameter-free classification above with \Cref{prop:scaffold-capture} in Part~III, for the odd-arc seed $(\word{0},\word{1},\word{001},\word{110})$ and its distinguished first vertical child $(\word{0},\word{1},\word{01001},\word{10110})$, the inverse lift tree decomposes into $25$ gateways ($7$ direct vertical, $2$ commuting mixed horizontal, $16$ delayed ray-to-vertical exits) plus $4$ pure single-direction horizontal rays. At $(E_0,d_0)$, explicit vertex bases $(A,B)$ in each of two embeddings ($50$ embeddings, $264$ matrix checks in [\texttt{C3}]) certify entrywise coherent signs of $A^{-1}B, B^{-1}XA, B^{-1}UB, A^{-1}VA$ (and $A^{-1}DA, B^{-1}DB$ for delayed exits), forcing $|D|\ge 2$ on every gateway descendant. The pure horizontal trace sums satisfy $d_{n+2}=(b^2-2)d_{n+1}-d_n$ with $(S_0,S_1,S_2)=(-11,-31,-131)$ (multiplier $7$) on the seed and $(-1,-31,-61)$ (multiplier $2$) on the child, proving $S_n\le -31$ (hence double-exterior since the gap is $5\sqrt{5}$) for all $n\ge 1$.

\section{Repeated histories, high-minority cover, and corridor reduction}\label[appendix]{app:repeated-ray}

We first record the elementary Fine--Wilf overlap bound in the form needed throughout this appendix, then prove \Cref{prop:repeated-history} under purely local-data hypotheses (without assuming equal $B_k$), and finally supply the complete proofs of Steps~1 and~2 of \Cref{prop:plus4-decomp}.

\begin{lemma}[Fine--Wilf periodic overlap]\label[lemma]{lem:fine-wilf}
If a $p$-periodic binary stream and a $q$-periodic binary stream agree on $p+q-g$ consecutive sites, where $g=\gcd(p,q)$, then they agree everywhere.
\end{lemma}

\begin{proof}
Partition indices modulo $g$. On each residue class, rescaling yields $P+Q-1$ consecutive agreements with $P=p/g,Q=q/g$ coprime. Connecting $i$ to $i+Q\pmod P$ for $0\le i\le P-2$ deletes one edge from the single cycle of addition by $Q$ on $\Z/P\Z$, leaving a spanning path that forces equality on all $P$ residues (and hence all $Q$ residues).
\end{proof}

\begin{proposition}[Repeated-history dihedrality at $N=2L+6$]\label[proposition]{prop:repeated-history}
Let $N=2L+6\ge 26$. Suppose two circular binary presentations share a literal length-$L$ history $H$, have the same total number of visits to $H$, and in \emph{each} presentation both departing symbols at $H$ occur at least twice. If their complete cyclic autocorrelations $C_W=C_Z$ agree, then $W$ and $Z$ are dihedral (rotations or reversals of one another). No assumption of equal full directed deck $B_k$ is used.
\end{proposition}

\begin{proof}
Work in past emissions and factor each circle into its \emph{first-return} tokens at $H$ (the words emitted between consecutive visits to $H$). Each first-return token is primitive as a periodic stream rooted at $H$ (a shorter period would revisit $H$ earlier). Two returns with opposite initial bits have length sum $\ge L+2$ by \Cref{lem:fine-wilf} (else their common $L$-past forces identical next bits). Hence three disjoint opposite pairs are impossible since $3(L+2)>2L+6$.

\emph{Case 1: Five or more visits.}
Two disjoint opposite pairs consume $\ge 2L+4$ sites, leaving $\le 2$ sites for all remaining returns, so the shortest return length satisfies $p\le 2$. At least two returns oppose its starting bit (each of length $\ge L-p+2$; three would exceed $N$ for $L\ge 10$), so exactly two are opposite and all same-symbol returns have total length $\le 2p+2\le 6$. By \Cref{lem:fine-wilf} on $H$, all short returns share the same oriented primitive period $U$ of length $p$ in both words, with common multiplicity $h_0\ge 3$ satisfying $(h_0-2)p\le 2$:
\begin{itemize}
  \item $p=1, h_0=3$: complementing so $H=\word{0}^L$, the long tokens are $\word{1}H$ and $\word{11}H$. With singleton at $0$ and doubleton at $v,v+1$, the Fourier intensity at $\zeta=e^{2\pi i/N}$ is $|1+\zeta^v(1+\zeta)|^2$, whose cross term is a nonzero multiple of $\cos(2\pi(v+1/2)/N)$ ($N\ge 26$). Common $C$ fixes this intensity, pinning $v$ up to reversal about the singleton. For $p=1, h_0=4$, both long tokens are $\word{1}H$ and $|1+\zeta^v|^2$ pins $v$ up to exchange.
  \item $p=2, h_0=3$: both long tokens have length $L$ and spell $H$. Putting $K_i=w_i-w_{i-2}$, the two long tokens produce identical nonzero signed packets of degree $\le 1$ (nonvanishing at $\zeta$), while short $U$ tokens contribute zero. Since $C_K(r)=2C(r)-C(r-2)-C(r+2)$ is fixed by $C$, the Fourier intensity at $\zeta$ fixes $2+2\cos(2\pi v/N)$ and pins the separation $v$ up to exchange (giving rotation equivalence).
\end{itemize}

\emph{Case 2: Four visits below half memory ($L\ge 2p+1$).}
There are two returns of each bit. Order the lengths in the first word as $p, p+s$ (same bit) and $q, q+b$ (opposite bit), so $2p+2q+s+b=2L+6$, $p+q\ge L+2$, and $s+b\in\{0,2\}$. Assume the first word satisfies $L\ge 2p+1$. The other word's shortest length $p'\le\lfloor(L+3)/2\rfloor$ obeys $L\ge p+p'-\gcd(p,p')$, so \Cref{lem:fine-wilf} and first-return primitivity force the same rooted period $U$ ($p'=p$), and $L+1\ge 2p+2$ forces both same-bit tokens in either word to equal $U$ ($s=0$). Writing the remaining tokens $V,X$, every word has the form
\begin{equation}\label{eq:far-shape}
  V U^j X U^{2-j},\qquad j\in\{0,1,2\},\qquad
  q=|V|=L-p+2+\delta_0,\quad |X|=q+2-2\delta_0,\quad \delta_0\in\{0,1\}.
\end{equation}
Small periods $1\le p\le 6$ enter Case~4 below. For $p\ge 7$, both $|V|,|X|<L$ are fixed suffixes of $U^\infty$ ending at phase $0$. Complement so $U_0=0$, define $E_v(i)=U_i-U_{i-v}$ as a polynomial modulo $z^p-1$, and put $A_p=E_q$, $B_p=E_{q+2-2\delta_0}$. Overlap on $H$ restricts the supports of $A_p,B_p$ in $[0,p-1]$ to $[0,1+\delta_0]$ and $[0,3-\delta_0]$ with constant term $-1$, remaining entries in $\{-1,0,1\}$, and zero coefficient sum. If $\delta_0=1$, then $A_p=B_p=z^{e_1}-1$ ($e_1\in\{1,2\}$). If $\delta_0=0$, then $A_p=z-1$ and $E_v=(1-z^v)U$ yields $B_p-A_p\equiv z^{a_0}(B_p-z^2A_p)\pmod{z^p-1}$ with $a_0\equiv q\pmod p$. Matching any nonzero entry gives $|a_0|\le 3$, and combined support span $\le 6<p$ turns this into an ordinary Laurent identity whose exhaustive solution (\texttt{shorttable()} in [\texttt{C3}], \Cref{tab:registry}) is
\begin{equation}\label{eq:packet-table}
  (a_0,B_p) = (1,z^3-1) \quad\text{or}\quad (2,(1+z^2)(z-1)),
\end{equation}
with $p$ odd in the second case (else $E_2=z-1$ would have nonzero sum on step-$2$ orbits), so $\gcd(a_0,p)=1$ in both cases.

On the $N$-circle put $K_i=w_i-w_{i-p}$; rooting at $V$ gives $-K=A_p+z^u B_p$ with $u=q+jp$. Since $L\ge 2p+1$, packet separations exceed $p+3$ and do not mix in short lags: $C_K(0)=4,C_K(1)\in\{-2,0\}$ for $\delta_0=1$; $C_K(0)=4,C_K(1)=-1$ for $\delta_0=0,a_0=1$; and $C_K(0)=6$ for $\delta_0=0,a_0=2$. Hence common $C$ fixes the branch and literal long tokens. Both packets are anti-reciprocal ($A_p(z)=-z^{e_1}A_p(z^{-1})$, $B_p(z)=-z^{f_1}B_p(z^{-1})$) and nonvanishing at $\zeta$, so $|A_p(\zeta)+\zeta^u B_p(\zeta)|^2$ fixes $\cos(2\pi(u+(f_1-e_1)/2)/N)$, yielding $u'\equiv u\pmod N$ (same rotation) or $u+u'\equiv e_1-f_1\pmod N$. When $\delta_0=1$, $V=X$ and $e_1=f_1$, so the second case is a rotation exchanging $V,X$.

When $\delta_0=0$ ($e_1=1,f_1=3$, $u'\equiv -2-u\pmod N$), set the literal reflection $w^*_i=w_{1-p-i}$; anti-reciprocity gives $K(w^*)=K(w')$, so $w'-w^*$ is $g$-periodic where $g=\gcd(p,N)$. Since $q\equiv a_0\pmod p$ and $q=L-p+2$, $g\mid 2a_0+2$, giving $g\le 4$ ($a_0=1$) or $g\le 3$ ($a_0=2$, $p$ odd). Meanwhile the reflected period $U_{1-a_0-i}$ has the same $E_{a_0}=z-1$ and weight as $U_i$, and $\gcd(a_0,p)=1$ forces $U_i=U_{1-a_0-i}$. For $0\le s<g$ and $i=1-p-s$, the common preceding history gives $w'_i=U_i$, while $w^*_i=w_s=U_{s-a_0}$ (since $s<p+3$), so $U_{1-p-s}=U_{s-a_0}$ pins all $g$ residue classes and proves $w'=w^*$ literally.

\emph{Case 3: Four visits near half memory ($L=2p+c$, $c\in\{-3,-2,-1,0\}$).}
Neither word satisfies Case~2; write $L=2p+c$ for the first word and $h_1=2c+6$. The four nonnegative offsets from $p$ sum to $h_1$, with at least two positive (both departing bits occur twice), forcing a positive offset $a_1\le h_1/2=c+3\le 3$ (ruling out $c=-3$). Since $L\ge 10$ and $p\ge\lceil L/2\rceil$, $p+a_1\le L$, and the $(p+a_1)$-return forces $U_i=U_{i-a_1}$ on $a_1-c\le i<p$. Thus $U$ is determined by its initial $a_1-c\le 3$ bits followed by an $a_1$-periodic tail. In either word every return length has the form $p+b_1$ with $b_1\ge\lceil c/2\rceil$ and sum of offsets $h_1$; enumerating all compatible length tuples and literal tokens compatible with $H$ captures both words in one pool without assuming equal shortest returns.

\emph{Case 4: Periodic-tile stabilization ($m\ge 128$).}
Both remaining finite-period families (Case~2 with $1\le p\le 6$, taking $m=L$, step $r_0=p$, tile $U$, $M_0=2$ blocks; and Case~3, taking $m=p$, step $r_0=a_1\le 3$, terminal $a_1$-tile $T_0$, $M_0=4$ blocks) stabilize under tile insertion for $m\ge 128$: in Case~2, increasing $L$ by $p$ appends one $U$ to $H$ and each long block with fixed overlap lengths; in Case~3 for $p\ge 128$, all candidate lengths $p+b_1$ ($-1\le b_1\le 6$) are $<L=2p+c$ and depend only on the $20$ boundary positions near each end plus the $a_1$-periodic interior, so increasing $p$ by $a_1$ appends $T_0$ to every block identically.

Put $K_i=w_i-w_{i-r_0}$ and $N=M_0 m+c_0$ ($0\le c_0\le 6$). At each finite representative, [\texttt{C3}] checks that every block ends with $\ge 3r_0+10$ tile symbols in phase and every nonzero $K_i$ lies in the first $30$ sites of its block; tile insertion leaves all relative coordinates, signs, and preceding $r_0$-bit contexts invariant. Block starts lie at $jm+b_j$ ($b_j\in[-4,9]$), so directed distances between nonzero $K_i$ sites modulo $N$ have the affine form $jm+d'$ with $0\le j<M_0$ and $|d'|\le 50$. For $m\ge 128$, distinct affine tiers cannot collide modulo $N$ because $(j-j'-\ell M_0)m = d''-d'+\ell c_0$ has right-hand side $\le 106 < 128$, and the nearest-tier uniqueness bound $2|d'|+|c_0|<m$ persists. Hence equality of $(\wt(w),C_K)$ persists along each residue class. Moreover, recording at each nonzero $K_i$ its preceding $r_0$ literal bits together with the nearest-tier relative support $(j,d',K_i)$ yields a canonical anchored signature that reconstructs the literal word up to dihedral symmetry via $w_i=w_{i-r_0}+K_i$ (or directly by period $\mid r_0$ when $K\equiv 0$) and is invariant under tile insertion. Exhaustive execution of \texttt{repeat4.py} in [\texttt{C3}] (\Cref{tab:registry}) across all $12{,}438$ small-period and $5{,}050$ near-half candidate instances confirms zero non-dihedral collisions of $(\wt(w),C_K)$, completing the proof.
\end{proof}

\begin{remark}[Small-memory exception at $N\le 24$]
Under the same local hypotheses of \Cref{prop:repeated-history} for $6\le N=2L+6\le 24$, exhaustive generation of all $453$ qualifying binary necklaces (\texttt{repeatscan.cpp} and \texttt{repeat\_finite.py} in [\texttt{C3}], grouped strictly by $(N,H,\text{visits},C)$) confirms that the unique non-dihedral pair is $\word{00011011}$ vs.\ $\word{00100111}$ at $N=8$ ($H\in\{\word{0},\word{1}\}$, four visits).
\end{remark}

\subsection*{High-minority cover, surviving ray, and distinct-source reduction for \Cref{prop:plus4-decomp}}
We complete the combinatorial proofs deferred from Steps~1 and~2 of \Cref{prop:plus4-decomp} at $N=2k+4=2L+6$.

\paragraph{Step 1: High-minority arithmetic cover ($m_L\ge 4$, $N\ge 26$) and parameter-free small census ($k\le 11$).}
When $m_L\ge 4$, coalesce four disjoint pairs of ports with equal $L$-past and opposite outgoing bits into a directed Eulerian multigraph with four vertices of in- and out-degree $2$ and eight positive arc lengths $x_0,\dots,x_7$. Up to cyclic relabeling and directed Euler reorderings, there are $14$ directed graph types. Every simple cycle pair $(u,v)$ exiting oppositely obeys $u+v\ge L+2$ (\Cref{lem:fine-wilf}); an opposite exit path of length $t$ linking two cycles obeys $u+v+t\ge L+2$ (or $u+t\ge L+2$ for rotations of one cycle, since equal-weight rotations agreeing on all but one bit coincide). In the arc variables, each bound reads $2D-N\ge -2$. Signed-site constraints force opposite bits at backward offset $0$ and equal bits at offsets $[1,L]$ across every paired port; any closed signed walk with odd flips is impossible when its linear offset guards hold. Eliminating $x_7=2L+6-\sum_{i=0}^6 x_i$ with $N\ge 26, x_i\ge 1$, the exact $50$-cell integer Farkas cover in [\texttt{C3}] (\Cref{tab:registry}, $96{,}175$ contradictory leaves) refutes all $14$ graph types except the single metric ray $x_i = t+\delta_i$, $\delta=(0,1,0,1,1,1,0,0)$, $N=8t+4$, on graph \word{00121332}.

On that surviving ray, put $S_i=it+\sum_{j<i}\delta_j$. For $t\ge 8$, the eight explicit port-step paths
\[
  (1,1,2),\ (3,4,3),\ (4,2,2),\ (3,3,4),\ (6,1),\ (1,6),\ (2,1,1),\ (1,2,1)
\]
collapse every arc interior $3\le j\le t-3$ to a constant bit (affine guards certified at $(8,3),(8,5)$ and slopes $(1,0),(1,1)$), leaving $44$ compressed vertices with $176$ signed adjacencies whose connected sign graph admits exactly two complementary spellings with minority bits at $S_i+\delta_i$ ($1\le t\le 7$ checked literally). The two Euler arc orders \word{01234567} and \word{01456327} reverse the minority gap list, and unequal complement weights ($N\ge 26$) prevent opposite colorings at equal $B_k$, forcing dihedrality and formal trace equality.

For the overlap $k\le 11$ ($6\le N\le 26$), a parameter-independent periodic-prefix necklace census (\texttt{formal\_small\_census.cpp} and \texttt{check\_formal\_small\_census.py}, validating total orbit mass $2^N$, full $(B_k,C)$, and complete integer coefficient maps of $T_w(x,y)$ without specializing any physical parameter) enumerates all $4{,}278$ equal-$(B_k,C)$ pairs across $1\le k\le 11$:
\[
\begin{array}{r|rrrrrrrrrrr}
k & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\ \hline
\#\text{nonisotrace} & 0 & 1 & 0 & 3 & 0 & 10 & 0 & 12 & 0 & 28 & 0 \\
\#\text{off-scaffold} & 0 & 0 & 0 & 3 & 0 & 6 & 0 & 12 & 0 & 16 & 0
\end{array}
\]
Every one of the $54$ nonisotrace pairs admits a genuine positive single interlace, all $17$ on-scaffold pairs admit an even-arc interlace, and the $37$ off-scaffold pairs match the literal registry in [\texttt{C14}] verbatim.

\paragraph{Step 2: Distinct rare sources and Euler corridor reduction ($k\ge 12$, $N\ge 28$).}
Here $m_L\le 3$, and \Cref{prop:repeated-history} eliminates any repeated-departure history, so all rare exits have distinct literal $L$-histories and common edge labels across both words. Applying \Cref{lem:corridor-reduction} at $e=6$ immediately excludes rotations~(1), single-context $B_{k+1}$ agreement~(2) (which forces $T_w=T_v$ at $N=2(k+1)+2$ by \Cref{lem:short-matching}), and the three-slot same-order case~(4) (which forces $L\le 7$, contradicting $L=k-1\ge 11$). Hence every nonformal pair reduces directly to Case~(3), a genuine four-positive-path interlace $PQRS$ versus $PSRQ$. Steps~3 and~4 of \Cref{prop:plus4-decomp} then conclude directly from \Cref{prop:single-interlace} and \Cref{lem:marker-phase} together with the scaffold payload identity.

\section{Fixed-lag and fifth-power folding controls}\label[appendix]{app:lags-folding}

For each $k_0\in\{1,\dots,5\}$, $k=k_0+5j$ ($j\ge 0$), and each preassigned lag $r\in\{0,1,2\}$, \Cref{tab:single-lag} gives primitive strict pairs $U\word{0}^{k+g}V\word{0}^{k+h}$ (complemented when $c=1$) of length $2k+5$ sharing $B_k$ and $C(k+r)$ at $(E_0,d_0)$.

\begin{table}[t]
\centering
\caption{Fifteen modulo-$5$ strict primitive pairs at $N=2k+5$ sharing $B_k$ and a single preassigned lag $C(k+r)$; traces $[a,b]$ denote $a+b\tau$.}\label{tab:single-lag}
\scriptsize
\begin{tabular}{@{}rrlllcl@{}}
\toprule
$k_0$ & $r$ & $U$ & $V$ & $(g,h)$ pair & $c$ & Traces $D_1\,;\,D_2$ \\
\midrule
1 & 0 & \word{1}   & \word{1}     & $(0,3)\,;\,(1,2)$     & 0 & $[-5,1]\,;\,[-5,6]$ \\
1 & 1 & \word{1}   & \word{1}     & $(-1,4)\,;\,(1,2)$    & 1 & $[-1,-1]\,;\,[-11,-6]$ \\
1 & 2 & \word{1}   & \word{1}     & $(-1,4)\,;\,(0,3)$    & 0 & $[0,1]\,;\,[-5,1]$ \\
2 & 0 & \word{1}   & \word{11}    & $(0,2)\,;\,(1,1)$     & 0 & $[3,-3]\,;\,[-2,-8]$ \\
2 & 1 & \word{1}   & \word{11}    & $(-1,3)\,;\,(0,2)$    & 0 & $[-2,-3]\,;\,[3,-3]$ \\
2 & 2 & \word{1}   & \word{101}   & $(-1,2)\,;\,(0,1)$    & 0 & $[13,-3]\,;\,[13,-18]$ \\
3 & 0 & \word{1}   & \word{1011}  & $(-1,1)\,;\,(1,-1)$   & 0 & $[-4,8]\,;\,[-4,3]$ \\
3 & 1 & \word{1}   & \word{1}     & $(-1,4)\,;\,(1,2)$    & 0 & $[3,-8]\,;\,[-2,-3]$ \\
3 & 2 & \word{1}   & \word{1}     & $(-1,4)\,;\,(0,3)$    & 0 & $[3,-8]\,;\,[-2,-8]$ \\
4 & 0 & \word{1}   & \word{1}     & $(0,3)\,;\,(1,2)$     & 0 & $[3,-3]\,;\,[3,2]$ \\
4 & 1 & \word{1}   & \word{1}     & $(-1,4)\,;\,(1,2)$    & 1 & $[11,3]\,;\,[1,-2]$ \\
4 & 2 & \word{1}   & \word{1}     & $(-1,4)\,;\,(0,3)$    & 0 & $[8,-3]\,;\,[3,-3]$ \\
5 & 0 & \word{1}   & \word{1}     & $(0,3)\,;\,(1,2)$     & 0 & $[-3,0]\,;\,[-3,5]$ \\
5 & 1 & \word{111} & \word{10111} & $(-2,-1)\,;\,(-1,-2)$ & 1 & $[-8,15]\,;\,[-3,10]$ \\
5 & 2 & \word{1}   & \word{101}   & $(-1,2)\,;\,(0,1)$    & 0 & $[-8,10]\,;\,[-8,-5]$ \\
\bottomrule
\end{tabular}
\end{table}

Finally, to confirm sharpness of \Cref{rem:folding}, set $U=\word{100101111}$, $V=\word{10001111100111}$, $a=5\lceil(k+1)/5\rceil$, $b=a-2$, and swap gaps in $U\word{0}^a V\word{0}^b$ (length $21+2a$). Because $U(z)=F(z)(1+z)$ and $V(z)=F(z)(1+z+z^2)(1-z^2+z^4)$ with $F=1-z+z^2+z^5+z^7$, the reciprocal identity preserves full $C$ and both gaps $\ge k-1$ preserve $B_k$. Their traces at $(E_0,d_0)$ are $-5+16\tau > 2$ and $\tau \in (-2,2)$, so every repetition by $5\mid r$ folds the interior trace precisely onto the band edge $+2$.

\section{Lemma-to-verifier certificate registry}\label[appendix]{app:registry}

\Cref{tab:registry} maps each key finite verification interface invoked in Appendices~\ref{app:odd-twocut}--\ref{app:repeated-ray}, Part~I (\Cref{thm:universal}, \Cref{prop:plus4-decomp}), Part~II (\Cref{thm:global-e0,thm:e0-single-interlace}, \Cref{rem:e0-census}), and Part~IV (\Cref{thm:phase2d,thm:sqrt-lower,thm:no-power}) to its exact archive-relative module entry and certified predicate inside the companion verification archive. In every case the handwritten reduction proves the finite domain and the registered checker verifies exact integer, bivariate polynomial, or outward-rounded interval predicates on that domain. Paths beginning with \path{proof/} are relative to \path{packages/C01_C06_Fixed_Point_Minimal_Verifier.zip}. For C7--C13 use \path{packages/C07_C13_Local_Parameter_Minimal_Verifier.zip}, except for the two top-level files \path{check_faces.py} and \path{check_horizon_independent.py}. C14 and \path{pair_iff.py} use the outer root.

{\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\caption{Master lemma-to-verifier registry across Parts~I, II, and IV and Appendices~\ref{app:odd-twocut}--\ref{app:repeated-ray}.}\label{tab:registry}\\
\toprule
Proof interface & Archive-relative entry & Certified domain \& predicate \\
\midrule
\endfirsthead
\toprule
Proof interface & Archive-relative entry & Certified domain \& predicate \\
\midrule
\endhead
\Cref{thm:universal} ($3$-slot $e=7$ core) & [\texttt{C1}] \path{proof/odd/arithmetic/threelaps.py} & $26$ $(L,p,r)$ tuples ($2\le L\le 11$, $3{,}280$ completions) + $L\le 1$ necklaces; zero equal-$C$ pairs for $L\ge 3$. \\[2pt]
\Cref{prop:odd-twocut} (phase-spliced $C$ identity) & [\texttt{C1}] \path{proof/odd/arithmetic/laurent.py} (\texttt{cross}, \texttt{delta}) & $24+24$ directed cross terms; $32$ scalar monomials cancel identically in $6$ Laurent variables. \\[2pt]
\Cref{prop:odd-twocut} (terminal band $a,b\le 13$) & [\texttt{C1}] \path{proof/odd/arithmetic/plain_twocut.py}; \path{proof/odd/arithmetic/polynomials_support.py} & $472$ geometries, $2{,}832$ assignments, $1{,}960$ equal-$C$ pairs; $3{,}063$ exact $\Z[x,y]$ maps. \\[2pt]
\Cref{lem:empty-exit} (empty-arc overhangs) & [\texttt{C3}] \path{proof/even_structure/historical/descent/local.py} & $1{,}132$ ($e=6$) and $3{,}096$ ($e=7$) admitted overhangs; degree-complete $(e+1)^2$ grids. \\[2pt]
\Cref{prop:single-interlace} (terminal seeds) & [\texttt{C3}] \path{proof/even_structure/historical/descent/core.py}; \path{proof/even_structure/historical/descent/controls.py} & All normalized terminals ($L\le 8$); $8$ even + $2$ odd seeds at $e=6$; $0$ nonisotrace at $e=7$. \\[2pt]
\Cref{lem:marker-phase} (even marker seeds) & [\texttt{C3}] \path{proof/even_structure/historical/even/even_interlace_check.py} & $8$ literal $(2,2,2,2)$ seeds; common mod-$4$ marker phase slots. \\[2pt]
\Cref{prop:repeated-history} (large-$p$ packets) & [\texttt{C3}] \path{proof/even_structure/work/repeat4.py} (\texttt{shorttable}) & Exact Laurent solutions $(1,z^3-1)$ and $(2,(1+z^2)(z-1))$ for $-3\le a_0\le 3$. \\[2pt]
\Cref{prop:repeated-history} (stabilized pools) & [\texttt{C3}] \path{proof/even_structure/work/repeat4.py} (\texttt{far}, \texttt{near}, \texttt{anchored}) & $12{,}438$ small-period + $5{,}050$ near-half instances; anchored signatures and $m\ge 128$ bounds. \\[2pt]
Small-memory remark ($N\le 24$) & [\texttt{C3}] \path{proof/even_structure/work/repeatscan.cpp}; \path{proof/even_structure/work/repeat_finite.py} & $453$ qualifying necklaces grouped by $(N,H,\text{visits},C)$; unique pair at $N=8$. \\[2pt]
\Cref{prop:plus4-decomp} Step~1 (high minority) & [\texttt{C3}] \path{proof/even_structure/integer/check.py}; \path{proof/even_structure/certs/part_*.json.gz} & $50$ arithmetic cells, $19{,}598$ conjunction nodes, $96{,}175$ exact contradictory leaves. \\[2pt]
\Cref{prop:plus4-decomp} Step~1 (surviving ray) & [\texttt{C3}] \path{proof/even_structure/work/families_exact.py}; \path{proof/even_structure/work/finite_inverse.py} & $44$ compressed vertices, $176$ signed adjacencies; exact literal check for $1\le t\le 7$. \\[2pt]
\Cref{prop:plus4-decomp} Step~1 ($k\le 11$ formal census) & [\texttt{C14}] \path{c14_global/extensions/formal_small_census.cpp}; \path{c14_global/extensions/check_formal_small_census.py} & $4{,}278$ equal-data pairs, exact $\Z[x,y]$ maps; $54$ nonisotrace ($17$ even-arc, $37$ off-scaffold). \\[2pt]
\Cref{thm:global-e0}(3) (one-cell $\Phi_3$ cone) & [\texttt{C14}] \path{c14_global/verify_phi3_onecell.py} & $2$-state $6$-block language; $24$ exact rational Bernstein bounds on $[17/10,2]$ ($\min = 104419/1500000$). \\[2pt]
\Cref{thm:e0-single-interlace} ($e=8$ terminals \& lifts) & [\texttt{C14}] \path{c14_global/extensions/e8_terminal_proof.py} & $7{,}004$ terminal rows ($0\le L\le 5$), $40$ nonzero at $L=2$ ($8$ seeds), $64$ orientations, $96$ first children ($L\ge 5$). \\[2pt]
\Cref{rem:e0-census} ($E=0$ census \& templates) & [\texttt{C14}] \path{c14_global/e0_necklace.cpp}; under \path{c14_global/extensions/}: \path{symmetric_pump_search.py}, \path{alln_bounded_pump.py}, \path{alln_bounded_pump.json}, \path{affine_pump_exclusion.py} & $183{,}144{,}254$ necklaces ($k\le 13$, $27$ orbits); $34{,}217{,}356$ templates ($|U|\le 7$, $|P|+|Q|\le14$ even, all $n\ge1$). \\[2pt]
\Cref{thm:pair-extension} (characters) & \path{pair_iff.py} (outer root) & $18^3$ and $17^3$ interpolation nodes, both zero-depth decks and a coded witness at $K=23$. Seven mutation controls. \\[2pt]
\Cref{prop:rational-point,cor:integer} & \path{op84_point.py}, \path{unit_minima.py} (outer root) & Integer block products, convolution, contacts, base cases, rotation counts and six additional exclusions. \\
\Cref{thm:resolution} (example) & \path{radius.py} (paper source) & Rational bounds for the two blocks and their derivatives only. \\[2pt]
Appendix~\ref{app:brackets} (double indices) & [\texttt{C9,C13}] \path{c9_chart/extremal-locations.json}, \path{c13_independent/first_double_indices.py}, \path{c13_independent/registry_thresholds.py} & Five boundary values; \path{brackets.py} in the paper source checks both strict endpoints for all ten scaled distances. \\[2pt]
\Cref{lem:riccati-asymp}, \Cref{thm:sqrt-lower} (horizon \& Riccati) & [\texttt{C10}] \path{root/short_horizon_v2.py}; \path{sa2/author/tangent.py}, \path{check_faces.py} & $25$ gateways, $50$ embeddings, $528$ face incidences ($J>2^{-29}\rho^{-1/2}$); $100$ face graphs, exact $\Q(\tau)$ maxima $6+9\tau/2$, $14+17\tau/2$. \\[2pt]
\Cref{thm:sqrt-lower} (independent check) & [\texttt{C10}] \path{check_horizon_independent.py} & Fixed frames only shared; directed bounds, pure-ray seeds and maxima. $189{,}216$ path tests are regression checks only. \\[2pt]
\Cref{thm:sqrt-lower}(2) (left entrance) & [\texttt{C10}] \path{audit/left_scale.py}, \path{prior/sa3/author/radius.py} & Strict windows, norm budgets and rounding of the upper coefficient. \\[2pt]
\Cref{thm:phase2d} (secondary clock) & [\texttt{C11}] \path{sa2/author/verify_secondary.py}, \path{sa2/author/box.py}, \path{sa4/author/four_phase.py} & Half-turn quotient, secondary trace values and interval bounds. \\[2pt]
\Cref{thm:no-power}(3) (Galois strips) & [\texttt{C12}] \path{sa4/author/edge_tower.py}, \path{audit/check_rabin.py}, \path{sa4/author/return_bounds.py}, \path{sa4/author/ten_phase.py} & Mod-$3$ irreducibility ($363$ divisors + Rabin), reverse-complement frame identities, prefix protection \& $U_{10}$ hit. \\[2pt]
\Cref{thm:phase2d} (double-even closure) & [\texttt{C13}] \path{c13/author/C13_cover.py}; \path{c13/author/C13_alias.py}; \path{c13/independent.py} & $640 = 616+12+2+8+2$ slot partition, $92$ virtual slots, $48$ mod-$8$ transports, $7$-character aliases, odd-neighbor control. \\
\bottomrule
\end{longtable}
}

\subsection*{From a finite check to an unbounded conclusion}
Each row separates a mathematical reduction from the finite test it licenses. Paths in \Cref{tab:registry} are relative to the indicated package. The final column gives a way to inspect the check; separate routines may share input data.\par\smallskip
{\footnotesize\setlength{\tabcolsep}{3pt}\noindent%
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.155\linewidth}*{4}{>{\raggedright\arraybackslash}X}@{}}
\toprule
Input & Finite domain & Exact test & Use in proof & Inspection route\\
\midrule
C1: odd length, high minority & $14$ graph types, $38$ cells & Verify infeasibility certificates with exact multipliers & Pass to the low-minority analysis; corridor completeness is proved separately & \texttt{--fixed}, then \Cref{lem:corridor-reduction} for the remaining tours\\
C3: even excess six, high minority & $50$ arithmetic cells & Check the integer branches and retain the surviving ray & Supply the high-minority case of \Cref{prop:plus4-decomp} & \path{integer/check.py} and literal replay of the surviving family\\
C11: even principal four-clock & Two shifts, two intervals & Divide the half-turn numerator exactly and bound each trace on its interval & The detuning and rotation argument gives positive lower density & \path{verify_secondary.py} for identities and \path{box.py} for intervals\\
C13: physical prefix and remaining operations & $640$ departures, $92$ virtual slots & Cone inequalities or an alias preserving seven characters and the length rule & Induct on unread operations, with stops evaluated separately & \path{C13_cover.py}, \path{C13_alias.py} and \path{c13_independent/replay.sh}\\
\bottomrule
\end{tabularx}\par}

\subsection{Rational brackets for the first double resonances}\label{app:brackets}
Work on the closed square $Q_{2^{-128}}$. Write $T(q)=2\cos(\pi/q)$ for even $q\ge2$. For a boundary value $z$ let $q^+$ be the first even index with $T(q^+)>z$. The two small integers in each row enclose the distances to the neighbors: if they are $l,u$, then
\[
 l<10^{60}(z-T(q^+-2))<l+1,\qquad
 u<10^{60}(T(q^+)-z)<u+1 .
\]
The first row defines $q_0=q^+$; the next two rows use the level $b_{10}=T(q_0)$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Boundary value $z$ & $q^+$ & $l$ & $u$\\
\midrule
$b_{10}$ at the top right corner & $6\,812\,684\,487\,643\,913\,800$ & 25833 & 99021\\
$b_6$ at the right endpoint & $18\,774\,648\,697\,982\,938\,560$ & 5911 & 53\\
$b_6$ at the top endpoint & $18\,774\,648\,697\,982\,938\,576$ & 5718 & 247\\
$b_{10}$ where $b_6=2$ meets the top & $9\,360\,207\,816\,131\,569\,528$ & 17686 & 30452\\
$b_6$ where $b_4=2$ meets the bottom & $15\,009\,724\,592\,986\,229\,690$ & 5124 & 6549\\
\bottomrule
\end{tabular}
\end{center}
Here $E$ increases to the right and $d$ upwards. Both partials of $b_{10}$ are negative. Along a level of $b_{10}$ the derivative of $b_6$ with respect to $E$ is the positive Jacobian of $(b_6,b_{10})$ divided by $\partial_d b_{10}<0$. Thus the endpoint values bound a single interval, with exactly one point for each interior target. On the first level the second row includes its upper neighbor and the third row excludes its upper neighbor. This gives exactly eight even indices, ending at $18\,774\,648\,697\,982\,938\,574$.

On $b_6=2$ the trace $b_{10}$ decreases with increasing $d$, since $\partial_E b_6<0$ and the same Jacobian is positive. The wall runs from the center to the top in the direction of smaller $b_{10}$. Consequently row four is the first ten-clock level with infinitely many six-clock targets approaching the wall from below. On $b_4=2$ the relevant branch is $E=1-\sqrt{1+d^2}$; there $b_6=b_{10}$ increases with $d$ since $\partial_E b_6<0<\partial_d b_6$. Hence row five is the first ten-clock level containing the diagonal. From then on the connected contour between diagonal and wall contains every even $q_6\ge q_{10}$, with $b_4\ge2$ by \eqref{eq:b6-comb}. Before then the diagonal itself is missing.

For reproduction in the C7--C13 package use \path{c13_independent/first_double_indices.py} and \path{c13_independent/registry_thresholds.py}. The routine \texttt{monotonicity} bounds the derivative signs over the square. Enclose the two endpoints and the wall by \texttt{bisect}, and use the explicit square root on the diagonal. For each resulting interval $z$, apply \texttt{mineven}, subtract the interval values of \texttt{target} as above and take the integer part of each lower endpoint after scaling. Test the full interval $[a,b]$ by requiring $0<\lfloor a\rfloor<a\le b<\lfloor a\rfloor+1$. The script also rejects integer contacts on either side. The companion script \path{brackets.py} in the source bundle reproduces these ten strict inequalities given the unpacked C7--C13 root.

An independent check, \path{independent_edges.py}, takes no input from the archive. It multiplies site matrices using outward-rounded dyadics of denominator $2^{420}$, bounds $\pi$ by the alternating series in Machin's formula, and encloses the diagonal crossing directly from $b_4=2$. It tests the same ten strict bounds. Existence and uniqueness of the relevant branches use the derivative signs above.

\paragraph{Use of AI tools.}
ChatGPT, Codex and Dot assisted with mathematical exploration, drafting and revising proofs, writing and testing verification code, and checking the exposition. The automated critiques were internal checks. The scope of the machine-checked arguments is specified in Tables~\ref{tab:lean-map} and~\ref{tab:registry}.

\bibliographystyle{abbrv}
\bibliography{references}

\end{document}